\documentclass[reqno, 8pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathrsfs}
\usepackage{fullpage}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{makecell}
\usepackage{listings}
\usepackage{bbm}

\definecolor{codegreen}{rgb}{0,0.6,0}
\definecolor{codegray}{rgb}{0.5,0.5,0.5}
\definecolor{codepurple}{rgb}{0.58,0,0.82}
\definecolor{backcolour}{rgb}{0.95,0.95,0.92}

\lstdefinestyle{mystyle}{
  backgroundcolor=\color{backcolour},   commentstyle=\color{codegreen},
  keywordstyle=\color{magenta},
  numberstyle=\tiny\color{codegray},
  stringstyle=\color{codepurple},
  basicstyle=\ttfamily\footnotesize,
  breakatwhitespace=false,         
  breaklines=true,                 
  captionpos=b,                    
  keepspaces=true,                 
  numbers=left,                    
  numbersep=5pt,                  
  showspaces=false,                
  showstringspaces=false,
  showtabs=false,                  
  tabsize=2
}

\usepackage{listings}
\usepackage[colorlinks=true,
linkcolor=violet,
anchorcolor=blue,
citecolor=violet
]{hyperref}
\allowdisplaybreaks 

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{conjecture*}{Conjecture}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem*{remark*}{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\cM}{\mathcal{M}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\sC}{\mathsf{C}}
\newcommand{\sD}{\mathsf{D}}
\newcommand{\sN}{\mathsf{N}}
\newcommand{\sR}{\mathsf{R}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\sq}{\mathsf{q}}
\newcommand{\sK}{\mathsf{K}}
\DeclareMathOperator{\sm}{sm}
\newcommand{\dd}{\mathrm{d}}

\renewcommand{\le}{\leqslant}

\usepackage{colonequals}
\author{\textbf{Runbo Li}}
\address{Department of Mathematics, Imperial College London, London SW7 2AZ, UK}
\email{runbo.li26@imperial.ac.uk, runbo.li.carey@gmail.com}

\makeatletter
\@namedef{subjclassname@2020}{\textup{}2020 Mathematics Subject Classification}
\makeatother

\title[]{Primes in arithmetic progressions to large moduli with multilinear weights}

\begin{document}

\begin{abstract}
We study the average distribution of primes up to $x$ in arithmetic progressions to moduli $q$ larger than $\sqrt{x}$, where $q = q_1 \cdots q_n$ ($n \geqslant 2$) with conveniently sized divisors $q_1, \ldots, q_n$ and the average is weighted by an arbitrary divisor-bounded multilinear weight. Specifically, we show that the primes up to $x$ are equidistributed in the residue class $a \pmod{q_1 q_2}$ on average over moduli $q_1 q_2$ as large as $x^{10/19 - \varepsilon}$ when the average is weighted by an arbitrary weight (e.g. an absolute value), $x^{8/15 - \varepsilon}$ when the average is weighted by a bilinear weight and $q_1, q_2$ are unbalanced, and $x^{13/24 - \varepsilon}$ when the average is weighted by a bilinear weight and $q_1, q_2$ are balanced. This improves the exponents $11/21$ for absolute values obtained by Maynard, $9/17$ for bilinear weights with unbalanced divisors obtained by Li, and $29/56$ for bilinear weights with balanced divisors obtained by Bombieri--Friedlander--Iwaniec, Fouvry and Baker--Harman.

In the arbitrary case, we relax the third condition in Maynard's result by rebalancing Maynard's Type-II estimate with a small factor and refine Type-II estimates of Fouvry and Maynard using Lichtman's refined Deshouillers--Iwaniec bound with an explicit spectral exponent. In the unbalanced bilinear case, the same refinements are also applied to Type-II estimates of Fouvry and Iwaniec--Pomyka{\l}a. We also prove a new bilinear Type-II estimate with both factors of size about $x^{1/2}$ and a new trilinear Type-II estimate by combining the new bilinear estimate with a device used by Maynard and Lichtman. In the balanced bilinear case, we apply Heath-Brown identity together with extra Type-II$_3$ and Type-I/II estimates.

We also get further improvements for $n \geqslant 3$. Specifically, we reach $x^{73/127 - \varepsilon}$ for trilinear weights, $x^{8693/14627 - \varepsilon}$ for quadrilinear weights and $x^{872/1433 - \varepsilon}$ for quintilinear weights. As the number of divisors increases, the exponent approaches $4/7$ using Harman's sieve with only bilinear Type-II estimates, $7/12$ using Harman's sieve with all Type-II estimates, and $5/8$ using Heath-Brown identity. The exponent $4/7$ corresponds to the result with well-factorable weights proved by Bombieri--Friedlander--Iwaniec, while the exponent $5/8$ corresponds to the result with triply well-factorable weights proved by Pascadi.
\end{abstract}

\maketitle

\tableofcontents

\newpage
\section{Introduction}

\subsection{Background}
For coprime integers $a$ and $q > 1$, let $\pi(x; q, a)$ denote the number of primes $p \leqslant x$ with $p \equiv a \pmod q$. The famous Bombieri--Vinogradov theorem \cite{BombieriBV} \cite{VinogradovBV} states that for every $A > 0$ there is $B = B(A)$ such that
\begin{equation}\label{eq:BV}
\sum_{q \leqslant x^{1/2} (\log x)^{-B} } \max_{(a, q) = 1} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
\end{equation}
The Elliott--Halberstam conjecture \cite{ElliottHalberstam} predicts that the range of summation may be extended to $q \leqslant x^{1 - \varepsilon}$, but no estimate of the strength of \eqref{eq:BV} is known with $x^{1/2}$ replaced by $x^{1/2 + \delta}$ for any $\delta > 0$.

Beginning with the work of Fouvry and Iwaniec \cite{FouvryIwaniec} \cite{FouvryA1} and of Bombieri, Friedlander and Iwaniec \cite{BFI} \cite{BFI2} \cite{BFI3}, one has nevertheless been able to go beyond $x^{1/2}$ for a fixed non-zero residue class $a$, provided that the absolute values in \eqref{eq:BV} are replaced by weights with suitable factorization properties, or that the moduli are restricted. Thus one knows such results for well-factorable weights of level $x^{4/7 - \varepsilon}$ \cite{BFI}, for triply well-factorable weights of level $x^{3/5 - \varepsilon}$ \cite{MaynardLargeModuliII} and $x^{5/8 - \varepsilon}$ \cite{Pascadi2}, for smooth moduli \cite{ZhangYitang} \cite{Polymath8a} \cite{Stadlmann525}, and for moduli with a conveniently sized divisor: Maynard \cite{MaynardLargeModuliI} proved that
\begin{equation}\label{eq:Maynard}
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \left| \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right| \ll \frac{x}{(\log x)^A}
\end{equation}
whenever
\begin{equation}\label{eq:Maynard1121}
Q_1^2 Q_2 < x^{1 - \varepsilon}, \quad Q_1^7 Q_2^{12} < x^{4 - \varepsilon}, \quad Q_1^{19} Q_2^{20} < x^{10 - \varepsilon},
\end{equation}
which allows $Q_1 Q_2$ to be as large as $x^{11/21 - \varepsilon}$.

An intermediate situation between \eqref{eq:Maynard} and well-factorable weights is that of bilinear weights: one asks for estimates of the form
\begin{equation}\label{eq:bilinear}
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right) \ll \frac{x}{(\log x)^A}
\end{equation}
for arbitrary divisor-bounded sequences $\lambda_1, \lambda_2$. In 1986, Bombieri, Friedlander and Iwaniec \cite{BFI} first showed \eqref{eq:bilinear} holds if
$$
Q_1 \leqslant x^{1/3 - \varepsilon}, \quad Q_2 \leqslant x^{1/5 - \varepsilon}, \quad Q_1^{5} Q_2^{2} \leqslant x^{2 - \varepsilon}, \quad Q_1 Q_2 \leqslant x^{29/56 - \varepsilon}.
$$
In 1987, Fouvry \cite{FouvryA2} proved that \eqref{eq:bilinear} holds if either
$$
Q_1 Q_2^{3} \leqslant x^{1 - \varepsilon}, \quad Q_1 Q_2 \leqslant x^{29/56 - \varepsilon}, \quad Q_1 \leqslant \max\left(x^{1/2 - \varepsilon} Q_2^{-1}, x^{2/5 - \varepsilon} Q_2^{-2/5} \right)
$$
or
$$
Q_1 Q_2^{3} \leqslant x^{1 - \varepsilon}, \quad Q_1 Q_2 \leqslant x^{29/56 - \varepsilon}, \quad Q_1^{4} Q_2 \leqslant x^{403/266 - \varepsilon}, \quad Q_1^{7/4} Q_2 \leqslant x^{403/532 - \varepsilon}.
$$
In 1998, Baker and Harman \cite{677} improved the result of Bombieri, Friedlander and Iwaniec \cite{BFI} by removing the condition $Q_1^{5} Q_2^{2} \leqslant x^{2 - \varepsilon}$ in their result above. They showed that \eqref{eq:bilinear} holds if
\begin{equation}\label{eq:BakerHarman2956}
Q_1 \leqslant x^{1/3 - \varepsilon}, \quad Q_2 \leqslant x^{1/5 - \varepsilon}, \quad Q_1 Q_2 \leqslant x^{29/56 - \varepsilon}.
\end{equation}
Clearly \eqref{eq:Maynard} implies \eqref{eq:bilinear} in Maynard's region. In 2026 Li \cite{LRB2602} showed, by combining the arithmetic information of \cite{MaynardLargeModuliI}, \cite{FouvryA2}, \cite{IwaniecPomykala} and \cite{Lichtman2} with refinements of Harman's sieve, that \eqref{eq:bilinear} holds whenever
\begin{equation}\label{eq:Li}
Q_1^2 Q_2 < x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{12} < x^{4 - \varepsilon},
\end{equation}
so that $Q_1 Q_2$ may be as large as $x^{9/17 - \varepsilon}$. For quadrilinear weights Lichtman \cite{Lichtman2} reached moduli of size $x^{17/32 - \varepsilon}$, and Li \cite{LRB2602} obtained the same exponent $17/32$ for trilinear weights.

\subsection{Main Results}
One of the main purposes of this paper is to show that for \eqref{eq:Maynard} one can reach the exponent $10/19$, and for \eqref{eq:bilinear} one can reach the exponents $8/15$ with unbalanced divisors and $13/24$ with balanced divisors.
\begin{theorem}\label{thm:main}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$.

(I). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:region1}
Q_1^2 Q_2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^{17} Q_2^{18} \leqslant x^{9 - \varepsilon}.
\end{equation}
Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \left| \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right| \ll_{a, \varepsilon, A} \frac{x}{(\log x)^A}.
$$

(II). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:region2}
Q_1^2 Q_2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^{16} Q_2^{107} \leqslant x^{41/2 - \varepsilon}, \qquad Q_1 Q_2 \leqslant x^{8/15 - \varepsilon}.
\end{equation}
Let $\lambda_1, \lambda_2$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$

(III). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:region3}
Q_1 \leqslant x^{1/3 - \varepsilon}, \qquad Q_2 \leqslant x^{1/5 - \varepsilon}, \qquad Q_1 Q_2 \leqslant x^{473/896 - \varepsilon}.
\end{equation}
Let $\lambda_1, \lambda_2$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$

(IV). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:region4}
Q_2 \leqslant x^{1/4 - \varepsilon}, \qquad Q_1^6 Q_2 \leqslant x^{2 - \varepsilon}.
\end{equation}
Let $\lambda_1, \lambda_2$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\hline
& Type of average & Conditions on $\theta_i$ & $\sup(\sum \theta_i)$ \\
\hline
B--F--I \cite{BFI} & bilinear weights & $\theta_1 < \frac{1}{3}$, $\theta_2 < \frac{1}{5}$, & $29/56 \approx 0.5179$ \\
& & $5 \theta_1 + 2 \theta_2 < 2$, $\theta_1 + \theta_2 < \frac{29}{56}$ & \\
Fouvry \cite{FouvryA2} & bilinear weights & $\theta_1 + 3 \theta_2 < 1$, $\theta_1 + \theta_2 < \frac{29}{56}$, & $29/56 \approx 0.5179$ \\
& & $\theta_1 < \max(\frac{1}{2} - \theta_2, \frac{2}{5}(1 - \theta_2))$; & \\
& & $\theta_1 + 3 \theta_2 < 1$, $\theta_1 + \theta_2 < \frac{29}{56}$, & $29/56 \approx 0.5179$ \\
& & $4 \theta_1 + \theta_2 < \frac{403}{266}$, $\frac{7}{4} \theta_1 + \theta_2 < \frac{403}{532}$ & \\
B--H \cite{677} & bilinear weights & $\theta_1 < \frac{1}{3}$, $\theta_2 < \frac{1}{5}$, $\theta_1 + \theta_2 < \frac{29}{56}$ & $29/56 \approx 0.5179$ \\
Maynard \cite{MaynardLargeModuliI} & absolute values & $2 \theta_1 + \theta_2 < 1$, $7 \theta_1 + 12 \theta_2 < 4$, & $11/21 \approx 0.5238$ \\
& & $19 \theta_1 + 20 \theta_2 < 10$ & \\
Lichtman \cite{Lichtman2} & quadrilinear weights & $\theta_1 + \theta_2 < \frac{1}{2}$, $\theta_1 + 2 \theta_3 < \frac{1}{2}$, & $17/32 \approx 0.5312$ \\
& & $2 \theta_3 < \theta_2 < \frac{1}{32}$ & \\
Li \cite{LRB2602} & bilinear weights & $2 \theta_1 + \theta_2 < 1$, $7 \theta_1 + 12 \theta_2 < 4$ & $9/17 \approx 0.5294$ \\
& trilinear weights & complicated, see \cite{LRB2602} & $17/32 \approx 0.5312$ \\
\hline
Theorem~\ref{thm:main} (I) & absolute values & $2 \theta_1 + \theta_2 < 1$, $7 \theta_1 + 12 \theta_2 < 4$, & $10/19 \approx 0.5263$ \\
& & $17 \theta_1 + 18 \theta_2 < 9$ & \\
Theorem~\ref{thm:main} (II) & bilinear weights & $2 \theta_1 + \theta_2 < 1$, $16 \theta_1 + 107 \theta_2 < \frac{41}{2}$, & $8/15 \approx 0.5333$ \\
& & $\theta_1 + \theta_2 < \frac{8}{15}$ & \\
Theorem~\ref{thm:main} (III) & bilinear weights & $\theta_1 < \frac{1}{3}$, $\theta_2 < \frac{1}{5}$, $\theta_1 + \theta_2 < \frac{473}{896}$ & $473/896 \approx 0.5279$ \\
Theorem~\ref{thm:main} (IV) & bilinear weights & $\theta_2 < \frac{1}{4}$, $6 \theta_1 + \theta_2 < 2$ & $13/24 \approx 0.5416$ \\
\hline
Theorems~\ref{thm:trilinear1}--\ref{thm:345linear1} & trilinear weights & complicated & $145/266 \approx 0.5451$ \\
Theorem~\ref{thm:345linear1} & quadrilinear weights & complicated & $457/814 \approx 0.5614$ \\
& quintilinear weights & complicated & $3614/6353 \approx 0.5688$ \\
Theorem~\ref{thm:approach47} & $k$-linear weights & $k \to \infty$ & $4/7 \approx 0.5714$ \\
\hline
B--F--I \cite{BFI} & well-factorable weights & & $4/7 \approx 0.5714$ \\
\hline
Theorem~\ref{thm:trilinear2} & trilinear weights & complicated & $4829/8845 \approx 0.5459$ \\
Theorem~\ref{thm:345linear2} & quadrilinear weights & complicated & $212516/375013 \approx 0.5666$ \\
& quintilinear weights & complicated & $1009349/1745573 \approx 0.5782$ \\
Theorem~\ref{thm:approach712} & $k$-linear weights & $k \to \infty$ & $7/12 \approx 0.5833$ \\
\hline
Theorem~\ref{thm:klinearHBSimple} & trilinear weights & $\theta_1 < \frac{1}{4}$, & $17/32 \approx 0.5312$ \\
& quadrilinear weights & $\theta_i < \frac{3}{2^{i+2}}$ for all $2 \leqslant i \leqslant k$ & $37/64 \approx 0.5781$ \\
& quintilinear weights &  & $77/128 \approx 0.6015$ \\
& $k$-linear weights & $k \to \infty$ & $5/8 = 0.6250$ \\
Theorem~\ref{thm:klinearHB} & trilinear weights & $\theta_1 < \frac{25 \cdot 2^k + 11}{100 \cdot 2^k + 11}$, & $436/811 \approx 0.5376$ \\
& quadrilinear weights & $\theta_i < \frac{75 \cdot 2^{k-i}}{100 \cdot 2^k + 11}$ for all $2 \leqslant i \leqslant k$ & $104/179 \approx 0.5810$ \\
& quintilinear weights &  & $1936/3211 \approx 0.6029$ \\
& $k$-linear weights & $k \to \infty$ & $5/8 = 0.6250$ \\
\hline
Theorem~\ref{thm:345linearBest} & trilinear weights & complicated & $73/127 \approx 0.5748$ \\
& quadrilinear weights & complicated & $8693/14627 \approx 0.5943$ \\
& quintilinear weights & complicated & $872/1433 \approx 0.6085$ \\
\hline
Pascadi \cite{Pascadi2} & triply well-factorable & & $5/8 = 0.6250$ \\
& weights &  &  \\ 
\hline
\end{tabular}
\medskip
\caption{\small{Average equidistribution results for primes in a fixed residue class to factored moduli}}\label{tab:comparison}
\end{table}

Write $Q_i = x^{\theta_i}$. In terms of $\theta_1, \theta_2$, the region \eqref{eq:region1} is given by $2 \theta_1 + \theta_2 < 1$, $7 \theta_1 + 12 \theta_2 < 4$ and $17 \theta_1 + 18 \theta_2 < 9$, the region \eqref{eq:region2} is given by $2 \theta_1 + \theta_2 < 1$, $16 \theta_1 + 107 \theta_2 < 41/2$ and $\theta_1 + \theta_2 < 8/15$, the region \eqref{eq:region3} is given by $\theta_1 < 1/3$, $\theta_2 < 1/5$ and $\theta_1 + \theta_2 < 473/896$, and the region \eqref{eq:region4} is given by $\theta_2 < 1/4$ and $6 \theta_1 + \theta_2 < 2$. A simple verification shows that Maynard's $11/21$ region \eqref{eq:Maynard1121} with $Q_1 Q_2 > x^{1/2 - \varepsilon}$ (the part with $Q_1 Q_2 \leqslant x^{1/2 - \varepsilon}$ being covered by the Bombieri--Vinogradov theorem) is contained in \eqref{eq:region1}, Li's $9/17$ region \eqref{eq:Li} with $Q_1 Q_2 > x^{1/2 - \varepsilon}$ is contained in \eqref{eq:region2}, and Baker--Harman's $29/56$ region \eqref{eq:BakerHarman2956} is contained in \eqref{eq:region3}. The known results are compared in Table~\ref{tab:comparison}.

Since a Dirichlet convolution of divisor-bounded sequences is also divisor-bounded, Theorem~\ref{thm:main} immediately covers multilinear weights.
\begin{corollary}\label{cor:multilinear}
Let $k \geqslant 2$, let $Q_1, \ldots, Q_k \geqslant 1$ and let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Suppose that for some $I \subset \{1, \ldots, k \}$, the pair $\left(\prod_{i \in I} Q_i, \prod_{i \notin I} Q_i \right)$ satisfies any of \eqref{eq:region2}, \eqref{eq:region3} or \eqref{eq:region4}. Then, for every fixed non-zero integer $a$ and every $A > 0$,
$$
\sum_{\substack{q_i \leqslant Q_i\ (1 \leqslant i \leqslant k) \\ (q_1 \cdots q_k, a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left(\pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll \frac{x}{(\log x)^A}.
$$
\end{corollary}
\begin{proof}
Put $\lambda^I(q) := \sum \prod_{i \in I} \lambda_i(q_i)$, the sum being over all factorizations $q = \prod_{i \in I} q_i$ with $q_i \leqslant Q_i$, and define $\lambda^J$ similarly with respect to the complement of $I$. Then $|\lambda^I(q)|, |\lambda^J(q)| \leqslant \tau(q)^{k(B_0+1)}$, the sequences are supported on $q \leqslant \prod_{i \in I} Q_i$ and $q \leqslant \prod_{i \notin I} Q_i$ respectively, and the sum in question equals the sum of Theorem~\ref{thm:main} with $(\lambda_1, \lambda_2)$ replaced by $(\lambda^I, \lambda^J)$.
\end{proof}
Indeed, we can obtain better results for multilinear weights by grouping divisors in different ways and applying combinatorial decompositions such as Harman's sieve and Heath-Brown identity, and the details will be given in Sections~\ref{sec:multilinear1}--\ref{sec:multilinear3}.

\subsection{A new bilinear Type-II estimate near \texorpdfstring{$x^{1/2}$}{the square root of x}}
Results of the above type are proved by decomposing the indicator function of the primes into convolutions, and the range of moduli is limited by the available estimates for
\begin{equation}\label{eq:Delta}
\Delta(q) = \Delta_{\alpha, \beta}(q; a) := \sum_{m \sim M} \sum_{n \sim N} \alpha_n \beta_m \left(\mathbbm{1}_{m n \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(m n, q) = 1}}{\varphi(q)} \right), \qquad M N \asymp x,
\end{equation}
in various ranges of $N$. When the moduli have size $x^{1/2 + \delta}$, the most delicate range is $x^{1/2 - \delta} \leqslant N \leqslant x^{1/2 + \delta}$, where no estimate is known for general moduli. In the works of Zhang \cite{ZhangYitang}, Polymath8a \cite{Polymath8a} and Maynard \cite{MaynardLargeModuliI} this range is treated with the help of the Weil bound for (incomplete) Kloosterman sums, and for moduli $q_1 q_2$ with $q_1 \sim Q$, $q_2 \sim R$ this requires $Q^7 R^{12} < x^{4}$ (see [\cite{MaynardLargeModuliI}, Proposition 8.2]). This is the origin of the second condition in \eqref{eq:Li}, which is the reason why the region \eqref{eq:Li} stops at $9/17$. Our new result removes this obstruction for bilinear weights.

Throughout the paper we put
$$
z_0 := x^{1/(\log\log x)^3}, \qquad y_0 := x^{1/\log\log x},
$$
and we say that a complex sequence $(\alpha_n)$ supported on $n \sim N$ satisfies the \textit{Siegel--Walfisz condition} if for every $d \geqslant 1$, $k \geqslant 1$, $(b, k) = 1$ and every $A > 1$ we have
\begin{equation}\label{eq:SW}
\left|\sum_{\substack{n \sim N \\ n \equiv b (\operatorname{mod} k) \\ (n, d) = 1 }} \alpha_n - \frac{1}{\varphi(k)} \sum_{\substack{n \sim N \\ (n, d k) = 1}} \alpha_n \right| \ll_A \frac{N \tau(d)^{B_0}}{(\log N)^A}.
\end{equation}
We note that $\alpha_n$ certainly satisfies the Siegel--Walfisz condition \eqref{eq:SW} if $\alpha_n = 1$, if $\alpha_n = \mu(n)$, or if
$$
\alpha_n = \sum_{\substack{p_1 \cdots p_j = n \\ p_i \sim P_i}} 1
$$
by the Siegel--Walfisz theorem.

For $q \in \mathbb{N}$, let $\mathit{\lambda_1} = \mathit{\lambda_1}(q)$ be the smallest positive eigenvalue of the hyperbolic Laplacian for the congruence subgroup $\Gamma_0(q)$, and put $\vartheta_q := \max(0, \sqrt{1 - 4 \mathit{\lambda_1}})$. We say that $\vartheta \in [0, 1/2]$ is \textit{admissible} if $\vartheta_q \leqslant \vartheta$ for all $q \in \mathbb{N}$. Selberg's eigenvalue conjecture \cite{SelbergEigenvalue} asserts that $\vartheta = 0$ is admissible, while his bound $\mathit{\lambda_1} \geqslant 3/16$ gives $\vartheta = 1/2$ is admissible. The best unconditional result now is due to Kim and Sarnak \cite{KimSarnak}, where they proved that $\vartheta = 7/32$ is admissible.

\begin{theorem}[Bilinear Type-II estimate near $x^{1/2}$]\label{thm:typeII}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} \leqslant N \leqslant x^{1/2 + \varepsilon/100}, \label{eq:T1} \\
& N^{1/2} Q^{1/2} R^{4} \leqslant x^{1 - \varepsilon}, \label{eq:T2} \\
& N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} \leqslant x^{1 - \varepsilon}. \label{eq:T3}
\end{align}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
With $\vartheta = 7/32$, the condition \eqref{eq:T3} reads
$$
N^{23/32} Q^{1/2} R^{107/32} \leqslant x^{1 - \varepsilon}.
$$

\subsection*{Notation}
Throughout this paper, we always suppose that $x$ is a sufficiently large real number, $a$ is a fixed non-zero integer and $\varepsilon$, $\varepsilon_0$, $\varepsilon'$ are sufficiently small positive real numbers. We use both Landau and Vinogradov notations, and implied constants may depend on $a$, $\varepsilon$, and on the exponents $A, B_0$. We write $e(t) := \exp(2 \pi i t)$, and $n \sim N$ for $N < n \leqslant 2N$. As usual, $\tau$, $\varphi$, $\mu$ denote the divisor function, Euler's totient function and the M\"obius function, $P^{-}(n)$ and $P^{+}(n)$ denote the least and the greatest prime factor of $n$, and $(m,n)$, $[m,n]$ denote the greatest common divisor and the least common multiple. If $(n,c)=1$, then $\ov{n}$ denotes an inverse of $n$ modulo $c$; for complex coefficients a bar denotes complex conjugation. A sequence is called \textit{$1$-bounded} if all its terms have modulus at most $1$. We write $\sm(n; z) := \prod_{p \leqslant z} p^{v_p(n)}$ for the $z$-smooth part of $n$. Following \cite{MaynardLargeModuliI}, we let $\psi_0: \R \to \R$ be the fixed smooth function in [\cite{MaynardLargeModuliI}, Chapter 6]; it is supported on $[1/2, 5/2]$ and equal to $1$ on $[1,2]$, and $\widehat{\psi}_0(\xi) = \int \psi_0(t) e(-\xi t) \dd t$ is its Fourier transform. Finally we fix a smooth function $\Psi: \R \to [0,1]$ supported on $[1/2,5/2]$ with $\Psi = 1$ on $[1,2]$.

\section{Outline}\label{subsec:outline}
\subsection{Paper structure}
Preliminary lemmas that will be used in the proof of our results are presented in Section~\ref{sec:prelim}. Sections~\ref{sec:dispersion}--\ref{sec:proofTypeII} contain the proof of Theorem~\ref{thm:typeII}: The new arguments are in Section~\ref{sec:E2}; the reduction to exponential sums in Section~\ref{sec:dispersion} is a variant of [\cite{MaynardLargeModuliI}, Proposition 14.4], and we indicate precisely where it differs. In Section~\ref{sec:refine} we refine some Type-II ranges proved in \cite{FouvryA1}, \cite{FouvryA2}, \cite{IwaniecPomykala} and \cite{MaynardLargeModuliI}. In Section~\ref{sec:main} we deduce parts (I) and (II) of Theorem~\ref{thm:main}, following the architecture of \cite{MaynardLargeModuliI}. In Sections~\ref{sec:multilinear1}--\ref{sec:multilinear3} we further apply a simple form of Harman's sieve and Heath-Brown identity to get better results for multilinear weights. In Section~\ref{sec:bilinearHB} we apply Heath-Brown identity in another way to prove parts (III) and (IV) of Theorem~\ref{thm:main}. In Section~\ref{sec:multilinear4} we generalize the method used in Section~\ref{sec:bilinearHB} to multilinear weights and state the best result for trilinear, quadrilinear and quintilinear weights in this paper.

\subsection{The proof of Theorem \ref{thm:typeII}}
We describe the proof of Theorem~\ref{thm:typeII} in a simplified situation, ignoring coprimality conditions and factors $x^{o(1)}$. Following Linnik's dispersion method, we apply Cauchy--Schwarz inequality to the sum over $q$ and $m$; this removes the unknown coefficients $\lambda_q$ and $\beta_m$ and makes $q$ and $m$ smooth variables. After an application of Poisson summation to the sum over $m$, and after the removal of the expected main terms, one has to show that
\begin{equation}\label{eq:model}
\sum_{q \sim Q} \sum_{r_1, r_2 \sim R} \frac{\nu_{r_1} \ov{\nu_{r_2}}}{q r_1 r_2} \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} q) }} \alpha_{n_1} \ov{\alpha_{n_2}} \sum_{1 \leqslant |h| \leqslant H} e\left(a h \frac{n_1 - n_2}{q} \cdot \frac{\ov{n_2 r_1}}{n_1 r_2} \right), \qquad H \approx \frac{Q R^2}{M},
\end{equation}
is smaller than the trivial bound $N^2 H/Q$ by a factor a little larger than $H$.

The treatments of sums like \eqref{eq:model} in the literature differ in the choice of the variables which are kept outside in a second application of Cauchy--Schwarz inequality. In the first method of [\cite{BFI}, Section 8] one replaces the smooth variable $q$ by the complementary divisor $f=(n_1 - n_2)/q$ of $n_1 - n_2$, and keeps $(n_1 r_2, n_2, f)$ outside and $(h, r_1)$ inside; the off-diagonal terms are sums of Kloosterman fractions over the two smooth variables $c = n_1 r_2$ and $d = n_2$ and are estimated by the bounds of Deshouillers and Iwaniec \cite{DI82Kl}, but the diagonal terms are admissible only if $N^2 R < x$. In the work of Zhang \cite{ZhangYitang} (see [\cite{MaynardLargeModuliI}, Chapter 17]) the variables $(q, n_1, n_2)$ are kept outside and $(h, r_1, r_2)$ inside; the diagonal terms are then admissible for all $N$ up to about $x^{1/2}$, but the coefficients depend on $q$ (as they must in a result with absolute values), and the off-diagonal terms are estimated by completing the sums over $n_1, n_2$ and applying the Weil bound, which leads to $Q^7 R^{12} < x^4$.

Our observation is that for bilinear weights the two approaches can be combined. Since $q$ is smooth we may pass to $f = (n_1-n_2)/q$, which is a short variable, $|f| \leqslant N/Q$. We then keep $(f, n_1, n_2)$ outside and $(h, r_1, r_2)$ inside, and we drop by positivity the congruence $n_1 \equiv n_2 \pmod{f}$, so that $n_1$ and $n_2$ become free smooth variables of length $N$. After expanding the square, and after the usual decomposition of the pairs $(r_1, r_2)$ into classes within which all coprimality conditions hold \cite{FouvryA1}, the off-diagonal terms are
$$
\sum_{f} \sum_{\substack{(h, r_1, r_2) \\ (h', r_1', r_2') }} \xi(h, r_1, r_2) \ov{\xi(h', r_1', r_2')} \sum_{n_1, n_2} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e\left(a f k \frac{\ov{n_2 r_1 r_1'}}{n_1 [r_2, r_2']}\right)
$$
with certain bounded coefficients $\xi$ and with
$$
k = \frac{h r_1' r_2' - h' r_1 r_2}{(r_2, r_2')} \neq 0.
$$
This is exactly a sum of the type considered in [\cite{DI82Kl}, Theorem 12], with both ``level'' variables $r = r_1 r_1'$ and $s = [r_2, r_2']$ present. The resulting bound is admissible under \eqref{eq:T2} and \eqref{eq:T3}; these two conditions come from the regular and from the (possible) exceptional spectrum respectively. The diagonal terms $k = 0$ are admissible as long as $N \leqslant x^{1/2-\varepsilon}$. In order to reach $N = x^{1/2+\varepsilon/100}$ we use the de-amplification device of Maynard [\cite{MaynardLargeModuliI}, Chapter 14]: before the first application of Cauchy--Schwarz inequality, the variable $n$ is split into residue classes modulo $e$ for auxiliary moduli $e \sim E = x^{O(\varepsilon)}$, which produces the stronger congruence $n_1 \equiv n_2 \pmod{q e}$ in \eqref{eq:model}. The congruence modulo $e$ cannot be dropped; we retain it in the outer summation and appeal to the generalization of the Deshouillers--Iwaniec bound to sums with congruence conditions due to Lichtman \cite{Lichtman3}, where the dependence on the parameter $\vartheta$ is explicit.

\section{Preliminary Lemmas}\label{sec:prelim}
In this section we establish various lemmas which will be used in later sections.

\subsection{Reciprocity}
\begin{lemma}[Bezout's identity]\label{lem:bezout}
Let $(q_1, q_2)=1$. Then we have
$$
\frac{a}{q_1 q_2} \equiv \frac{a \ov{q_1}}{q_2} + \frac{a \ov{q_2}}{q_1} \pmod{1}.
$$
\end{lemma}

The next lemma will be used to compute the phase arising from Poisson summation in the dispersion method. In \cite{BFI} and \cite{MaynardLargeModuliI} the corresponding computation is carried out with Lemma~\ref{lem:bezout} under the additional assumption $(\ell r_1,r_2)=1$; it is convenient for us to avoid this assumption.
\begin{lemma}\label{lem:reciprocity}
Let $\ell, r_1, r_2, n_1, n_2 \geqslant 1$ and $b$ be integers with
$$
(r_1, r_2) = (n_1, n_2) = (n_1, r_1) = (n_2, r_2) = 1 \qquad \text{and} \qquad n_1 \equiv n_2 \pmod{\ell},
$$
and put $f := (n_1 - n_2)/\ell$. Then $(n_1 n_2, \ell) = 1$, the system of congruences
$$
m n_1 \equiv b \pmod{\ell r_1}, \qquad m n_2 \equiv b \pmod{\ell r_2}
$$
has a unique solution $m \equiv \mu \pmod{\ell r_1 r_2}$, and
$$
\frac{\mu}{\ell r_1 r_2}\equiv b f \frac{\ov{n_2 r_1}}{n_1 r_2} + \frac{b}{\ell r_1 r_2 n_1} \pmod{1}.
$$
\end{lemma}
\begin{proof}
A prime dividing $\ell$ and $n_1$ divides $n_2 = n_1 - \ell f$, which is impossible; hence $(n_1 n_2, \ell) = 1$. Consequently $(n_1, \ell r_1) = (n_2, \ell r_2) = 1$, so that two solutions of the system agree modulo $\ell r_1$ and modulo $\ell r_2$, hence modulo $[\ell r_1, \ell r_2] = \ell r_1 r_2$. Our assumptions give $(n_2 r_1, n_1 r_2)=1$. Let $X$ be an integer with $X n_2 r_1 \equiv b f \pmod{n_1 r_2}$, say $X n_2 r_1 = b f + t n_1 r_2$. Multiplying by $\ell$ and using $\ell f = n_1 - n_2$ we get
$$
\ell r_1 X n_2 + b n_2 = b n_1 + \ell t n_1 r_2.
$$
Thus $n_1$ divides $(\ell r_1 X + b)n_2$, and since $(n_1, n_2)=1$ the number $\mu:=(\ell r_1 X + b)/n_1$ is an integer. By construction $\mu n_1 = \ell r_1 X + b \equiv b\pmod{\ell r_1}$, and the displayed identity gives $\mu n_2 = b + \ell t r_2 \equiv b \pmod{\ell r_2}$. Finally
$$
\frac{\mu}{\ell r_1 r_2} = \frac{\ell r_1 X+b}{\ell r_1 r_2 n_1} = \frac{X}{n_1 r_2} + \frac{b}{\ell r_1 r_2 n_1}.
$$
\end{proof}
\begin{lemma}\label{lem:combine}
Let $n_1, n_2, r_1, r_1', r_2, r_2' \geqslant 1$ be integers with $(n_2 r_1 r_1', n_1 r_2 r_2') = 1$, and let $h, h' \in \Z$. Then
$$
h \frac{\ov{n_2 r_1}}{n_1 r_2} - h' \frac{\ov{n_2 r_1'}}{n_1 r_2'} \equiv k \frac{\ov{n_2 r_1 r_1'}}{n_1 [r_2, r_2']} \pmod{1}, \qquad k := \frac{h r_1' r_2' - h' r_1 r_2}{(r_2, r_2')}.
$$
\end{lemma}
\begin{proof}
Let $s := [r_2, r_2']$ and let $Y$ be an inverse of $n_2 r_1 r_1'$ modulo $n_1 s$. Then $r_1' Y$ is an inverse of $n_2 r_1$ modulo $n_1 r_2$ and $r_1 Y$ is an inverse of $n_2 r_1'$ modulo $n_1 r_2'$. Hence the left-hand side is congruent modulo $1$ to
$$
\frac{h r_1' Y}{n_1 r_2} - \frac{h' r_1 Y}{n_1 r_2'} = \frac{Y}{n_1 s}\left(h r_1' \frac{s}{r_2} - h' r_1 \frac{s}{r_2'}\right),
$$
and $s/r_2 = r_2'/(r_2, r_2')$, $s/r_2' = r_2/(r_2, r_2')$.
\end{proof}

\subsection{Splitting into coprime sets}
\begin{lemma}\label{lem:coprime} ([\cite{MaynardLargeModuliI}, Lemma 13.2]).
Let $\fA$ be a set of pairs $(u, v)$ of positive integers with $u, v \leqslant x$, $(u, v) = 1$ and $P^{-}(uv) \geqslant z_0$. Then there is a partition $\fA = \fA_1 \sqcup \cdots \sqcup \fA_J$ with 
$$
J \ll \exp\left(O(\log \log x)^7\right)
$$
such that $(u,v')=(u',v)=1$ whenever $(u,v)$ and $(u',v')$ lie in the same class $\fA_j$.
\end{lemma}

\subsection{Kloosterman sums}
\begin{lemma}[Incomplete Kloosterman sums]\label{lem:weil}
Let $C_0 > 0$ and let $f: \R \to \C$ be a smooth function supported on $[1/2, 5/2]$ with $\|f^{(j)}\|_{\infty} \ll_j (\log x)^{j C_0}$ for all $j \geqslant 0$. Then for all integers $b$ and $1 \leqslant c \leqslant x^{C_0}$ and all real $0 < Y \leqslant x^{C_0}$ we have
$$
\sum_{\substack{n \\ (n, c) = 1}} f\left(\frac{n}{Y}\right) e\left(\frac{b \ov{n}}{c}\right) \ll x^{o(1)} \left(c^{1/2} + \frac{Y}{c}(b,c)\right).
$$
\end{lemma}
\begin{proof}
If $Y < 1$, the sum has $O(1)$ terms and the bound is trivial. For $Y \geqslant 1$, this estimate follows from completion of the sum and the Weil bound; see [\cite{MaynardLargeModuliI}, Lemma 16.1].
\end{proof}

The following deep estimate for sums of Kloosterman sums is the main tool of this paper. It originates in the work of Deshouillers and Iwaniec [\cite{DI82Kl}, Theorem 12], where it is deduced from the Kuznetsov trace formula. The version with congruence conditions and explicit dependence on $\vartheta$ is due to Lichtman \cite{Lichtman3}, with $a = 1$.
\begin{theorem}\label{thm:DI} ([\cite{Lichtman3}, Theorem 1.8]).
Let $\vartheta$ be admissible. Let $\sC, \sD, \sN, \sR, \sS \geqslant 1$, and let $\sq, c_0, d_0 \geqslant 1$ be integers with $(c_0 d_0, \sq) = 1$. Let $(b_{n,r,s})$ be a complex sequence supported on $1 \leqslant n \leqslant \sN$, $\sR < r \leqslant 2 \sR$, $\sS < s \leqslant 2 \sS$. Let $g : \R_{>0}^5 \to \C$ be a smooth function, compactly supported in $(\sC, 2\sC] \times (\sD, 2\sD] \times \R_{>0}^3$, such that
$$
\frac{\partial^{\nu_1+\cdots+\nu_5} g}{\partial c^{\nu_1} \partial d^{\nu_2} \partial n^{\nu_3} \partial r^{\nu_4} \partial s^{\nu_5}}(c,d,n,r,s) \ll_{\nu_1,\ldots,\nu_5} \left(c^{-\nu_1} d^{-\nu_2} n^{-\nu_3} r^{-\nu_4} s^{-\nu_5} \right)^{1 - \epsilon_0}
$$
for some small $\epsilon_0 > 0$ and all fixed $\nu_j \geqslant 0$. Then
$$
\sum_{\substack{c, d, n, r, s \\ c \equiv c_0, d \equiv d_0 (\operatorname{mod} \sq) \\ (\sq r d, s c) = 1}} b_{n,r,s} g(c,d,n,r,s) e\left(n \frac{\ov{rd}}{sc}\right) \ll_{\epsilon, \epsilon_0}(\sq \sC \sD \sN \sR \sS)^{\epsilon + O(\epsilon_0)} \sq^{3/2} \sK \|b\|_2,
$$
where $\|b\|_2 := \left(\sum_{n,r,s}|b_{n,r,s}|^2\right)^{1/2}$ and
\begin{equation}\label{eq:K}
\sK^2:=\sq (\sC \sS (\sN + \sR \sS) (\sC + \sD \sR) + \sN \sR \sS) + \sC \sS (\sC \sD \sqrt{\sR})^{2 \vartheta} (\sN + \sR \sS)^{1 - \vartheta} (\sC + \sD \sR)^{1 - 2 \vartheta} + \sD^2 \sN \sR.
\end{equation}
\end{theorem}
\begin{remark*}
Taking $\vartheta = 1/2$, this becomes [\cite{DrappeauKl}, Theorem 2.1] with a correction from \cite{BFI4}.
\end{remark*}

\section{The dispersion method}\label{sec:dispersion}
In this section we reduce the estimation of $\sum \lambda_q \nu_r \Delta(qr)$ to that of two exponential sums. The reduction is that of [\cite{MaynardLargeModuliI}, Chapter 14], which incorporates the de-amplification by an auxiliary modulus $e$; we need it in a slightly different form.

Let $M,N,Q,R,D,E \geqslant 1$ with $M N \asymp x$, and put
$$
H_1 := \frac{QDR}{M} (\log x)^5, \qquad H_2 := \frac{QDR^2}{M} (\log x)^5.
$$
For complex sequences $(\alpha_n)$, $(\lambda_{d,r})$ and a constant $C \geqslant 0$ we define
\begin{align}
\nonumber \cE_1 := \sum_{e \sim E} \mu^2(e) \sum_{\substack{q \\ (q,a)=1}} \psi_0 \left(\frac{q}{Q} \right) \sum_{\substack{d \sim D \\ (d,a)=1}} & \sum_{\substack{r_1, r_2 \sim R \\ (r_1 r_2,a)=1}} \frac{\lambda_{d, r_1} \ov{\lambda_{d, r_2}}}{\varphi(q d e r_2)\,q d r_1} \\
\nonumber & \times \sum_{\substack{n_1, n_2 \sim N \\ (n_1, q d e r_1)=1 \\ (n_2, q d e r_2)=1}} \alpha_{n_1} \ov{\alpha_{n_2}} \sum_{1 \leqslant |h| \leqslant H_1} \widehat{\psi}_0 \left(\frac{h M}{q d r_1}\right) e\left(\frac{a h \ov{n_1}}{q d r_1}\right)
\end{align}
and
\begin{align}
\nonumber \cE_2:=\sum_{e \sim E} \mu^2(e) \sum_{\substack{q \\ (q,a)=1}} \psi_0 \left(\frac{q}{Q} \right) & \sum_{\substack{d \sim D \\ (d,a)=1}} \sum_{\substack{r_1, r_2 \sim R \\ (r_1,r_2)=1 \\(r_1 r_2,a e)=1}} \frac{\lambda_{d,r_1} \ov{\lambda_{d,r_2}}}{q d r_1 r_2} \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} qde) \\ (n_1,n_2)=(n_1,r_1)=(n_2,r_2)=1 \\ |n_1-n_2| \geqslant N/(\log x)^{C}}} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum_{1 \leqslant |h| \leqslant H_2} \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) e\left(a h \frac{n_1-n_2}{q d} \cdot \frac{\ov{n_2 r_1}}{n_1 r_2}\right) e\left(\frac{a h}{q d r_1 r_2 n_1}\right).
\end{align}
Note that in $\cE_2$ the conditions $(n_1,n_2)=1$ and $n_1 \equiv n_2 \pmod{q d e}$ imply $(n_1 n_2,q d e)=1$.

\begin{proposition}[Reduction to exponential sums]\label{prop:dispersion}
Let $\alpha_n, \beta_m, \gamma_{q,d}, \lambda_{d,r}$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, $|\gamma_{q,d}| \leqslant \tau(qd)^{B_0}$ and $|\lambda_{d,r}| \leqslant \tau(dr)^{B_0}$. Suppose that $\alpha_n$ is supported on $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}, and that $\lambda_{d,r}$ is supported on $P^{-}(r) \geqslant z_0$. Let
$$
\cS := \sum_{\substack{d \sim D \\ (d,a)=1}} \sum_{\substack{q \sim Q \\ (q,a)=1}} \sum_{\substack{r \sim R \\ (r,a)=1}} \lambda_{d,r} \gamma_{q,d} \sum_{m \sim M} \beta_m \sum_{n \sim N} \alpha_n \left(\mathbbm{1}_{m n \equiv a (\operatorname{mod} q r d)}-\frac{\mathbbm{1}_{(m n, q r d)=1}}{\varphi(q r d)}\right).
$$
Let $A > 0$, $1 \leqslant E \leqslant x$, and let $C = C(A, B_0)$ be sufficiently large. If
$$
N > QDE(\log x)^{C} \qquad \text{and} \qquad M > (\log x)^{C},
$$
then
$$
|\cS| \ll_{A, B_0} \frac{x}{(\log x)^{A}} + M D^{1/2} Q^{1/2} (\log x)^{O_{B_0}(1)} \left(|\cE_1|^{1/2} + |\cE_2|^{1/2}\right).
$$
\end{proposition}
\begin{proof}
This is [\cite{MaynardLargeModuliI}, Proposition 14.4], in the special case that the coefficients $\lambda_{q,d,r}$ of \cite{MaynardLargeModuliI} do not depend on $q$, except that our sum $\cE_2$ differs from the corresponding sum (denoted $E_2$) of \cite{MaynardLargeModuliI} in three aspects: the condition $(r_1 r_2, e)=1$ is present; the condition $(r_2, q d)=1$ is absent; and the phase is written in a different form. We indicate the necessary changes in the proof.

As in the proof of [\cite{MaynardLargeModuliI}, Proposition 14.4], one inserts the conditions $(n,e)=(r,e)=1$ at a negligible cost, splits the sum over $n$ into residue classes $b \pmod{q d e}$, averages over square-free $e \sim E$ and applies Cauchy--Schwarz inequality to the sum over $e,b,m,q,d$. This gives
$$
|\cS|^2 \ll M Q D (\log x)^{O(1)} \left(\cS_1 - 2 \operatorname{Re} \cS_2 + \cS_3 \right) + O\left(\frac{x^2}{(\log x)^{2A}}\right),
$$
where $\cS_1, \cS_2, \cS_3$ are the sums evaluated in [\cite{MaynardLargeModuliI}, Lemmas 14.1--14.3] (with $\eta_{q,d,r} = \lambda_{d,r}$). By [\cite{MaynardLargeModuliI}, Lemmas 14.1--14.2], we have
$$
\cS_1 = \cS_{MT} + O\left(\frac{M N^2}{Q D (\log x)^{2A}} \right), \qquad \cS_2 = \cS_{MT} + O(M|\cE_1|) + O\left(\frac{M N^2}{Q D (\log x)^{2A}} \right),
$$
with the main term $\cS_{MT}$ of [\cite{MaynardLargeModuliI}, Lemma 14.1]. It remains to show that
\begin{equation}\label{eq:S3}
\cS_3 = \cS_{MT} + O(M|\cE_2|) + O\left(\frac{M N^2}{Q D (\log x)^{2A}} \right),
\end{equation}
where we recall that
\begin{align}
\nonumber \cS_3 = \sum_{e \sim E} \mu^2(e) \sum_{\substack{q \\ (q,a)=1}} \psi_0 \left(\frac{q}{Q}\right) \sum_{\substack{d \sim D \\ (d,a)=1}} & \sum_{\substack{r_1, r_2 \sim R \\ (r_1 r_2, a e)=1}} \lambda_{d,r_1} \ov{\lambda_{d,r_2}} \\
\nonumber & \times \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} q d e) \\ (n_1, q d e r_1) = (n_2, q d e r_2)=1}} \alpha_{n_1} \ov{\alpha_{n_2}} \sum_{\substack{m \\ m n_1 \equiv a (\operatorname{mod} q d r_1) \\ m n_2 \equiv a (\operatorname{mod} q d r_2)}} \psi_0 \left(\frac{m}{M}\right).
\end{align}
We follow the proof of [\cite{MaynardLargeModuliI}, Lemma 14.3]. Exactly as there, one may restrict the summation to $(r_1, r_2)=1$, to $(n_1, n_2)=1$ and to $|n_1 - n_2| \geqslant N/(\log x)^C$, at the cost of an error $O(M N^2/(Q D (\log x)^{2A}))$. We deviate from \cite{MaynardLargeModuliI} in two places:

\noindent\textit{(1)} We do not remove the condition $(e, r_1 r_2)=1$. In \cite{MaynardLargeModuliI} this condition is removed at the end of the first part of the proof and re-introduced later in the main term; neither step is needed.

\noindent\textit{(2)} We do not discard the terms with $(q d, r_2)>1$. In \cite{MaynardLargeModuliI} this is done only in order to apply the Chinese remainder theorem in the form of Lemma~\ref{lem:bezout}; we use Lemma~\ref{lem:reciprocity} instead. Indeed, after the above restrictions the hypotheses of Lemma~\ref{lem:reciprocity} are satisfied with $\ell = q d$ and $b = a$, so the two congruences for $m$ are equivalent to $m \equiv \mu \pmod{q d r_1 r_2}$, and Poisson summation [\cite{MaynardLargeModuliI}, Lemma 13.4] gives
$$
\sum_{m \equiv \mu (\operatorname{mod} q d r_1 r_2)} \psi_0 \left(\frac{m}{M}\right) = \frac{M \widehat{\psi}_0(0)}{q d r_1 r_2} + \frac{M}{q d r_1 r_2} \sum_{1 \leqslant |h| \leqslant H_2} \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2} \right) e\left(\frac{h \mu}{q d r_1 r_2} \right) + O(x^{-100}),
$$
where, by Lemma~\ref{lem:reciprocity},
$$
e\left(\frac{h \mu}{q d r_1 r_2} \right) = e\left(a h \frac{n_1 - n_2}{q d} \cdot \frac{\ov{n_2r_1}}{n_1r_2} \right) e\left(\frac{a h}{q d r_1 r_2 n_1}\right).
$$
The terms with $h \neq 0$ contribute $M \cE_2$ to $\cS_3$. In the contribution of the terms with $h = 0$ one inserts, as in \cite{MaynardLargeModuliI}, the factor
$$
\frac{\varphi(q d e)^2 \varphi(q d r_1 r_2)}{\varphi(q d) \varphi(q d e r_1) \varphi(q d e r_2)} = \frac{r_1 r_2 \prod_{p \mid r_1 r_2,\ p \nmid q d}\frac{p - 1}{p}}{r_1 \prod_{p \mid r_1,\ p \nmid q d e}\frac{p - 1}{p} \cdot r_2 \prod_{p \mid r_2,\ p \nmid q d e}\frac{p - 1}{p}},
$$
which in \cite{MaynardLargeModuliI} is $1+O(\log x/z_0)$ and in our situation is exactly equal to $1$, since $(r_1, r_2) = (r_1 r_2, e)=1$. From this point on the argument of \cite{MaynardLargeModuliI} applies verbatim: the conditions $(r_1, r_2)=1$, $(n_1, n_2)=1$ and $|n_1 - n_2| \geqslant N/(\log x)^C$ are removed from the terms with $h = 0$ at the cost of an admissible error, and the condition $n_1 \equiv n_2 \pmod{q d e}$ is replaced by the factor $\frac{1}{\varphi(q d e)}$ by means of the Siegel--Walfisz condition and the large sieve [\cite{MaynardLargeModuliI}, Lemma 13.8]; here the hypothesis $N > Q D E (\log x)^C$ is used. This gives \eqref{eq:S3}, and Proposition~\ref{prop:dispersion} follows.
\end{proof}

\section{The first exponential sum}\label{sec:E1}
The sum $\cE_1$ is easily handled, because the sum over $q$ is an incomplete Kloosterman sum with a smooth weight. The following lemma is a variant of [\cite{MaynardLargeModuliII}, Lemma 5.10].
\begin{lemma}\label{lem:E1}
Let $\eta > 0$ and $1 \leqslant E \leqslant x$, and suppose that
\begin{equation}\label{eq:E1cond}
D R N^{3/2} \leqslant x^{1 - 2 \eta} \qquad \text{and} \qquad Q D R \leqslant x^{1 - 2 \eta}.
\end{equation}
Then for all $1$-bounded sequences $(\alpha_n)$ and $(\lambda_{d,r})$, we have
$$
\cE_1 \ll_\eta \frac{N^2}{Q D x^{\eta}}.
$$
\end{lemma}
\begin{proof}
Fix $e,d,r_1,r_2,n_1,n_2,h$ with $(n_1, d e r_1)=(n_2, d e r_2)=1$ and put $m_0 := d e r_2$. The sum over $q$ in $\cE_1$ is
$$
\Sigma := \sum_{(q,a n_1 n_2)=1} \psi_0 \left(\frac{q}{Q}\right) \frac{1}{q \varphi(q m_0)} \widehat{\psi}_0 \left(\frac{h M}{q d r_1} \right) e\left(\frac{a h \ov{n_1}}{q d r_1}\right).
$$
By Lemma~\ref{lem:bezout} with $(u,v)=(n_1,q d r_1)$ we have
$$
e\left(\frac{a h \ov{n_1}}{q d r_1}\right) = e\left(-\frac{a h \ov{q d r_1}}{n_1} \right) e\left(\frac{a h}{q d r_1 n_1}\right).
$$
Moreover
$$
\frac{1}{\varphi(q m_0)} = \frac{1}{q \varphi(m_0)} \sum_{\substack{g \mid q \\ (g, m_0)=1}} \frac{\mu^2(g)}{\varphi(g)}, \qquad \mathbbm{1}_{(q,a n_2)=1} = \sum_{t \mid (q, a n_2)} \mu(t).
$$
Hence, writing $q = [g,t] q'$,
$$
\Sigma = \frac{1}{\varphi(m_0)} \sum_{(g, m_0 n_1)=1} \frac{\mu^2(g)}{\varphi(g)} \sum_{\substack{t \mid a n_2 \\ (t, n_1)=1}} \mu(t) \sum_{(q', n_1)=1} W\left([g,t] q'\right) e\left(\frac{b \ov{q'}}{n_1}\right),
$$
where $b := -a h \ov{d r_1 [g,t]} \pmod{n_1}$ and
$$
W(q) := \psi_0 \left(\frac{q}{Q}\right) \frac{1}{q^2} \widehat{\psi}_0 \left(\frac{h M}{q d r_1}\right) e\left(\frac{a h}{q d r_1 n_1}\right).
$$
For $q \asymp Q$ we have $|h M/(q d r_1)| \ll H_1 M/(QDR) = (\log x)^5$ and $|a h /(q d r_1 n_1)| \ll 1$, so that the function $f(u) := Q^2 W(Q u)$ is supported on $[1/2, 5/2]$ and satisfies $\|f^{(j)}\|_\infty \ll_j (\log x)^{5j}$. Since $(b, n_1)=(ah, n_1)$, Lemma~\ref{lem:weil} (with $Y = Q/[g,t]$) shows that the innermost sum is
$$
\ll x^{o(1)} Q^{-2} \left(N^{1/2} + \frac{Q}{N}(a h,n_1)\right).
$$
Summing over $g \leqslant 3 Q$ and over the divisors $t$ of $a n_2$ we obtain 
$$
\Sigma \ll x^{o(1)} \frac{1}{\varphi(m_0) Q^{2}} \left(N^{1/2} + Q N^{-1}(a h, n_1)\right).
$$
Therefore, using $\sum_{1 \leqslant |h| \leqslant H_1}(a h, n_1) \ll H_1 \tau(n_1)$,
\begin{align}
\nonumber \cE_1 \ll&\ x^{o(1)} \sum_{e \sim E} \sum_{d \sim D} \sum_{r_1, r_2 \sim R} \frac{1}{d r_1 \varphi(d e r_2)} \sum_{n_1, n_2 \sim N} \sum_{1 \leqslant |h| \leqslant H_1} \frac{1}{Q^{2}} \left(N^{1/2} + \frac{Q}{N}(a h,n_1)\right) \\
\nonumber \ll&\ x^{o(1)} \frac{N^2 H_1}{D Q^2} \left(N^{1/2} + \frac{Q}{N}\right) \\
\nonumber =&\ x^{o(1)} \frac{N^2}{Q D} \cdot \frac{D R N^{3/2} + Q D R}{M N},
\end{align}
and the lemma follows from \eqref{eq:E1cond} and $M N \asymp x$.
\end{proof}

\section{The second exponential sum}\label{sec:E2}
In this section we prove an upper bound for $\cE_2$, which is the most crucial estimate in the proof of Theorem~\ref{thm:typeII} and Theorem~\ref{thm:main} (II).
\begin{proposition}\label{prop:E2}
Let $\vartheta$ be admissible. Let $\eta > 0$ and $C \geqslant 0$ be fixed. Let $M,N,Q,R,D,E \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q \leqslant M, \qquad D \leqslant y_0, \qquad Q D E \leqslant N, \label{eq:P0} \\
& N D \leqslant x^{-3\eta} M E, \label{eq:P1} \\
& E^{7/2} \left(1 + \frac{N}{M}\right)^{1/2} N^{1/2} Q^{1/2} R^{4} \leqslant x^{1-4\eta}, \label{eq:P2} \\
& E^{3} \left(1 + \frac{N}{M}\right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} \leqslant x^{1-4\eta}. \label{eq:P3}
\end{align}
Let $(\alpha_n)$ and $(\lambda_{d,r})$ be $1$-bounded complex sequences such that $\lambda_{d,r}$ is supported on $P^{-}(r) \geqslant z_0$. Then
$$
\cE_2 \ll_{a, \eta} \frac{N^2}{Q D x^{\eta}}.
$$
\end{proposition}
The rest of this section is devoted to the proof. We note that \eqref{eq:P2} implies $R \leqslant x^{1/4}$, and that $H_2 = Q D R^2 (\log x)^5/M \leqslant D R^2 (\log x)^5 \leqslant x^{1/2+o(1)}$ by \eqref{eq:P0}.

\subsection{Passage to the complementary divisor}
The trivial bound for $\cE_2$ is
$$
\sum_{e \sim E} \sum_{d \sim D} \sum_{Q/2 \leqslant q \leqslant 5Q/2} \frac{1}{q d} \sum_{r_1, r_2 \sim R} \frac{1}{r_1 r_2} \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} q d e)}} \sum_{1 \leqslant |h| \leqslant H_2} 1 \ll \frac{N^2 H_2}{Q D},
$$
since $Q D E \leqslant N$. In $\cE_2$ we have 
$$
\left|\frac{a h}{q d r_1 r_2 n_1}\right| \ll \frac{H_2}{Q D R^2 N} \ll \frac{(\log x)^5}{x}.
$$
Hence the factor $e(a h/(q d r_1 r_2 n_1))$ may be replaced by $1$ at the cost of an error
$$
O\left(\frac{N^2 H_2 x^{o(1)}}{Q D x}\right) = O\left(\frac{N^2}{Q D x^{1/3}}\right).
$$

Next, for $d, e, n_1, n_2$, as in $\cE_2$ we have $n_1 \neq n_2$, and the variable $q$ runs over positive integers such that $q d e$ divides $n_1 - n_2$. We write
$$
n_1 - n_2 = q d e f, \qquad f \in \Z \backslash \{0\},
$$
and use $f$ as a variable in place of $q$; thus $q = (n_1 - n_2)/(d e f)$. Since $q \geqslant Q/2$, $d > D$, $e > E$ and $|n_1 - n_2| < N$, we have
$$
1 \leqslant |f| \leqslant F := \frac{2N}{Q D E},
$$
and $(n_1 - n_2)/(q d) = e f$. Therefore
\begin{equation}\label{eq:E2prime}
\cE_2 = \cE_2' + O\left(\frac{N^2}{Q D x^{1/3}}\right),
\end{equation}
where
\begin{align}
\nonumber \cE_2' := \sum_{e \sim E} & \mu^2(e) \sum_{\substack{d \sim D \\ (d,a)=1}} \frac{1}{d} \sum_{1 \leqslant |f| \leqslant F} \sum^{\mathbf{N}}_{n_1, n_2} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum^{\mathbf{R}}_{r_1,r_2} \frac{\lambda_{d, r_1} \ov{\lambda_{d,r_2}}}{r_1 r_2} \sum_{1 \leqslant |h| \leqslant H_2} \frac{1}{q} \psi_0 \left(\frac {q}{Q}\right) \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) e\left(a h e f \frac{\ov{n_2r_1}}{n_1r_2}\right), \qquad q := \frac{n_1 - n_2}{d e f}.
\end{align}
Here $\sum^\mathbf{N}$ denotes a sum over $n_1, n_2 \sim N$ with
\begin{equation}\label{eq:sum_n}
(n_1, n_2) = 1,\ n_1 \equiv n_2 (\operatorname{mod} d e f),\ \frac{n_1 - n_2}{d e f} > 0,\ \left(\frac{n_1 - n_2}{d e f}, a \right) = 1,\ |n_1 - n_2| \geqslant \frac{N}{(\log x)^C},
\end{equation}
and $\sum^\mathbf{R}$ denotes a sum over $r_1, r_2 \sim R$ with
\begin{equation}\label{eq:sum_r}
(r_1, r_2) = 1, \qquad (r_1 r_2, a e) = 1, \qquad (r_1, n_1) = (r_2, n_2) = 1.
\end{equation}
Note that \eqref{eq:sum_n} implies $(n_1 n_2, e) = 1$.

\subsection{Separation of variables and Cauchy--Schwarz inequality}
The variable $q$, which is now a function of $n_1,n_2,d,e,f$, is entangled with $h,r_1,r_2$ through the factor $\widehat{\psi}_0$. We separate them as follows. By the definition of the Fourier transform and the change of variables $t = q \tau$,
$$
\widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) = \int \psi_0(t) e\left(-\frac{t h M}{q d r_1 r_2}\right) \dd t = q \int \psi_0(q \tau) e\left(-\frac{\tau h M}{d r_1 r_2}\right) \dd \tau.
$$
Since $\psi_0(q/Q) \psi_0(q \tau)$ vanishes unless $1/(5Q) \leqslant \tau \leqslant 5/Q$, we get
\begin{equation}\label{eq:separation}
\frac{1}{q} \psi_0\left(\frac{q}{Q}\right) \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) = \int_{1/(5Q)}^{5/Q} \psi_0 \left(\frac{q}{Q}\right) \psi_0(q \tau) e\left(-\frac{\tau h M}{d r_1 r_2} \right) \dd \tau.
\end{equation}
For $\tau \in [1/(5Q), 5/Q]$ and $d \sim D$ we define the $1$-bounded coefficients
$$
\xi(h, r_1, r_2) = \xi_{\tau,d}(h, r_1, r_2) := \frac{R^2 \lambda_{d,r_1} \ov{\lambda_{d,r_2}}}{r_1 r_2} e\left(-\frac{\tau h M}{d r_1 r_2}\right),
$$
which are supported on $r_1, r_2 \sim R$ with $P^{-}(r_1r_2) \geqslant z_0$. Let $\fA$ be the set of pairs $(r_1,r_2)$ with $r_1, r_2 \sim R$, $(r_1, r_2) = 1$ and $P^{-}(r_1 r_2) \geqslant z_0$, and let $\fA = \fA_1 \sqcup \cdots \sqcup \fA_J$ be the partition given by Lemma~\ref{lem:coprime}. For $1 \leqslant j \leqslant J$ and $e,f,n_1,n_2$ with $(n_1, n_2) = 1$ put
$$
I_j(f, n_1, n_2) := \sum_{\substack{(r_1, r_2) \in \fA_j \\ (r_1 r_2, a e) = 1 \\ (r_1, n_1) = (r_2, n_2) = 1}} \sum_{1 \leqslant |h| \leqslant H_2} \xi(h, r_1, r_2) e\left(a h e f \frac{\ov{n_2 r_1}}{n_1 r_2}\right).
$$
Inserting \eqref{eq:separation} into the definition of $\cE_2'$ we obtain
$$
|\cE_2'| \leqslant \frac{1}{R^2} \int_{1/(5Q)}^{5/Q} \sum_{e \sim E} \mu^2(e) \sum_{d \sim D} \frac{1}{d} \sum_{j \leqslant J} \sum_{1 \leqslant |f| \leqslant F} \sum^{\mathbf{N}}_{n_1, n_2} \|\psi_0\|_\infty^2 \left|I_j(f, n_1, n_2)\right| \dd \tau.
$$
For fixed $d$ and $e$ the number of triples $(f, n_1, n_2)$ with $1 \leqslant |f| \leqslant F$ and $n_1, n_2$ satisfying \eqref{eq:sum_n} with $Q/2 \leqslant q \leqslant 5Q/2$ is $\ll N^2/(D E)$, because such a triple is determined by $n_1 \sim N$, $q \in [Q/2, 5Q/2]$ and $f$. By Cauchy--Schwarz inequality, and enlarging the range of summation by positivity, we infer that
\begin{equation}\label{eq:afterCS}
\cE_2' \ll \frac{J}{R^2} \cdot \frac{1}{Q} \cdot E \cdot D \cdot \frac{1}{D} \cdot \left(\frac{N^2}{D E}\right)^{1/2} \sup \cZ^{1/2} = \frac{J N E^{1/2}}{Q D^{1/2} R^2} \sup \cZ^{1/2},
\end{equation}
where the supremum is over $\tau \in [1/(5Q), 5/Q]$, $d \sim D$, square-free $e \sim E$ and $j \leqslant J$, and
\begin{equation}\label{eq:Zdef}
\cZ = \cZ(\tau,d,e,j) := \sum_{1 \leqslant |f| \leqslant F} \sum_{\substack{n_1, n_2 \\ (n_1, n_2) = 1 \\ n_1 \equiv n_2 (\operatorname{mod} e) \\ (n_1 n_2, e) = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) \left|I_j(f, n_1, n_2)\right|^2.
\end{equation}
In passing from \eqref{eq:sum_n} to the conditions in \eqref{eq:Zdef} we have dropped the congruence $n_1 \equiv n_2 \pmod{d f}$ and the conditions involving $q$, but we have kept the congruence modulo $e$. We shall prove that
\begin{equation}\label{eq:Ztarget}
\cZ \ll \frac{R^4 N^2}{D E x^{5\eta/2 -o(1)}}
\end{equation}
uniformly in $\tau,d,e,j$. By \eqref{eq:afterCS}, \eqref{eq:E2prime} and $J = x^{o(1)}$ this gives $\cE_2 \ll N^2/(QD x^{5\eta/4 -o(1)})$, which proves Proposition~\ref{prop:E2}.

\subsection{The diagonal terms}
We expand the square in \eqref{eq:Zdef}. Let $(h, r_1, r_2)$ and $(h', r_1', r_2')$ be two triples occurring in $I_j(f, n_1, n_2)$. Since $(r_1, r_2)$ and $(r_1', r_2')$ belong to the same class $\fA_j$ we have $(r_1, r_2') = (r_1', r_2) = 1$ in addition to $(r_1, r_2) = (r_1', r_2') = 1$; hence
$$
(r_1 r_1', r_2 r_2') = 1.
$$
Together with $(n_1, n_2) = (n_1, r_1 r_1') = (n_2, r_2 r_2') = 1$ this gives $(n_2 r_1 r_1', n_1 r_2 r_2') = 1$, and Lemma~\ref{lem:combine} yields
\begin{equation}\label{eq:Zexpanded}
\cZ = \sum_{\substack{(h, r_1, r_2) \\ (h', r_1', r_2')}} \xi(h, r_1, r_2) \ov{\xi(h', r_1', r_2')} \sum_{1 \leqslant |f| \leqslant F} \sum_{\substack{n_1, n_2 \\ (n_1, n_2) = 1 \\ n_1 \equiv n_2 (\operatorname{mod} e), (n_1 n_2, e) = 1 \\ (n_1, r_1 r_1') = (n_2, r_2 r_2') = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e\left(a e f k \frac{\ov{n_2 \rho}}{n_1 \sigma}\right),
\end{equation}
where
$$
\rho := r_1 r_1', \qquad \sigma := [r_2, r_2'], \qquad k := \frac{h r_1' r_2' - h' r_1 r_2}{(r_2, r_2')},
$$
and the outer sum is over all $h, h'$ with $1 \leqslant |h|, |h'| \leqslant H_2$ and over all pairs $(r_1, r_2)$, $(r_1', r_2')$ in $\fA_j$ which satisfy $(r_1 r_2 r_1' r_2', a e) = 1$. We write $\cZ = \cZ_{=} + \cZ_{\neq}$ according to whether $k = 0$ or $k \neq 0$. If $k = 0$, then $h r_1' r_2' = h' r_1 r_2$. Given $(h, r_1', r_2')$, the integer $h' r_1 r_2$ is determined, and so $(h', r_1, r_2)$ is determined up to $x^{o(1)}$ possibilities by the divisor bound. Thus there are at most $x^{o(1)} H_2 R^2$ pairs of triples with $k = 0$. For each of them the sum over $f, n_1, n_2$ in \eqref{eq:Zexpanded} is trivially $\ll F N (N/E + 1) \ll F N^2/E$. Hence
$$
\cZ_{=} \ll x^{o(1)} H_2 R^2 \frac{F N^2}{E} = x^{o(1)} \frac{R^4 N^3}{M E^2},
$$
because $H_2 F = 2 R^2 N (\log x)^5/(M E)$. By \eqref{eq:P1} we have $N/(M E)\le x^{-3\eta}/D$, so that
\begin{equation}\label{eq:Zdiag}
\cZ_{=} \ll \frac{R^4 N^2}{D E x^{3\eta -o(1)}}.
\end{equation}
This is the only place where the auxiliary modulus $e$ is essential: for $E = 1$ the bound \eqref{eq:Zdiag} would require $N D \leqslant x^{-3\eta} M$.

\subsection{The off-diagonal terms}
We now estimate $\cZ_{\neq}$ by means of Theorem~\ref{thm:DI}. We split the summation in \eqref{eq:Zexpanded} according to the sign $\Theta \in \{\pm{1}\}$ of $a f k$ and according to the sizes of $\rho$ and $\sigma$. Since $R^2 < \rho \leqslant 4R^2$ and $R < \sigma \leqslant 4R^2$, it suffices to consider $O(\log x)$ pairs $(R^{*}, S^{*})$ with
$$
R^2 \leqslant R^{*} \leqslant 2R^2, \qquad R \leqslant S^{*} < 4R^2, \qquad R^{*} < \rho \leqslant 2R^{*}, \qquad S^{*} < \sigma \leqslant 2S^{*}.
$$
Fix $\Theta$, $R^{*}$ and $S^{*}$. In the corresponding terms we have $(r_2, r_2') = r_2 r_2'/\sigma > R^2/(2S^{*})$, so that $|k| \leqslant 8 H_2 R^2/(r_2, r_2') < 16 H_2 S^{*}$, and therefore
$$
1 \leqslant |a e f k| \leqslant N^{*} := 32|a| E F H_2 S^{*} = 64|a| (\log x)^5 \frac{N}{M} R^2 S^{*}.
$$
For integers $n \geqslant 1$, $\rho \sim R^{*}$, $\sigma \sim S^{*}$ we define
$$
b_{n,\rho,\sigma} := \sum\xi(h,r_1,r_2) \ov{\xi(h',r_1',r_2')},
$$
where the sum is over all $f$ with $1 \leqslant |f| \leqslant F$ and all pairs of triples as in \eqref{eq:Zexpanded} such that
$$
r_1 r_1' = \rho, \qquad [r_2, r_2'] = \sigma, \qquad a e f k = \Theta n.
$$
On the support of $b_{n,\rho,\sigma}$ we have $(e, \sigma) = (\rho, \sigma) = 1$. Hence, for $(n_1, e) = 1$, the conditions $(n_1, n_2) = (n_1, r_1 r_1') = (n_2, r_2 r_2') = 1$ in \eqref{eq:Zexpanded} are equivalent to the single condition $(e \rho n_2, \sigma n_1) = 1$. Splitting $n_1 \equiv n_2 \pmod{e}$ into the reduced residue classes $u$ modulo $e$, we see that the part of $\cZ_{\neq}$ under consideration equals
\begin{equation}\label{eq:DIshape}
\sum_{\substack{u (\operatorname{mod} e) \\ (u, e) = 1}} \sum_{n \leqslant N^{*}} \sum_{\rho \sim R^{*}} \sum_{\sigma \sim S^{*}} b_{n,\rho,\sigma} \sum_{\substack{n_1 \equiv u, n_2\equiv u (\operatorname{mod} e) \\ (e \rho n_2, \sigma n_1) = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e\left(\Theta n \frac{\ov{\rho n_2}}{\sigma n_1}\right).
\end{equation}
If $\Theta = -1$ we pass to the complex conjugate, which replaces $b$ by $\ov{b}$. Let $\Psi = \Psi_1 + \Psi_2 + \Psi_3$ be a smooth partition with $\Psi_i$ supported in $[c_i, 1.9 c_i]$ for $c_1 = 0.45$, $c_2 = 0.8$, $c_3 = 1.4$, and let $w(n,\rho,\sigma)$ be a smooth function, compactly supported in $\R_{>0}^3$, which is equal to $1$ on $[1, N^{*}] \times [R^{*}, 2R^{*}] \times [S^{*}, 2S^{*}]$ and satisfies $\partial^{\nu}w \ll_\nu n^{-\nu_3} \rho^{-\nu_4} \sigma^{-\nu_5}$. Then, for each $u$ and each pair $(i, i')$, the inner part of \eqref{eq:DIshape} is a sum of the type considered in Theorem~\ref{thm:DI}, with
$$
(c,d,n,r,s) = (n_1,n_2,n,\rho,\sigma), \qquad g = \Psi_i\left(\frac {c}{N}\right) \Psi_{i'}\left(\frac{d}{N}\right) w(n,r,s),
$$
$$
(\sC,\sD,\sN,\sR,\sS) = (0.99 c_iN, 0.99 c_{i'}N, N^{*}, R^{*}, S^{*}), \qquad \sq = e, \qquad c_0 = d_0 = u.
$$
We now compute the quantity $\sK$ of \eqref{eq:K}. Using $R^{*} \leqslant 2R^2$, $S^{*} < 4R^2$ and $e \leqslant 2E$, we find
$$
\sN + \sR \sS \ll (\log x)^5 \left(1 + \frac{N}{M}\right) R^2 S^{*}, \qquad \sC + \sD \sR \ll N R^2,
$$
and hence
\begin{align}
\nonumber \sq (\sC \sS (\sN + \sR \sS) (\sC + \sD \sR) + \sN \sR \sS) \ll&\ (\log x)^5 \left(1 + \frac{N}{M}\right) E N^2 R^8, \\
\nonumber \sD^2 \sN \sR \ll&\ (\log x)^5 \frac{N}{M} N^2 R^6, \\
\nonumber \sC \sS (\sC \sD \sqrt{\sR})^{2 \vartheta} (\sN + \sR \sS)^{1 - \vartheta} (\sC + \sD \sR)^{1 - 2 \vartheta} \ll&\ (\log x)^5 \left(1 + \frac{N}{M}\right) N^{2 + 2 \vartheta} R^{8 - 6 \vartheta}.
\end{align}
The second term is dominated by the first, and so
\begin{equation}\label{eq:Kbound}
\sK \ll (\log x)^{5/2} \left(1 + \frac{N}{M}\right)^{1/2} \left(E^{1/2} N R^4 + N^{1 + \vartheta} R^{4 - 3 \vartheta}\right).
\end{equation}

Next we estimate $\|b\|_2$. Write $\mathbf{r} := (r_1, r_1', r_2, r_2')$. Since $\xi$ is $1$-bounded, $|b_{n, \rho, \sigma}|$ is at most the number $\nu(n, \rho, \sigma)$ of tuples $(f, h, h', \mathbf{r})$ counted in its definition. Given $(n, \rho, \sigma)$ there are at most $x^{o(1)}$ possibilities for $(f, k, \mathbf{r})$, because $f$ divides $n$, $r_1 r_1' = \rho$, and $r_2, r_2'$ divide $\sigma$. For given $(k, \mathbf{r})$ let $\nu_0(k; \mathbf{r})$ be the number of pairs $(h, h')$ with $1 \leqslant |h|,|h'| \leqslant H_2$ and
$$
h r_1' r_2' - h' r_1 r_2 = k (r_2, r_2').
$$
The solutions $(h, h') \in \Z^2$ of this linear equation form a coset of the lattice generated by the vector $(r_1 r_2/g, r_1' r_2'/g)$, where
$$
g := (r_1 r_2, r_1'r_2') = (r_1, r_1') (r_2, r_2')
$$
in view of $(r_1 r_1', r_2 r_2') = 1$. As $r_1 r_2 > R^2$, we get
$$
\nu_0(k; \mathbf{r}) \leqslant 1 + \frac{2 H_2(r_1, r_1')(r_2, r_2')}{R^2}.
$$
By Cauchy--Schwarz inequality $\nu(n, \rho, \sigma)^2 \leqslant x^{o(1)} \sum \nu_0(k; \mathbf{r})^2$, the sum being over the tuples $(f, k, \mathbf{r})$ compatible with $(n, \rho, \sigma)$. Summing over $(n, \rho, \sigma)$ and using that $\sum_k \nu_0(k; \mathbf{r}) \leqslant (2 H_2)^2$, we obtain
\begin{align}
\nonumber \|b\|_2^2 \ll&\ x^{o(1)} \sum_{1 \leqslant |f| \leqslant F} \sum_{\substack{r_1, r_1', r_2, r_2' \sim R \\ (r_1 r_1', r_2 r_2') = 1}} \left(\max_k \nu_0(k; \mathbf{r})\right) \sum_k \nu_0(k; \mathbf{r}) \\
\nonumber \ll&\ x^{o(1)} F H_2^2 \sum_{\substack{r_1, r_1', r_2, r_2' \sim R \\ (r_1 r_1', r_2 r_2') = 1}} \left(1 + \frac{H_2(r_1, r_1')(r_2, r_2')}{R^2}\right) \\
\nonumber \leqslant&\ x^{o(1)} F H_2^2 \sum_{r_1, r_1', r_2, r_2' \sim R} \left(1 + \frac{H_2(r_1, r_1')(r_2, r_2')}{R^2}\right) \\
\nonumber \ll&\ x^{o(1)} F H_2^2 R^4 \left(1 + \frac{H_2}{R^2}\right),
\end{align}
since $\sum_{r, r' \sim R}(r, r') \ll R^2(\log x)$. By \eqref{eq:P0} we have $H_2/R^2 = Q D (\log x)^5/M \leqslant x^{o(1)}$. Inserting the values of $F$ and $H_2$ we conclude that
\begin{equation}\label{eq:bnorm}
\|b\|_2 \ll x^{o(1)} F^{1/2} H_2 R^2 = x^{o(1)} \frac{(N Q D)^{1/2} R^4}{M E^{1/2}}.
\end{equation}

We apply Theorem~\ref{thm:DI} with $\epsilon$ and $\epsilon_0$ sufficiently small such that $(\sq\sC\sD\sN\sR\sS)^{\epsilon +O(\epsilon_0)} \leqslant x^{\eta/2}$. Summing over the $\varphi(e) \leqslant 2E$ classes $u$, over $(i, i')$, over $\Theta$ and over the $O(\log x)$ pairs $(R^{*},S^{*})$, we deduce from \eqref{eq:Kbound} and \eqref{eq:bnorm} that
\begin{align}
\nonumber \cZ_{\neq} \ll&\ x^{\eta/2 +o(1)} E^{5/2} \left(1+\frac{N}{M}\right)^{1/2} \left(E^{1/2} N R^4 + N^{1 + \vartheta} R^{4 - 3 \vartheta}\right) \frac{(N Q D)^{1/2} R^4}{M E^{1/2}} \\
\nonumber =&\ x^{\eta/2+o(1)} \frac{R^4 N^2}{D E} \cdot \frac{D^{3/2}(1+N/M)^{1/2}}{M N} \left(E^{7/2} N^{1/2} Q^{1/2} R^4 + E^{3} N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta}\right).
\end{align}
By \eqref{eq:P2}, \eqref{eq:P3}, $D \leqslant y_0$ and $M N \asymp x$, the last factor is $\ll x^{-4\eta +o(1)}$. Hence
$$
\cZ_{\neq} \ll \frac{R^4 N^2}{D E x^{7\eta/2 -o(1)}},
$$
and together with \eqref{eq:Zdiag} this proves \eqref{eq:Ztarget}. The proof of Proposition~\ref{prop:E2} is now complete.

\section{Proof of Theorem \ref{thm:typeII}}\label{sec:proofTypeII}
\begin{proof}[Proof of Theorem~\ref{thm:typeII}]
Let $\cS_0$ denote the sum to be estimated. Note that \eqref{eq:T1}, \eqref{eq:T2} and $M N \asymp x$ give
\begin{equation}\label{eq:NM}
\frac{N}{M} \ll x^{\varepsilon/50}, \qquad Q \leqslant N x^{-\varepsilon} \leqslant M, \qquad R \leqslant x^{1/4}, \qquad Q R \leqslant N R x^{-\varepsilon} \leqslant x^{3/4 +\varepsilon/100}.
\end{equation}
If $R \leqslant x^{\varepsilon/2}$, then all moduli $q r$ are at most $4 Q R \leqslant 4 N x^{-\varepsilon/2} \leqslant x^{1/2 -\varepsilon/3}$, and the claim follows from the generalized Bombieri--Vinogradov theorem (see [\cite{BFI}, Theorem 0]). We may therefore assume that $R > x^{\varepsilon/2}$. We write each $r \sim R$ uniquely as $r = d r'$ with $d = \sm(r; z_0)$, so that $P^{+}(d) \leqslant z_0 < P^{-}(r')$. The moduli $q r$ with $d \geqslant y_0$ satisfy $\sm(q r; z_0) \geqslant y_0$, and since the coefficient $\sum_{q r = n} \lambda_q \nu_r$ of a modulus $n$ is bounded by $\tau(n)^{2B_0 +1}$, [\cite{MaynardLargeModuliI}, Lemma 13.10] shows that these moduli contribute $O(x/(\log x)^A)$ to $\cS_0$. We split the remaining range of $d$ into $O(\log x)$ dyadic intervals $d \sim D$, $D \leqslant y_0$ (the same results also hold for $d = 1$); then $r' \sim R'$ for some $R/(2D) \leqslant R' \leqslant R/D$ and $R' \geqslant 1$. For each such $(D, R')$, the corresponding part of $\cS_0$ is a sum $\cS$ as in Proposition~\ref{prop:dispersion}, with $R'$ in place of $R$ and with
$$
\gamma_{q,d} = \lambda_q, \qquad \lambda_{d,r'} = \nu_{d r'} \mathbbm{1}_{P^{+}(d) \leqslant z_0<P^{-}(r')} \mathbbm{1}_{R < d r' \leqslant 2R}.
$$
It suffices to show that each of these sums is $O(x/(\log x)^{A+1})$.

We apply Proposition~\ref{prop:dispersion} with $E = x^{\varepsilon/10}$. Its hypotheses hold, since $N \geqslant Q x^{\varepsilon} > Q D E (\log x)^{C}$ and $M \gg x^{1/2 -\varepsilon/100}$. As $|\alpha_n|, |\lambda_{d,r'}| \leqslant \tau(\cdot)^{B_0} \leqslant x^{o(1)}$, it remains to verify that Lemma~\ref{lem:E1} and Proposition~\ref{prop:E2} (applied to suitably normalized sequences, with $R'$ in place of $R$ and with $\eta = \varepsilon/100$) yield
\begin{equation}\label{eq:E1E2}
\cE_1, \cE_2 \ll \frac{N^2}{Q D x^{\eta -o(1)}},
\end{equation}
because then Proposition~\ref{prop:dispersion} gives $\cS \ll x/(\log x)^{A+1} + M N x^{-\eta/2 +o(1)}$.

For Lemma~\ref{lem:E1} we note that by \eqref{eq:T1}, \eqref{eq:T2} and \eqref{eq:NM}
\begin{align}
\nonumber D R' N^{3/2} \leqslant&\ R N^{3/2} \leqslant \left(x^{1-\varepsilon} N^{-1/2} \right)^{1/4} N^{3/2} \leqslant x^{1/4} N^{11/8} \leqslant x^{15/16 +\varepsilon/50}, \\
\nonumber Q D R' \leqslant&\ Q R \leqslant x^{3/4 +\varepsilon/100},
\end{align}
so that \eqref{eq:E1cond} holds. For Proposition~\ref{prop:E2} we check \eqref{eq:P0}--\eqref{eq:P3}. Condition \eqref{eq:P0} follows from \eqref{eq:NM} and $Q D E \leqslant Q y_0 x^{\varepsilon/10} \leqslant N$. By \eqref{eq:NM},
$$
N D \leqslant x^{\varepsilon/50 +o(1)} M \leqslant x^{-3\eta} M E,
$$
which is \eqref{eq:P1}. Finally, by \eqref{eq:T2}, \eqref{eq:T3} and \eqref{eq:NM},
\begin{align}
\nonumber E^{7/2} \left(1 + \frac{N}{M}\right)^{1/2} N^{1/2} Q^{1/2} R'^{4} \ll&\ x^{7\varepsilon/20 +\varepsilon/100} \cdot x^{1-\varepsilon} \leqslant x^{1-4\eta}, \\
\nonumber E^{3} \left(1 + \frac{N}{M}\right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R'^{4 - 3 \vartheta} \ll&\ x^{3\varepsilon/10 +\varepsilon/100} \cdot x^{1-\varepsilon} \leqslant x^{1-4\eta}.
\end{align}
This proves \eqref{eq:E1E2} and hence Theorem~\ref{thm:typeII}.
\end{proof}

\section{Refining previous Type-II ranges}\label{sec:refine}
In \cite{LRB2602}, Li used various Type-II ranges to study the distribution of primes in arithmetic progressions to large moduli. In the proof of those Type-II ranges, the classical Deshouillers--Iwaniec bound [\cite{DI82Kl}, Theorem 12] is often used. Hence, we can use Theorem~\ref{thm:DI} to refine the bounds proved using [\cite{DI82Kl}, Theorem 12]. The first example is a Fouvry-style Type-II range with absolute values proved by Maynard.
\begin{proposition}[Refined Fouvry-style Type-II estimate]\label{prop:refinedMaynardFouvry}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} < N, \qquad N Q R < x^{1 - \varepsilon}, \qquad Q R < x^{2/3 - \varepsilon}, \qquad Q R^2 < x^{2 - 2 \varepsilon} N^{-1}, \label{eq:refinedMaynardFouvry1} \\
& N^6 Q^3 R^2 < x^{2 - 15 \varepsilon}, \qquad N^6 Q^3 R^4 < x^{3 - 15 \varepsilon}, \label{eq:refinedMaynardFouvry2} \\
& N^{6 - 6 \vartheta} Q^3 R^{2 + 2 \vartheta} < x^{2 - 15 \varepsilon}, \qquad N^{6 - 6 \vartheta} Q^3 R^4 < x^{3 - \vartheta - 15 \varepsilon}, \label{eq:refinedMaynardFouvry3} \\
& Q R < x^{1/2 - 2 \varepsilon} N^{1/2}. \label{eq:refinedMaynardFouvry4}
\end{align}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \left| \Delta(q r) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{MaynardLargeModuliI}, Proposition 12.1]. Taking $\vartheta = 7/32$, the condition \eqref{eq:refinedMaynardFouvry3} reads
$$
N^{75/16} Q^3 R^{39/16} < x^{2 - 15 \varepsilon}, \qquad N^{75/16} Q^3 R^4 < x^{89/32 - 15 \varepsilon}.
$$
Moreover, suppose that
$$
x^{1/2 - \varepsilon} < Q < x^{239/428 - \varepsilon}, \qquad Q^2 x^{-1 + 5 \varepsilon} < N < x^{89/150 - 4 \varepsilon} Q^{-64/75}.
$$
Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \Delta(q) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedMaynardFouvry}]
We follow the proof of [\cite{MaynardLargeModuliI}, Proposition 12.1], with only one change needed: instead of using [\cite{MaynardLargeModuliI}, Lemma 15.1] which is essentially [\cite{DI82Kl}, Theorem 12], we use Theorem~\ref{thm:DI} to refine [\cite{MaynardLargeModuliI}, Lemma 15.2]. In the notation of [\cite{MaynardLargeModuliI}, Chapter 15], we have
\begin{align}
\nonumber \mathscr{F}_{\ell \neq 0} \ll&\ x^{\varepsilon}\left((R T (L + S T)(R + R S) + L S T) + R T (R^2 \sqrt{S})^{2 \vartheta} (L + S T)^{1 - \vartheta} (R + R S)^{1 - 2 \vartheta} + R^2 L S \right)^{1/2} \|b\|_2 \\
\nonumber \ll&\ x^{2 \varepsilon}\left(R N^2 \left(N^4 + \frac{R^2 N^3}{M} \right) (R + R N^2) + R N^2 (R^2 N)^{2 \vartheta} \left(N^4 + \frac{R^2 N^3}{M} \right)^{1 - \vartheta} (R + R N^2)^{1 - 2 \vartheta} + \frac{R^4 N^5}{M} \right)^{1/2} \|b\|_2 \\
\nonumber \ll&\ x^{3 \varepsilon}\left(R^2 N^8 + \frac{R^4 N^8}{x} + R^{2 + 2 \vartheta} N^{8 - 6 \vartheta} + \frac{R^4 N^{8 - 6 \vartheta}}{x^{1 - \vartheta}} +\frac{R^4 N^6}{x} \right)^{1/2} \left(\frac{Q R^4 N^6}{x^2} \right)^{1/2} \\
\nonumber \ll&\ x^{3 \varepsilon}\left(\frac{Q^{1/2} R^3 N^7}{x} + \frac{Q^{1/2} R^4 N^7}{x^{3/2}} + \frac{Q^{1/2} R^{3 + \vartheta} N^{7 - 3 \vartheta}}{x} + \frac{Q^{1/2} R^{4} N^{7 - 3 \vartheta}}{x^{(3 - \vartheta)/2}} \right).
\end{align}
Thus we have $\mathscr{F}_{\ell \neq 0} \ll R^2 N^4/(Q x^{4 \varepsilon})$ provided we have \eqref{eq:refinedMaynardFouvry2}--\eqref{eq:refinedMaynardFouvry3} with $14 \varepsilon$ in place of $15 \varepsilon$. Now the proof of Proposition~\ref{prop:refinedMaynardFouvry} follows from the arguments in [\cite{MaynardLargeModuliI}, Chapter 15].
\end{proof}

The next Type-II estimate is also a refinement of Maynard's Type-II estimate, but Theorem~\ref{thm:DI} does not help here. In the notation of [\cite{MaynardLargeModuliI}, Chapter 16], the two factors of the modulus are split as $d_1 q$ and $d_2 r$ into parts with small and with large prime factors in the proof of [\cite{MaynardLargeModuliI}, Proposition 12.2], the dispersion method is applied with all of $q r$ inside the first Cauchy--Schwarz inequality, and one arrives at the sum $\mathscr{D}$ of [\cite{MaynardLargeModuliI}, Lemma 16.2], with
$$
H = \frac{D Q^2 R^2 (\log x)^5}{M} \ll x^{o(1)} \frac{Q^2 R^2 N}{x}.
$$
In $\mathscr{D}$ the two copies of the modulus are $d q_1 r_1$ and $d q_2 r_2$ with $q_i \sim Q$, $r_i \sim R$, the variables $n_1, n_2 \sim N$ carry the coefficients $\alpha_n$, and $1 \leqslant |h| \leqslant H$. Maynard applies a second Cauchy--Schwarz inequality with $s = q_1 r_1$ and $q_2$ outside and completes the resulting sums over $s$. Here we keep $n_1$ outside as well.
\begin{proposition}[Refined Maynard small factor Type-II estimate]\label{prop:refinedMaynardsmall}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{equation}
N^5 Q^7 R^8 < x^{4 - 13 \varepsilon}, \qquad Q^2 R < x^{1 - 7 \varepsilon}. \label{eq:refinedMaynardsmall}
\end{equation}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \left| \Delta(q r) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedMaynardsmall}]
We follow the proof of [\cite{MaynardLargeModuliI}, Proposition 12.2] and only change the Cauchy--Schwarz inequality in the proof of [\cite{MaynardLargeModuliI}, Lemma 16.2]. We start from the sum $\mathscr{D}_2$ in [\cite{MaynardLargeModuliI}, Lemma 16.2]: we want to show that $\mathscr{D}_2 \ll N^2 x^{-2 \varepsilon}$.

\textbf{Cauchy--Schwarz inequality.} 
Put $s = q_1 r_1$, so that $Q R < s \leqslant 4 Q R$. All conditions involving only $(s, q_2, n_1)$ are absorbed into a coefficient $c(s, q_2, n_1)$, while the remaining conditions involving $r_2$ or $n_2$ are kept in the inner sum. Hence
$$
\mathscr{D}_2 = \sum_{s, q_2, n_1} c(s, q_2, n_1) G(s, q_2, n_1),
$$
with $|c(s,q_2,n_1)| \leqslant \tau(s)/(s q_2)$ and
$$
G(s,q_2,n_1) := \sum_{\substack{r_2 \sim R \\ q_2 r_2 \leqslant B_2 \\ (r_2, a d s) = 1}} \frac{\overline{\eta_{d,r_2,q_2}}}{r_2} \sum_{n_2} \alpha_{n_2} \sum_{1 \leqslant |h| \leqslant H'} e\left(\frac{a h (n_1 - n_2) \overline{d n_2 s}}{n_1 r_2 q_2} \right),
$$
where the sum over $n_2$ carries all conditions in $\mathscr{D}_2$ that involve $n_2$. Choose a fixed smooth function $\psi \geqslant 0$ which is equal to $1$ on $[1,4]$ and supported in a fixed compact subinterval of $(0, \infty)$. Cauchy--Schwarz over $(s, q_2, n_1)$ gives
$$
|\mathscr{D}_2|^2 \ll x^{o(1)} \frac{N}{Q^2 R} \sum_{q_2 \sim Q} \sum_{n_1 \sim N} \sum_{s} \psi\left(\frac {s}{Q R}\right) \left|G(s, q_2, n_1)\right|^2.
$$

\textbf{Expanding the square.}
For two triples $(r_2, n_2, h)$ and $(r_2', n_2', h')$, put
$$
L := n_1 q_2 r_2 r_2', \qquad c' := h(n_1 - n_2) n_2' r_2' - h'(n_1 - n_2') n_2 r_2.
$$
By the property of $\cN$ in \cite{MaynardLargeModuliI}, we have $(n_2', n_1 q_2 r_2) = (n_2, n_1 q_2 r_2') = 1$, and the summation conditions give $(d s, L) = 1$. Consequently, $d s n_2 n_2'$ is invertible modulo $L$, and the product of the two phases is $e(a c' \overline{d s n_2 n_2'}/L)$, with the inverse taken modulo $L$. We remove the condition $(s, a d) = 1$ by M\"{o}bius inversion at the cost of a factor $x^{o(1)}$, and replace $s$ by $e s$ with $e \mid a d$. This gives
$$
|\mathscr{D}_2|^2 \ll x^{o(1)} \frac{N}{Q^2 R^3} \left(\mathscr{D}_{=} + \mathscr{D}_{\neq}\right),
$$
where $\mathscr{D}_{=}$ and $\mathscr{D}_{\neq}$ are the sums over $q_2, n_1, r_2, r_2', n_2, n_2', h, h'$, with $c' = 0$ and $c' \neq 0$, of
$$
\left|\sum_{(s, L) = 1} \psi\left(\frac{e s}{Q R} \right) e\left(\frac{a c' \overline{d e s n_2 n_2'}}{L} \right) \right|.
$$
It suffices to show that $\mathscr{D}_{=} + \mathscr{D}_{\neq} \ll N^3 Q^2 R^3 x^{- 5 \varepsilon}$.

\textbf{The diagonal terms.} Fix $q_2, n_1, h, n_2, r_2$. Since $c' = 0$, we have $h(n_1 - n_2) n_2' r_2' = h'(n_1 - n_2') n_2 r_2$. Since $(r_2, n_2') = 1$, we have $r_2 \mid h(n_1 - n_2) r_2'$, so $r_2/(r_2, h(n_1 - n_2))$ divides $r_2'$, and there are at most $2 (r_2, h(n_1 - n_2)) + 1$ choices of $r_2' \sim R$. Since $(n_1 - n_2', n_2') = (n_1, n_2') = 1$, we have $(n_1 - n_2') \mid h(n_1 - n_2) r_2'$; this leaves at most $2 \tau(|h(n_1 - n_2)| r_2')$ choices of $n_2'$, and then $h'$ is determined. Since $\sum_{r_2 \sim R}(r_2, h(n_1 - n_2)) \ll x^{o(1)} R$, there are $\ll x^{o(1)} Q N \cdot H N R$ terms with $c' = 0$. Bounding the sum over $s$ trivially, we get
$$
\mathscr{D}_{=} \ll x^{o(1)} Q N \cdot H N R \cdot Q R \ll \frac{Q^4 R^4 N^3}{x^{1 - \varepsilon}},
$$
which is $\ll N^3 Q^2 R^3 x^{- 5 \varepsilon}$ by the second condition in \eqref{eq:refinedMaynardsmall} with $6 \varepsilon$ in place of $7 \varepsilon$.

\textbf{The off-diagonal terms.} For $c' \neq 0$, Lemma~\ref{lem:weil} bounds the sum over $s$ by $x^{o(1)} (L^{1/2} + Q R (a c', L)/L)$. Here $L \ll N Q R^2$ and $(a c', L) \leqslant |a| n_1 r_2 r_2' (c', q_2)$, so the second term is $\ll x^{o(1)} R (c', q_2)$. Since $c'$ does not depend on $q_2$, we have $\sum_{q_2 \sim Q}(c', q_2) \ll x^{o(1)} Q$. There are $\ll Q N \cdot R^2 N^2 H^2$ terms, so
$$
\mathscr{D}_{\neq} \ll x^{o(1)} \left(Q^{3/2} R^3 N^{7/2} H^2 + Q R^3 N^3 H^2 \right) \ll \frac{Q^{11/2} R^7 N^{11/2}}{x^{2 - \varepsilon}}.
$$
This is $\ll N^3 Q^2 R^3 x^{- 5 \varepsilon}$ by the first condition in \eqref{eq:refinedMaynardsmall} with $12 \varepsilon$ in place of $13 \varepsilon$.

Now a refined version of [\cite{MaynardLargeModuliI}, Lemma 16.2] is proved, and the proof of Proposition~\ref{prop:refinedMaynardsmall} follows from the arguments in [\cite{MaynardLargeModuliI}, Chapter 16].
\end{proof}

The next three results are refinements of the bilinear Type-II estimates proved by Fouvry \cite{FouvryA2}, Iwaniec and Pomyka{\l}a \cite{IwaniecPomykala}, and Bombieri, Friedlander and Iwaniec \cite{BFI}.
\begin{proposition}[Refined Fouvry small factor Type-II estimate]\label{prop:refinedFouvrysmall}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and any of the following three sets of conditions:
\begin{align}
& \max\left(N^{-1} Q^2 R,\ N^3 Q R^{5/2},\ N^2 Q^{4/3} R^2,\ N^{3 - 3 \vartheta} Q^{1 + \vartheta} R^{5/2 - \vartheta} \right) \leqslant x^{1 - \varepsilon}, \qquad N^{3 - 3 \vartheta} Q^2 R^{3 - \frac{3}{2} \vartheta} \leqslant x^{\frac{3 - \vartheta}{2} - \varepsilon}; \label{eq:refinedFouvrysmallC3} \\
& \max\left(Q^2 R,\ N^{5/2} Q R^{5/2},\ N^{\frac{5}{2}(1 - \vartheta)} Q^{1 + \vartheta} R^{5/2 - \vartheta} \right) \leqslant x^{1 - \varepsilon}; \label{eq:refinedFouvrysmallC4} \\
& \max\left(N Q^2 R,\ N^2 Q R^{5/2},\ N^{2 - \frac{3}{2} \vartheta} Q^{1 + \vartheta} R^{5/2 - \vartheta} \right) \leqslant x^{1 - \varepsilon}. \label{eq:refinedFouvrysmallC5}
\end{align}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{FouvryA2}, Théorème(C.3)--(C.5)].
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedFouvrysmall}]
The proof of Proposition~\ref{prop:refinedFouvrysmall} follows from the arguments in [\cite{FouvryA2}, Paragraphe V], with [\cite{FouvryA2}, Lemme 4] replaced by our Theorem~\ref{thm:DI}. Note that $Q$ and $R$ here are $R$ and $S$ in \cite{FouvryA2}.
\end{proof}

\begin{proposition}[Refined Iwaniec--Pomyka{\l}a Type-II estimate]\label{prop:refinedIP}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& R x^{\varepsilon} < N, \qquad Q^2 R < x^{1 - \varepsilon} N, \label{eq:refinedIP1} \\
& N^3 Q R < x^{1 - \varepsilon}, \qquad N^6 Q^4 R^2 < x^{3 - \varepsilon}, \label{eq:refinedIP2} \\
& N^{6 - 6 \vartheta} Q^{2 + 2 \vartheta} R^2 < x^{2 - \varepsilon}, \qquad N^{6 - 6 \vartheta} Q^4 R^2 < x^{3 - \vartheta - \varepsilon}. \label{eq:refinedIP3}
\end{align}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedIP}]
We follow the proof sketch of [\cite{IwaniecPomykala}, Proposition]. In the notation of [\cite{IwaniecPomykala}, Section 5], we have $H = Q^2 R/M$ and
$$
\mathscr{R}_1 \ll x^{\varepsilon} M Q^{-1} R^{-1} \mathscr{C}_{\beta}(Q, H, N, R)^{1/2}.
$$
Using Theorem~\ref{thm:DI}, we get
$$
\mathscr{C}_{\beta}(Q, H, N, R) \ll (H N Q)^{\varepsilon} \|\beta\|^4 \left(H Q^2 + (\sqrt{H} + N) H N Q \left(N^4 + H N^3 R^{-1} + Q^{2 \vartheta} N^{4 - 2 \vartheta} + Q^{2 \vartheta} H^{1 - \vartheta} N^{3 - 5 \vartheta} R^{\vartheta - 1} \right)^{1/2} \right).
$$
Thus we have $\mathscr{R}_1 \ll \|\beta\|^2 R^{-1} x^{1 - \varepsilon}$ provided that we have
\begin{align}
\nonumber & H^{1/2} M \ll x^{1 - 4 \varepsilon}, \qquad \sqrt{H} \ll N, \\
\nonumber & Q^2 R^2 N^6 \ll x^{2 - 16 \varepsilon}, \qquad Q^4 R^2 N^6 \ll x^{3 - 16 \varepsilon}, \\
\nonumber & Q^{2 + 2 \vartheta} R^2 N^{6 - 6 \vartheta} \ll x^{2 - 16 \varepsilon}, \qquad Q^4 R^2 N^{6 - 6 \vartheta} \ll x^{3 - \vartheta - 16 \varepsilon}.
\end{align}
Now the proof of Proposition~\ref{prop:refinedIP} follows from the arguments in [\cite{BFI}, Section 10].
\end{proof}

\begin{proposition}[Refined Bombieri--Friedlander--Iwaniec second Type-II estimate]\label{prop:refinedBFI2}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{equation}\label{eq:refinedBFI2cond}
R x^{\varepsilon} < N < x^{- \varepsilon} \min\left(\left(\frac{x R}{Q^2} \right)^{1/2},\ \left(\frac{x}{Q} \right)^{2/5},\ \left(\frac{x^2}{Q^{2 + 2 \vartheta}} \right)^{1/(5 - 2 \vartheta)} \right).
\end{equation}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Suppose also that
$$
N^{1 - \varepsilon} \sum_{n}|\alpha_n|^4 \ll \left(\sum_{n}|\alpha_n|^2 \right)^2.
$$
Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{BFI}, Theorem 2]. Taking $\vartheta = 7/32$, the condition \eqref{eq:refinedBFI2cond} reads
$$
R x^{\varepsilon} < N < x^{- \varepsilon} \min\left(\left(\frac{x R}{Q^2} \right)^{1/2},\ \left(\frac{x}{Q} \right)^{2/5},\ \left(\frac{x^{32}}{Q^{39}} \right)^{1/73} \right).
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedBFI2}]
The proof of Proposition~\ref{prop:refinedBFI2} follows from the arguments in [\cite{BFI}, Section 9]. Using our Theorem~\ref{thm:DI}, the term
$$
C (N^2 + H K N) (C + D N^2) + C^2 D N \sqrt{N^2 + H K N} + D^2 H K N^3
$$
in [\cite{BFI}, Lemma 7] can be refined to
$$
C (N^2 + H K N) (C + D N^2) + H K N^3 + C (C D N)^{2 \vartheta} (N^2 + H K N)^{1 - \vartheta} (C + D N^2)^{1 - 2 \vartheta} + D^2 H K N^3.
$$
\end{proof}

The next two results are refinements of the general Type-II$_3$ estimates proved by Bombieri, Friedlander and Iwaniec \cite{BFI2} and Maynard \cite{MaynardLargeModuliI}. We shall use them in Section~\ref{sec:bilinearHB} together with other Type-II$_3$ estimates, including [\cite{676}, Lemma 5] (cannot be refined this way) and [\cite{MaynardLargeModuliI}, Proposition 8.3] (already refined using $\vartheta = 7/32$).
\begin{proposition}[Refined Bombieri--Friedlander--Iwaniec Type-II$_3$ estimate]\label{prop:refinedBFITypeII3}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $K, L, M > x^{\varepsilon}$ and
\begin{equation}\label{eq:refinedBFITypeII3cond}
Q x^{\varepsilon} < K L, \qquad K^2 L^3 < x^{1 - \varepsilon} Q, \qquad K^5 L^2 < x^{2 - \varepsilon}, \qquad K^{5 - 2 \vartheta} L^{2 + 2 \vartheta} < x^{2 - \varepsilon}.
\end{equation}
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_0}$, and assume that $\eta_k, \lambda_l, \alpha_m$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and $\lambda_l$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then,
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{l \sim L} \sum_{m \sim M} \eta_k \lambda_l \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{BFI2}, Theorem 3]. Taking $\vartheta = 7/32$, the condition \eqref{eq:refinedBFITypeII3cond} reads
$$
Q x^{\varepsilon} < K L, \qquad K^2 L^3 < x^{1 - \varepsilon} Q, \qquad K^5 L^2 < x^{2 - \varepsilon}, \qquad K^{73} L^{39} < x^{32 - \varepsilon}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedBFITypeII3}]
The proof of Proposition~\ref{prop:refinedBFITypeII3} follows from the arguments in [\cite{BFI2}, Section 11]. Since 
$$
(K L)^8 = \left(\frac{K^2 L^3}{K L}\right)^3 (K^5 L^2) < x^5,
$$
we have $K L < x^{5/8}$. Using our Theorem~\ref{thm:DI}, the term
$$
C (N^2 + H K N) (C + D N^2) + C^2 D N \sqrt{N^2 + H K N} + D^2 H K N^3
$$
in [\cite{BFI2}, Lemma 16] can be refined to
$$
C (N^2 + H K N) (C + D N^2) + H K N^3 + C (C D N)^{2 \vartheta} (N^2 + H K N)^{1 - \vartheta} (C + D N^2)^{1 - 2 \vartheta} + D^2 H K N^3.
$$
Taking $(C, D, K, H, N) = (2 K L, 2 L, |a|R, H, 2 K)$ as in [\cite{BFI2}, Section 11], this is $\asymp K^5 L^2 + K^{5 - 2 \vartheta} L^{2 + 2 \vartheta}$.
\end{proof}

\begin{proposition}[Refined Maynard Type-II$_3$ estimate]\label{prop:refinedMaynardTypeII3}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $K, L, M > x^{\varepsilon}$ and
\begin{equation}\label{eq:refinedMaynardTypeII3cond}
x^{1/2 - \varepsilon/2} < Q < x^{4/7 - 10 \varepsilon}, \qquad Q x^{\varepsilon} \leqslant K L \leqslant x^{4/7 - \varepsilon}, \qquad L \leqslant K \leqslant (L K)^{3/4}.
\end{equation}
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_0}$, and assume that $\eta_k, \lambda_l, \alpha_m$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and $\eta_k$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then,
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{l \sim L} \sum_{m \sim M} \eta_k \lambda_l \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{remark*}
Proposition~\ref{prop:refinedMaynardTypeII3} enlarges the range of $Q$ in [\cite{MaynardLargeModuliI}, Lemma 8.6] from $Q < x^{127/224 - 10 \varepsilon}$ to $Q < x^{4/7 - 10 \varepsilon}$. The ranges of $Q$ in many results depending on [\cite{MaynardLargeModuliI}, Lemma 8.6], such as [\cite{MaynardLargeModuliI}, Lemmas 8.12 and 8.13] and [\cite{LRB2602}, Lemma 2.16], can be enlarged using Proposition~\ref{prop:refinedMaynardTypeII3}.
\end{remark*}
\begin{proof}[Proof of Proposition~\ref{prop:refinedMaynardTypeII3}]
Write $Q = x^{\theta}$, $L K = x^s$ and $K = (L K)^{\alpha} = x^{\alpha s}$, so that $(1 - \varepsilon)/2 < \theta < 4/7 - 10 \varepsilon$, $\theta + \varepsilon \leqslant s \leqslant 4/7 - \varepsilon$ and $1/2 \leqslant \alpha \leqslant 3/4$. Since $L \leqslant (K L)^{1/2}$, we have $K^3 L^4 + K^2 L^5 \ll (K L)^{7/2} \leqslant x^{2 - 7 \varepsilon/2}$, and Proposition~\ref{prop:refinedBFITypeII3} (with $K$ and $L$ reversed and $\vartheta = 1/2$) can be applied here if $(2 + \alpha)s < 1 + \theta - \varepsilon$.

Otherwise we have $3 \alpha s \geqslant 3(1 + \theta - \varepsilon) - 6 s$, hence $(4 - 3 \alpha)s \leqslant 10 s - 3 - 3 \theta + 3 \varepsilon$. Since $Q < x^{7/10}$ and $Q x^{\varepsilon} \leqslant K L$, we have
$$
Q K = x^{\theta + \alpha s} \leqslant x^{\frac{4}{7} - 10 \varepsilon + \frac{3}{4}(\frac{4}{7} - \varepsilon)} < x^{1 - 2 \varepsilon}, \qquad K L Q^{1/7} \leqslant x^{\frac{4}{7} - \varepsilon + \frac{1}{7}(\frac{4}{7} - 10 \varepsilon)} < x^{32/49} < x^{153/224 - 10 \varepsilon},
$$
$$
K L^4 Q = x^{(4 - 3 \alpha)s + \theta} \leqslant x^{10 s - 3 - 2 \theta + 3 \varepsilon} \leqslant x^{19/7 - 2 \theta + 3 \varepsilon} < x^{57/32 - 10 \varepsilon},
$$
and we can apply [\cite{MaynardLargeModuliI}, Proposition 8.3] here.
\end{proof}

The next two results are refinements of the Type-I/II and Type-I estimates proved by Bombieri, Friedlander and Iwaniec \cite{BFI} \cite{BFI2}. We shall use them in Section~\ref{sec:bilinearHB}.
\begin{proposition}[Refined Bombieri--Friedlander--Iwaniec Type-I/II estimate]\label{prop:refinedBFITypeI-II}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$, $z \leqslant y_0$. Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$ and
\begin{equation}\label{eq:refinedBFITypeI-IIcond}
Q x^{\varepsilon} < K L, \qquad Q M K^4 < x^{2 - \varepsilon}, \qquad Q^{1 + 2 \vartheta} M K^{4 - 4 \vartheta} < x^{2 - \varepsilon}.
\end{equation}
Let $\eta_k, \beta_m$ be complex sequences with $|\eta_n|, |\beta_n| \leqslant \tau(n)^{B_0}$. Let $\mathcal{I}_L \subseteq [L, 2L]$ be an interval. Then,
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{m \sim M} \sum_{l \in \mathcal{I}_L} \eta_k \beta_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}
$$
and
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{m \sim M} \sum_{\substack{l \in \mathcal{I}_L \\ P^{-}(l) \geqslant z}} \eta_k \beta_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{BFI2}, Theorems 5 and 5$^{*}$]. Taking $\vartheta = 7/32$, the condition \eqref{eq:refinedBFITypeI-IIcond} reads
$$
Q x^{\varepsilon} < K L, \qquad Q M K^4 < x^{2 - \varepsilon}, \qquad Q^{23/16} M K^{25/8} < x^{2 - \varepsilon}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedBFITypeI-II}]
The proof of Proposition~\ref{prop:refinedBFITypeI-II} follows from the arguments in [\cite{BFI2}, Section 12]. Using our Theorem~\ref{thm:DI}, the bound
\begin{align}
\nonumber \mathscr{J}^2 \ll&\ Q (K^2 + H K) (Q + M K^2) + Q^2 M K \sqrt{K^2 + H K} + M^2 H K^3 \\
\nonumber \ll&\ K^4 M Q + K^2 M Q^2 + K^3 L^{-1} M^2 Q (\log x)^{2 A}
\end{align}
in [\cite{BFI2}, Section 12] can be refined to
\begin{align}
\nonumber \mathscr{J}^2 \ll&\ Q (K^2 + H K) (Q + M K^2) + H K^3 + Q (Q M K)^{2 \vartheta} (K^2 + H K)^{1 - \vartheta} (Q + M K^2)^{1 - 2 \vartheta} + M^2 H K^3 \\
\nonumber \ll&\ K^4 M Q + K^{4 - 4 \vartheta} M Q^{1 + 2 \vartheta} + K^3 L^{-1} M^2 Q (\log x)^{2 A}.
\end{align}
\end{proof}

\begin{proposition}[Refined Bombieri--Friedlander--Iwaniec bilinear Type-I estimate]\label{prop:refinedBFITypeIbilinear}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$, $z \leqslant y_0$. Let $L, M, Q, R \geqslant 1$ satisfy $L M \asymp x$ and
\begin{equation}\label{eq:refinedBFITypeIbilinearcond}
L > x^{\varepsilon} \max\left(Q, x^{-1} Q R^4, x^{-2} Q^3 R^4 \right), \qquad \min\left(M^2 Q R^2, M (M Q R)^{2 \vartheta} R^{2 - 2 \vartheta} (M + Q R^2)^{1 - 2 \vartheta} \right) < x^{2 - \varepsilon}.
\end{equation}
Let $\eta_k, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\eta_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$. Let $\mathcal{I}_L \subseteq [L, 2L]$ be an interval. Then,
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \left( \sum_{m \sim M} \sum_{l \in \mathcal{I}_L} \beta_m \left(\mathbbm{1}_{l m \equiv a (\operatorname{mod} q r)}-\frac{\mathbbm{1}_{(l m, q r) = 1}}{\varphi(q r)} \right) \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}
$$
and
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \left( \sum_{m \sim M} \sum_{\substack{l \in \mathcal{I}_L \\ P^{-}(l) \geqslant z}} \beta_m \left(\mathbbm{1}_{l m \equiv a (\operatorname{mod} q r)}-\frac{\mathbbm{1}_{(l m, q r) = 1}}{\varphi(q r)} \right) \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $\vartheta = 1/2$, this reduces to [\cite{BFI}, Theorems 5 and 5$^{*}$].
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:refinedBFITypeIbilinear}]
The proof of Proposition~\ref{prop:refinedBFITypeIbilinear} follows from the arguments in [\cite{BFI}, Section 12]. Using our Theorem~\ref{thm:DI}, the term
$$
D (R^2 + H R) (D + C R^2) + D^2 C R \sqrt{R^2 + H R} + C^2 H R^3
$$
in [\cite{BFI}, Lemma 9] can be refined to
$$
D (R^2 + H R) (D + C R^2) + H R^3 + D (C D R)^{2 \vartheta} (R^2 + H R)^{1 - \vartheta} (D + C R^2)^{1 - 2 \vartheta} + C^2 H R^3.
$$
\end{proof}

\section{Proof of Theorem \ref{thm:main} (I)(II)}\label{sec:main}
In this section we deduce Theorem~\ref{thm:main} (I)(II) from Theorem~\ref{thm:typeII} and other available arithmetic information. Following \cite{MaynardLargeModuliI}, we define
$$
S_n := \mathbbm{1}_{n \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(n, q) = 1}}{\varphi(q)}, \qquad S_d(z) := \sum_{\substack{n \sim x/d \\ P^{-}(n) \geqslant z}} S_{dn}.
$$
In this and the next sections, we have $q = q_1 \cdots q_k$ in the definition of $S_n$, where $k \geqslant 2$. We mention that when applying Theorem~\ref{thm:typeII} and other arithmetic information, we often need [\cite{MaynardLargeModuliI}, Lemma 8.11] to remove the dependencies (cross conditions) between variables. We shall omit the details of this process in this and the next sections.

\subsection{Proof of part (I)}
Let $\cQ_1 = \cQ_1(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionmainI}
Q_1^2 Q_2 \leqslant x^{1 - \varepsilon_0}, \qquad Q_1^7 Q_2^{12} \leqslant x^{4 - \varepsilon_0}, \qquad Q_1^{17} Q_2^{18} \leqslant x^{9 - \varepsilon_0}, \qquad Q_1 Q_2 \geqslant x^{1/2 -\varepsilon}.
\end{equation}
For $(Q_1, Q_2) \in \cQ_1$, we also have
\begin{align}\label{eq:conseqmainI}
\nonumber & Q_1 Q_2 < x^{10/19}, \qquad x^{89/150 - 4 \varepsilon} (Q_1 Q_2)^{-64/75} \geqslant x^{1/7 + 9/6650 - 4 \varepsilon}, \\
& Q_1^7 Q_2^9 = (Q_1^7 Q_2^{12})^{11/17} (Q_1^2 Q_2)^{21/17} \leqslant x^{65/17} < x^{4 - 100 \varepsilon}, \qquad Q_1^9 Q_2 \leqslant (Q_1^2 Q_2)^{9/2} < x^{9/2} < x^{32/7 - 100 \varepsilon}.
\end{align}
Since [\cite{MaynardLargeModuliI}, Proposition 7.1] and [\cite{MaynardLargeModuliI}, Proposition 7.3] only require the first two conditions of \eqref{eq:regionmainI}, we only need to show that [\cite{MaynardLargeModuliI}, Proposition 7.2] and [\cite{MaynardLargeModuliI}, Proposition 7.4] hold for $(Q_1, Q_2) \in \cQ_1$.

For [\cite{MaynardLargeModuliI}, Proposition 7.2], we first establish an improved small factor Type-II estimate using our refined Type-II estimates of Maynard \cite{MaynardLargeModuliI}.
\begin{lemma}[Small factor Type-II estimate]\label{lem:smallfactormainI}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_1$. Let $M N \asymp x$ with $x^{\varepsilon/2} \leqslant N \leqslant x^{1/7 + 11\varepsilon}$. Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$. Suppose that $\alpha_n$ is supported on $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta}, we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2,a) = 1}} \left| \Delta(q_1 q_2) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:smallfactormainI}]
Suppose first that $x^{\varepsilon/2} \leqslant N < x^{4/5 - 3 \varepsilon} Q_1^{-7/5} Q_2^{-8/5}$. Clearly Proposition~\ref{prop:refinedMaynardsmall} with $Q = Q_1$ and $R = Q_2$ covers this case.

Suppose next that $x^{4/5 - 3 \varepsilon} Q_1^{-7/5} Q_2^{-8/5} \leqslant N \leqslant x^{1/7 + 11\varepsilon}$. By \eqref{eq:regionmainI} and \eqref{eq:conseqmainI}, we have
$$
(Q_1 Q_2)^2 x^{-1 + 5 \varepsilon} < x^{4/5 - 3 \varepsilon} Q_1^{-7/5} Q_2^{-8/5}, \qquad x^{1/7 + 11\varepsilon} < x^{89/150 - 4 \varepsilon} (Q_1 Q_2)^{-64/75},
$$
and Proposition~\ref{prop:refinedMaynardFouvry} with $Q = 1$ and $R = Q_1 Q_2$ covers this case. Now the proof of Lemma~\ref{lem:smallfactormainI} is completed.
\end{proof}
Using Lemma~\ref{lem:smallfactormainI}, one can easily show that [\cite{MaynardLargeModuliI}, Proposition 7.2] holds for $(Q_1, Q_2) \in \cQ_1$. Since we have \eqref{eq:conseqmainI}, [\cite{MaynardLargeModuliI}, Proposition 7.4] also holds for $(Q_1, Q_2) \in \cQ_1$ by the variant of [\cite{MaynardLargeModuliI}, Proposition 7.2] with $(Q_1, Q_2) \in \cQ_1$ and the arguments in [\cite{MaynardLargeModuliI}, Chapter 11].

\subsection{Proof of part (II)}
Let $\cQ_2 = \cQ_2(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionmainII}
Q_1^2 Q_2 \leqslant x^{1-\varepsilon_0}, \qquad Q_1^{16} Q_2^{107} \leqslant x^{41/2 -\varepsilon_0}, \qquad x^{1/2 -\varepsilon} \leqslant Q_1 Q_2 \leqslant x^{8/15 -\varepsilon_0}.
\end{equation}
For $(Q_1, Q_2) \in \cQ_2$, we also have
\begin{align}\label{eq:conseqmainII}
\nonumber Q_2 = \left(\frac{Q_1^{16} Q_2^{107}}{(Q_1 Q_2)^{16}}\right)^{1/91} \leqslant x^{25/182 + \varepsilon}, \qquad & Q_1^{128} Q_2^{278} = (Q_1 Q_2)^{128} Q_2^{150} \leqslant x^{121309/1365 +22 \varepsilon_0}, \\
Q_1^3 Q_2^2 = (Q_1^2 Q_2) (Q_1 Q_2) \leqslant x^{23/15 -2\varepsilon_0}, \qquad & Q_1^{11} Q_2^{12} = (Q_1^{16} Q_2^{107})^{1/91} (Q_1 Q_2)^{985/91} \leqslant x^{6 - 1/546}.
\end{align}

By a Harman's sieve argument as in [\cite{MaynardLargeModuliI}, Chapter 7], we only need to show the following four propositions:
\begin{proposition}[Type-II estimate]\label{prop:mainII1}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_2$. Let $P_1, \ldots, P_J \geqslant x^{1/7 +10\varepsilon}$ be such that $P_1 \cdots P_J \ll x$ and
$$
x^{3/7 +\varepsilon} \leqslant \prod_{j \in \cJ} P_j \leqslant x^{4/7 -\varepsilon}
$$
for some subset $\cJ \subseteq \{1, \ldots, J\}$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J}(p_J) \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Sieve asymptotics]\label{prop:mainII2}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_2$. Let $x^{3/7 +\varepsilon} \geqslant P_1 \geqslant \cdots \geqslant P_r \geqslant x^{1/7 +10\varepsilon}$ be such that $P_1 \cdots P_r \leqslant x^{5/7}$ and such that either $r = 1$ or $P_r \leqslant x^{1/4 +\varepsilon}$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_r \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_r}(x^{1/7 +10\varepsilon}) \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_r^{\alpha_r} \leqslant B$ for some constants $\alpha_1, \ldots, \alpha_r$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$. Moreover, we also have the related estimate
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} S_{1}(x^{1/7 +10\varepsilon}) \ll_{A} \frac{x}{(\log x)^A}.
$$
\end{proposition}

\begin{proposition}[Numbers with four or more prime factors]\label{prop:mainII3}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_2$. Let $J \geqslant 4$ and $P_1 \geqslant \cdots \geqslant P_J \geqslant x^{1/7 +10\varepsilon}$ with $P_1 \cdots P_J \asymp x$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J} \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Numbers with three prime factors]\label{prop:mainII4}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_2$. Let $P_1, P_2, P_3 \in [x^{1/4}, x^{3/7 +\varepsilon}]$ with $P_1 P_2 P_3 \asymp x$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, p_2, p_3 \\ p_i \sim P_i \forall i}} S_{p_1 p_2 p_3} \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} p_2^{\alpha_2} p_3^{\alpha_3} \leqslant B$ for some constants $\alpha_1, \alpha_2, \alpha_3$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:mainII1}]
We can write $S_{p_1 \cdots p_J}(p_J)$ as a sum of $S_{p_1 \cdots p_{J'}}$ with $J \leqslant J' \leqslant 6$ by a splitting argument, hence we can assume that $P_1 \cdots P_J \asymp x$. Since $Q_1 Q_2 < x^{8/15} < x^{4/7 - \varepsilon}$, [\cite{MaynardLargeModuliI}, Lemma 8.13] (refined using Proposition~\ref{prop:refinedMaynardTypeII3}) gives the desired result for $Q_1 Q_2 x^{\varepsilon} < \prod_{j \in \cJ} P_j \leqslant x^{4/7 -\varepsilon}$. Now we can assume that $x^{1/2} \ll \prod_{j \in \cJ} P_j \leqslant Q_1 Q_2 x^{\varepsilon}$ by symmetry. In this case we apply Theorem~\ref{thm:typeII} with $Q = Q_1$, $R = Q_2$, $m = \prod_{j \in \cJ} p_j$ and $n = \prod_{j \notin \cJ} p_j$. By \eqref{eq:regionmainII} and \eqref{eq:conseqmainII}, we have
\begin{align}
\nonumber & N \gg \frac{x^{1-\varepsilon}}{Q_1 Q_2} \geqslant Q_1 x^{\varepsilon_0 - \varepsilon}, \qquad N \ll x^{1/2}, \\
\nonumber & N^{1/2} Q_1^{1/2} Q_2^4 \ll x^{1/4}(Q_1^{16} Q_2^{107})^{1/32} Q_2^{21/32} \leqslant x^{1/4 + 41/64 + 75/832 -\varepsilon_0/32 + \varepsilon} \ll x^{51/52 + \varepsilon}, \\
\nonumber & N^{23/32} Q_1^{1/2} Q_2^{107/32} \ll x^{23/64} (Q_1^{16} Q_2^{107})^{1/32} \leqslant x^{1 -\varepsilon_0/32}.
\end{align}
Hence \eqref{eq:T1}--\eqref{eq:T3} hold and Proposition~\ref{prop:mainII1} follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mainII2}]
Note that Proposition~\ref{prop:mainII2} is a combination of a Type-I/II estimate and a small factor Type-II estimate. We first establish an improved small factor Type-II estimate using Type-II estimates of Fouvry \cite{FouvryA2} and Iwaniec--Pomyka{\l}a \cite{IwaniecPomykala}, and our refined Type-II estimate of Maynard \cite{MaynardLargeModuliI}.

\begin{lemma}[Small factor Type-II estimate]\label{lem:smallfactormainII}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ_2$. Let $M N \asymp x$ with $x^{\varepsilon/2} \leqslant N \leqslant x^{1/7 + 11\varepsilon}$. Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$. Suppose that $\alpha_n$ is supported on $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta}, we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2,a) = 1}} \lambda_{q_1} \nu_{q_2} \Delta(q_1 q_2) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:smallfactormainII}]
Suppose first that $x^{\varepsilon/2} \leqslant N \leqslant (Q_1 Q_2)^2 x^{-1 + 5 \varepsilon}$. We apply Proposition~\ref{prop:refinedFouvrysmall} \eqref{eq:refinedFouvrysmallC4} with $\vartheta = 1/2$, $Q = Q_1$ and $R = Q_2$. We need
$$
\max\left(Q_1^2 Q_2, N^{5/2} Q_1 Q_2^{5/2}, N^{5/4} Q_1^{3/2} Q_2^2 \right) \leqslant x^{1 - \varepsilon}.
$$
By \eqref{eq:regionmainII}, we have
\begin{align}
\nonumber & N^{5/2} Q_1 Q_2^{5/2} \leqslant (Q_1 Q_2)^{6} Q_2^{3/2} x^{-5/2 + 25\varepsilon/2} \leqslant x^{16/5 + 75/364 - 5/2 - 6 \varepsilon_0 + 16 \varepsilon} =  x^{1649/1820 - 6 \varepsilon_0 + 16 \varepsilon}, \\
\nonumber & N^{5/4} Q_1^{3/2} Q_2^2 \leqslant (Q_1 Q_2)^{4} Q_2^{1/2} x^{-5/4 + 25\varepsilon/4} \leqslant x^{32/15 + 25/364 - 5/4 - 4 \varepsilon_0 + 8 \varepsilon} = x^{2599/2730 - 4 \varepsilon_0 + 8 \varepsilon},
\end{align}
and the required condition is satisfied.

Suppose next that $(Q_1 Q_2)^2 x^{-1 + 5 \varepsilon} < N \leqslant Q_2 x^{2 \varepsilon}$. Since $Q_1^{128} Q_2^{278} \leqslant x^{121309/1365 +22 \varepsilon_0} \ll x^{89 - 900 \varepsilon}$ by \eqref{eq:conseqmainII}, we have
$$
Q_2 x^{2 \varepsilon} < x^{89/150 - 4 \varepsilon} (Q_1 Q_2)^{-64/75}.
$$
Now Proposition~\ref{prop:refinedMaynardFouvry} covers this case.

Suppose now that $Q_2 x^{2 \varepsilon} < N \leqslant x^{1/7 + 11\varepsilon}$. We apply Proposition~\ref{prop:refinedIP} with $\vartheta = 1/2$, $Q = Q_1$ and $R = Q_2$. We need
$$
Q_1^2 Q_2 < x^{1 - \varepsilon} N, \qquad N^3 Q_1 Q_2 < x^{1 - \varepsilon}, \qquad N^6 Q_1^4 Q_2^2 < x^{3 - \varepsilon}, \qquad N^3 Q_1^3 Q_2^2 < x^{2 - \varepsilon}, \qquad N^3 Q_1^4 Q_2^2 < x^{5/2 - \varepsilon}.
$$
By \eqref{eq:regionmainII} and \eqref{eq:conseqmainII}, we have
\begin{align}
\nonumber & Q_1^2 Q_2 \leqslant x^{1 - \varepsilon_0} < x^{1 - \varepsilon} N, \\
\nonumber & N^3 Q_1 Q_2 \leqslant x^{3/7 + 8/15 + 33 \varepsilon} = x^{101/105 + 33 \varepsilon} < x^{1 - \varepsilon}, \\
\nonumber & N^6 Q_1^4 Q_2^2 \leqslant x^{6/7 + 2 - 2 \varepsilon_0 + 66 \varepsilon} = x^{20/7 - 2 \varepsilon_0 + 66 \varepsilon} < x^{3 - \varepsilon}, \\
\nonumber & N^3 Q_1^3 Q_2^2 \leqslant x^{3/7 + 23/15 - 2 \varepsilon_0 + 33 \varepsilon} = x^{206/105 - 2 \varepsilon_0 + 33 \varepsilon} < x^{2 - \varepsilon}, \\
\nonumber & N^3 Q_1^4 Q_2^2 \leqslant x^{3/7 + 2 - 2 \varepsilon_0 + 33 \varepsilon} = x^{17/7 - 2 \varepsilon_0 + 33 \varepsilon} < x^{5/2 - \varepsilon},
\end{align}
and the required condition is satisfied. Now the proof of Lemma~\ref{lem:smallfactormainII} is completed.
\end{proof}

With Proposition~\ref{prop:mainII1} and Lemma~\ref{lem:smallfactormainII}, Proposition~\ref{prop:mainII2} can be proved in a same way of [\cite{MaynardLargeModuliI}, Proposition 7.2] with several modifications. The absolute values are replaced by bilinear weights, and the conditions on $(Q_1, Q_2)$ in \cite{MaynardLargeModuliI} are replaced by $(Q_1, Q_2) \in \cQ_2$. In [\cite{MaynardLargeModuliI}, Lemma 10.4] we replace the condition $N \leqslant x^{3/7 + \varepsilon} x/(Q_1 Q_2)^{15/8}$ by $N \leqslant x^{3/7 + 2 \varepsilon}$, and we have
\begin{align}
\nonumber & K L \gg \frac{x}{N} \geqslant x^{4/7 - 2 \varepsilon} \gg Q_1 Q_2 x^{\varepsilon}, \\
\nonumber & K^3 Q_1 Q_2 = \frac{K^4 Q_1 Q_2 N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1 + 8/15 + 3/7 - \varepsilon_0 + 6 \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon}, \\
\nonumber & K (Q_1 Q_2)^2 = \frac{K^2 (Q_1 Q_2)^2 N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1/2 + 16/15 + 3/7 - 2 \varepsilon_0 + 4 \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon}.
\end{align}
In [\cite{MaynardLargeModuliI}, Proposition 10.1] we replace the condition $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ by $D E P > x^{\varepsilon}$. Proposition~\ref{prop:mainII2} now follows from the arguments in [\cite{MaynardLargeModuliI}, Chapter 10].
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mainII3}]
Since $Q_1 Q_2 < x^{8/15} < x^{4/7 - 5\varepsilon}$, Proposition~\ref{prop:mainII3} follows easily from the arguments in [\cite{MaynardLargeModuliI}, Chapter 9] using Proposition~\ref{prop:mainII1} and [\cite{MaynardLargeModuliI}, Proposition 8.3], with only two modifications needed: In \textit{Case 1} ($J = 4$) we have
$$
Q_1 Q_2 K L^4 < x^{8/15} P_1 P_4 (P_2 P_3)^{3/2} \ll x^{8/15 + 1 + 3/14 + 2\varepsilon} = x^{367/210 + 2\varepsilon} < x^{57/32 - 10 \varepsilon}.
$$
In \textit{Case 2} ($J = 5$) we have
$$
Q_1 Q_2 K L^4 < x^{8/15} \frac{(P_1 P_2 P_3 P_4 P_5)^{4/3}}{(P_4 P_5)^{1/3}} \ll x^{8/15 + 4/3 - 2/21} = x^{62/35} < x^{57/32 - 10 \varepsilon}.
$$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mainII4}]
Since we have \eqref{eq:conseqmainII}, Proposition~\ref{prop:mainII4} follows from [\cite{Lichtman2}, Proposition 12.2], Proposition~\ref{prop:mainII3}, a variant of [\cite{MaynardLargeModuliI}, Proposition 10.1] proved using Lemma~\ref{lem:smallfactormainII} (with absolute values replaced by bilinear weights, $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ replaced by $D E P > x^{\varepsilon}$, and conditions on $(Q_1, Q_2)$ in \cite{MaynardLargeModuliI} replaced by $(Q_1, Q_2) \in \cQ_2$) and the arguments in [\cite{MaynardLargeModuliI}, Chapter 11].
\end{proof}

\section{From bilinear to multilinear I: Harman's sieve}\label{sec:multilinear1}
In the next three sections, we show that one can get results better than Corollary~\ref{cor:multilinear} for multilinear weights by grouping divisors in different ways. We still need combinatorial decompositions to produce primes, but the Harman's sieve arguments in [\cite{MaynardLargeModuliI}, Chapter 7] break down at $8/15$ since we cannot handle the sum of numbers with three balanced prime factors beyond this point. Fortunately, we can still produce primes when the Type-II range is wide enough. In the first two of the next three sections, we shall use a simple form of Harman's sieve to produce primes. The following proposition shows that a Type-II range $[1/3 - \delta, 1/2 + \delta]$ for any $\delta > 0$ would be enough to apply Harman's sieve.

\begin{proposition}[A simple Harman's sieve]\label{prop:simpleHarman}
Let $A > 0$, $k \geqslant 2$, $q_1 \cdots q_k \leqslant x^{3/5}$ and $0 < \delta \leqslant 1/100$. Let $M, N, Q_i \geqslant 1$ satisfy $M N \asymp x$. Let $\alpha_n, \beta_m, \lambda_i(q)$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_i(n)| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Suppose that for $x^{1/3 - \delta} \leqslant N \leqslant x^{1/2 + \delta}$ we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \Delta(q_1 \cdots q_k) \ll_{A} \frac{x}{(\log x)^A}
$$
with $\Delta(q)$ as in \eqref{eq:Delta}. Then,
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \sum_{p \sim x} S_p \ll_{A} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}
Since $\sum_{p \sim x} S_p = S_1(2x^{1/2})$, we can apply Buchstab's identity repeatedly (see [\cite{LRB2602}, Lemma 2.13]) to get two types of sums:
$$
\sum_{\substack{x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta}}} S_{p_1 \cdots p_j}(x^{\delta/4}) \qquad \text{and} \qquad \sum_{\substack{x^{\delta/4} \leqslant p_{j+1} < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta} \leqslant p_1 \cdots p_{j+1}}} S_{p_1 \cdots p_{j+1}}(p_{j+1}).
$$
For the second type of sums, we have
$$
2 x^{1/3 - \delta} \leqslant p_1 \cdots p_{j+1} < p_1 \cdots p_j^2 \leqslant (p_1 \cdots p_j)^2 < 4 x^{2/3 - 2 \delta}.
$$
Since the sum counts numbers of the form $p_1 \cdots p_{j+1} d$ with $P^{-}(d) \geqslant p_{j+1}$, we can use our assumption with $n = p_1 \cdots p_{j+1}$ when $p_1 \cdots p_{j+1} \leqslant 2 x^{1/2}$ and $n = d$ when $p_1 \cdots p_{j+1} > 2 x^{1/2}$. Clearly $\alpha_n$ satisfies the Siegel--Walfisz condition \eqref{eq:SW} in both cases. Now we have
$$
\sum_{\substack{x^{\delta/4} \leqslant p_{j+1} < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta} \leqslant p_1 \cdots p_{j+1}}} S_{p_1 \cdots p_{j+1}}(p_{j+1}) \ll \frac{x}{(\log x)^A}
$$
for all $j$.

For the first type of sums, we apply [\cite{MaynardLargeModuliI}, Lemma 10.2] with $z_1 = x^{\delta/4}$, $z_2 = z_0$ and $y = 2 x^{1/3 - \delta}$ to get another two types of sums:
$$
\sum_{\substack{x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta}}} \sum_{d < 2 x^{1/3 - \delta}} \alpha_d \sum_{\substack{p_1 \cdots p_j d m \sim x \\ P^{-}(m) \geqslant z_0}} S_{p_1 \cdots p_j d m}
$$
and
$$
\sum_{\substack{x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta}}} \sum_{z_0 \leqslant p < x^{\delta/4}} \sum_{\substack{d < 2 x^{1/3 - \delta} \leqslant d p \\ P^{-}(d) > p }} \beta_d \sum_{\substack{p_1 \cdots p_j p d m \sim x \\ P^{-}(m) \geqslant p}} S_{p_1 \cdots p_j p d m},
$$
where $\alpha_d$, $\beta_d$ are $1$-bounded and supported on $P^{-}(d) \geqslant z_0$. For the sum over $p_1 \cdots p_j p d m$, we have
$$
2 x^{1/3 - \delta} \leqslant d p < 2 x^{1/3 - \delta + \delta/4}.
$$
Similarly, we can use our assumption with $n = d p$ and get
$$
\sum_{\substack{x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j < 2 x^{1/3 - \delta}}} \sum_{z_0 \leqslant p < x^{\delta/4}} \sum_{\substack{d < 2 x^{1/3 - \delta} \leqslant d p \\ P^{-}(d) > p }} \beta_d \sum_{\substack{p_1 \cdots p_j p d m \sim x \\ P^{-}(m) \geqslant p}} S_{p_1 \cdots p_j p d m} \ll \frac{x}{(\log x)^A}
$$
for all $j$. The same bound also holds for the part of the sum over $p_1 \cdots p_j d m$ with $p_1 \cdots p_j d \geqslant 2 x^{1/3 - \delta}$, since we have
$$
2 x^{1/3 - \delta} \leqslant p_1 \cdots p_j d < 4 x^{2/3 - 2 \delta}.
$$
Finally, we can use the Fundamental Lemma of the sieve [\cite{MaynardLargeModuliI}, Lemma 10.3] to handle the part of the sum over $p_1 \cdots p_j d m$ with $p_1 \cdots p_j d < 2 x^{1/3 - \delta}$. We have
\begin{align}
\nonumber &\ \sum_{\substack{x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2} \\ p_1 \cdots p_j d < 2 x^{1/3 - \delta}}} \alpha_d \sum_{\substack{p_1 \cdots p_j d m \sim x \\ P^{-}(m) \geqslant z_0}} S_{p_1 \cdots p_j d m} \\
\nonumber =&\ \sum_{l < 2 x^{1/3 - \delta}} c_l \sum_{\substack{l m \sim x \\ P^{-}(m) \geqslant z_0}} S_{l m}, \qquad c_l = \sum_{\substack{l = p_1 \cdots p_j d \\ x^{\delta/4} \leqslant p_j < \cdots < p_1 < x^{1/2}}} \alpha_d.
\end{align}
Using [\cite{MaynardLargeModuliI}, Lemma 10.3] for each $\sum_{\substack{l m \sim x \\ P^{-}(m) \geqslant z_0}} S_{l m}$ and summing over $q_1, \ldots, q_k$ and $l$, we obtain
\begin{align}
\nonumber \sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) & \sum_{l < 2 x^{1/3 - \delta}} c_l \sum_{\substack{l m \sim x \\ P^{-}(m) \geqslant z_0}} S_{l m} \\
\nonumber \ll&\ x (\log x)^{O(1) - \log \log x} + x^{3/5 + 1/3} y_0 (\log x)^{O(1)} \\ 
\nonumber \ll&\ \frac{x}{(\log x)^A},
\end{align}
since $q_1 \cdots q_k \leqslant x^{3/5}$. Now the proof of Proposition~\ref{prop:simpleHarman} is completed.
\end{proof}

With Proposition~\ref{prop:simpleHarman}, we reduce the original problem to proving a Type-II range $[1/3 - \delta, 1/2 + \delta]$. Apart from Theorem~\ref{thm:typeII}, we also need the following Type-II information input from the work of Lichtman \cite{Lichtman3} and Pascadi \cite{Pascadi2}.
\begin{lemma}[Trilinear Type-II estimates]\label{lem:typeIImulti}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R, S \geqslant 1$ satisfy $M N \asymp x$ and any of the following two sets of conditions holds:
\begin{align}
\nonumber & Q x^{\varepsilon} \leqslant N, \qquad N^2 R S^2 \leqslant x^{1 - \varepsilon}, \qquad N Q R^5 S^2 \leqslant x^{2 - \varepsilon}, \qquad N^{1 + 2 \vartheta} Q R^{5 - 2 \vartheta} S^{2 + 2 \vartheta} \leqslant x^{2 - \varepsilon}; \\
\nonumber & Q x^{\varepsilon} \leqslant N, \qquad N^2 R S^2 \leqslant x^{1 - \varepsilon}, \qquad N^{\frac{2 + \vartheta}{2 - 2 \vartheta}} R^{\frac{4 - 5 \vartheta}{2 - 2 \vartheta}} S \leqslant x^{1 - \varepsilon}, \qquad N^{\frac{1 + \vartheta}{1 - \vartheta}} Q^{\frac{1 - 3 \vartheta}{1 - \vartheta}} R^5 S^2 \leqslant x^{2 - \varepsilon}.
\end{align}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r, \eta_s$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n|, |\eta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{r \sim R} \sum_{\substack{s \sim S \\ (q r s,a) = 1}} \lambda_q \nu_r \eta_s \Delta(q r s) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, suppose that any of the following two sets of conditions holds:
\begin{align}
\nonumber & Q x^{\varepsilon} \leqslant N, \qquad N^2 R \leqslant x^{1 - \varepsilon}, \qquad N Q R^5 \leqslant x^{2 - \varepsilon}, \qquad N^{1 + 2 \vartheta} Q R^{5 - 2 \vartheta} \leqslant x^{2 - \varepsilon}; \\
\nonumber & Q x^{\varepsilon} \leqslant N, \qquad N^2 R \leqslant x^{1 - \varepsilon}, \qquad N^{\frac{2 + \vartheta}{2 - 2 \vartheta}} R^{\frac{4 - 5 \vartheta}{2 - 2 \vartheta}} \leqslant x^{1 - \varepsilon}, \qquad N^{\frac{1 + \vartheta}{1 - \vartheta}} Q^{\frac{1 - 3 \vartheta}{1 - \vartheta}} R^5 \leqslant x^{2 - \varepsilon}.
\end{align}
Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}
This follows from [\cite{Lichtman3}, Proposition 5.2] and [\cite{Pascadi2}, Proposition 4.4].
\end{proof}

Now, we have three different Type-II ranges generated by Theorem~\ref{thm:typeII} and Lemma~\ref{lem:typeIImulti}:
\begin{align}
& \left[Q x^{\varepsilon},\ x^{-\varepsilon} \min\left(x^{1/2 + 101 \varepsilon/100},\ x^2 Q^{-1} R^{-8},\ x^{\frac{2}{1 + 2 \vartheta}} Q^{-\frac{1}{1 + 2 \vartheta}} R^{-\frac{8 - 6 \vartheta}{1 + 2 \vartheta}} \right) \right], \label{eq:TypeIIrange14} \\
& \left[Q x^{\varepsilon},\ x^{-\varepsilon} \min\left(x^{1/2} R^{-1/2} S^{-1},\ x^2 Q^{-1} R^{-5} S^{-2},\ x^{\frac{2}{1 + 2 \vartheta}} Q^{-\frac{1}{1 + 2 \vartheta}} R^{-\frac{5 - 2 \vartheta}{1 + 2 \vartheta}} S^{-\frac{2 + 2 \vartheta}{1 + 2 \vartheta}} \right) \right], \label{eq:TypeIIrangeLichtman} \\
& \left[Q x^{\varepsilon},\ x^{-\varepsilon} \min\left(x^{1/2} R^{-1/2} S^{-1},\ x^{\frac{2 - 2 \vartheta}{2 + \vartheta}} R^{-\frac{4 - 5 \vartheta}{2 + \vartheta}} S^{-\frac{2 - 2 \vartheta}{2 + \vartheta}},\ x^{\frac{2 - 2 \vartheta}{1 + \vartheta}} Q^{-\frac{1 - 3 \vartheta}{1 + \vartheta}} R^{-\frac{5 - 5 \vartheta}{1 + \vartheta}} S^{-\frac{2 - 2 \vartheta}{1 + \vartheta}} \right) \right]. \label{eq:TypeIIrangePascadi}
\end{align}
Hence, we can get multilinear results for primes if we can group $Q_1, \ldots, Q_k$ into $Q, R$ or $Q, R, S$ in different ways such that the union of available Type-II ranges from \eqref{eq:TypeIIrange14}--\eqref{eq:TypeIIrangePascadi} covers $[1/3 - \delta, 1/2 + \delta]$ for some $\delta > 0$. This leads to a set of linear inequalities on $\theta_i := \log Q_i / \log x$. The complete explicit region of the solution of such inequalities is extremely complicated, see [\cite{LRB2602}, Section 5] for similar things. We shall prove a subregion of all solutions for the trilinear case and only indicate special solution values for the quadrilinear and quintilinear cases.

\begin{theorem}\label{thm:trilinear1}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $Q_1, Q_2, Q_3 \geqslant 1$ satisfy
\begin{align}
& Q_2 Q_3 \leqslant x^{1/3 - \varepsilon}, \label{eq:tri1cond1} \\
& Q_1^3 Q_3^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^{96} Q_2^{16} Q_3^{39} \leqslant x^{32 - \varepsilon}, \label{eq:tri1cond2} \\
& Q_1^2 Q_2^3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^{39} Q_2^{96} Q_3^{16} \leqslant x^{32 - \varepsilon}, \label{eq:tri1cond3} \\
& Q_1 Q_2 Q_3^8 \leqslant x^{3/2 - \varepsilon}, \qquad Q_1^{16} Q_2^{16} Q_3^{107} \leqslant x^{41/2 - \varepsilon}. \label{eq:tri1cond4}
\end{align}
Let $\lambda_1, \lambda_2, \lambda_3$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ q_3 \leqslant Q_3 \\ (q_1 q_2 q_3, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \lambda_3(q_3) \left( \pi(x; q_1 q_2 q_3, a) - \frac{\pi(x)}{\varphi(q_1 q_2 q_3)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{remark*}
Under the conditions \eqref{eq:tri1cond1}--\eqref{eq:tri1cond4}, we have
$$
(Q_1 Q_2 Q_3)^{133} = (Q_1^3 Q_3^2)^{13} (Q_1^2 Q_2^3)^{39} Q_1^{16} Q_2^{16} Q_3^{107} \leqslant x^{145/2 - 53 \varepsilon},
$$
hence $Q_1 Q_2 Q_3 \leqslant x^{145/266 - \varepsilon}$, and the maximum value is attained at
$$
Q_1 = x^{230/931 - \varepsilon}, \qquad Q_2 = x^{157/931 - \varepsilon}, \qquad Q_3 = x^{241/1862 - \varepsilon}.
$$
\end{remark*}
\begin{proof}
Let $\varepsilon' = \varepsilon/1000$. We shall use three different Type-II ranges to cover $[1/3 - \delta, 1/2 + \delta]$: The first range is \eqref{eq:TypeIIrangeLichtman} with $Q = Q_2 Q_3$, $R = Q_1$ and $S = 1$, hence \eqref{eq:tri1cond1} is needed to cover $1/3 - \delta$. The second range is \eqref{eq:TypeIIrangeLichtman} with $Q = Q_1 Q_3$, $R = Q_2$ and $S = 1$, and we need
$$
Q_1 Q_3 x^{2 \varepsilon'} \leqslant \min\left(x^{1/2} Q_1^{-1/2},\ x^2 (Q_2 Q_3)^{-1} Q_1^{-5},\ x^{32/23} (Q_2 Q_3)^{-16/23} Q_1^{-73/23} \right).
$$
This is satisfied by \eqref{eq:tri1cond2}, since we have
$$
Q_1^6 Q_2 Q_3^2 \ll Q_1^6 Q_2 Q_3^{39/16} = (Q_1^{96} Q_2^{16} Q_3^{39})^{1/16} \leqslant x^{2 - \varepsilon/16}.
$$
The third range is \eqref{eq:TypeIIrange14} with $Q = Q_1 Q_2$ and $R = Q_3$, and we need
$$
Q_1 Q_2 x^{2 \varepsilon'} \leqslant \min\left(x^{1/2} Q_2^{-1/2},\ x^2 (Q_1 Q_3)^{-1} Q_2^{-5},\ x^{32/23} (Q_1 Q_3)^{-16/23} Q_2^{-73/23} \right).
$$
This is satisfied by \eqref{eq:tri1cond3}, since we have
$$
Q_1^2 Q_2^6 Q_3 \ll Q_1^{39/16} Q_2^6 Q_3 = (Q_1^{39} Q_2^{96} Q_3^{16})^{1/16} \leqslant x^{2 - \varepsilon/16}.
$$
We also need
$$
x^{1/2 + \varepsilon'} \leqslant \min\left(x^2 (Q_1 Q_2)^{-1} Q_3^{-8},\ x^{32/23} (Q_1 Q_2)^{-16/23} Q_3^{-107/23} \right)
$$
in order to cover $1/2 + \delta$, and this is satisfied by \eqref{eq:tri1cond4}.
\end{proof}

\begin{theorem}\label{thm:345linear1}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $k \geqslant 3$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy any of the following three conditions:
\begin{align}
k = 3, \qquad & Q_1 \leqslant x^{83/250 - \varepsilon}, \quad Q_2 \leqslant x^{69/500 - \varepsilon}, \quad Q_3 \leqslant x^{13/200 - \varepsilon}; \label{eq:3linearcond} \\
k = 4, \qquad & Q_1 \leqslant x^{439/1628 - \varepsilon}, \quad Q_2 \leqslant x^{225/1628 - \varepsilon}, \quad Q_3 \leqslant x^{175/1628 - \varepsilon}, \quad Q_4 \leqslant x^{75/1628 - \varepsilon}; \label{eq:4linearcond} \\
\nonumber k = 5, \qquad & Q_1 \leqslant x^{1789/6353 - \varepsilon}, \quad Q_2 \leqslant x^{750/6353 - \varepsilon}, \quad Q_3 \leqslant x^{675/6353 - \varepsilon}, \\
& Q_4 \leqslant x^{225/6353 - \varepsilon}, \quad Q_5 \leqslant x^{175/6353 - \varepsilon}. \label{eq:5linearcond}
\end{align}
Let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{remark*}
One can easily see that the first case of Theorem~\ref{thm:345linear1} is not fully covered in Theorem~\ref{thm:trilinear1}. If
$$
\left(x^{83/250 - \varepsilon}, x^{69/500 - \varepsilon}, x^{13/200 - \varepsilon}\right)
$$
is covered, then we must have $Q_1 = x^{83/250 - \varepsilon}$ in Theorem~\ref{thm:trilinear1} in order to satisfy \eqref{eq:tri1cond1}. But now we have
$$
Q_1^3 Q_3^2 \geqslant x^{249/250 + 13/100 - 5 \varepsilon} = x^{563/500 - 5 \varepsilon} > x,
$$
contradicting with \eqref{eq:tri1cond2}.
\end{remark*}
\begin{proof}
We only need to consider the case where each $Q_i$ attains its maximum value. We group $Q_1, \ldots, Q_k$ in different ways and apply Type-II ranges \eqref{eq:TypeIIrange14} and \eqref{eq:TypeIIrangeLichtman} to cover $[1/3 - \delta, 1/2 + \delta]$. One can see Table~\ref{tab:ranges} for the numerical boundaries of the ranges used.
\end{proof}
\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\hline
$k$ & Type-II ranges used & Lower bounds & Upper bounds \\
\hline
$3$ & \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1$, $R = Q_2 Q_3$, $S = 1$ & $83/250$ & $797/2000$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_3$, $R = Q_2$ & $397/1000$ & $5441/11500$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2$, $R = Q_3$ & $47/100$ & $1/2$ \\
\hline
$4$ & \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_4$, $R = Q_2 Q_3$, $S = 1$ & $257/814$ & $307/814$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3$, $R = Q_2 Q_4$, $S = 1$ & $307/814$ & $166/407$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_2$, $R = Q_3 Q_4$, $S = 1$ & $166/407$ & $689/1628$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_3 Q_4$, $R = Q_2$ & $689/1628$ & $739/1628$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2 Q_4$, $R = Q_3$ & $739/1628$ & $1/2$ \\
\hline
$5$ & \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_4$, $R = Q_2 Q_3 Q_5$, $S = 1$ & $2014/6353$ & $54272/146119$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_4 Q_5$, $R = Q_2 Q_3$, $S = 1$ & $2189/6353$ & $2464/6353$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3$, $R = Q_2 Q_4 Q_5$, $S = 1$ & $2464/6353$ & $5203/12706$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_2$, $R = Q_3 Q_4 Q_5$, $S = 1$ & $2539/6353$ & $2639/6353$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3 Q_5$, $R = Q_2 Q_4$, $S = 1$ & $2639/6353$ & $2689/6353$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3 Q_4$, $R = Q_2 Q_5$, $S = 1$ & $2689/6353$ & $2714/6353$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2 Q_5$, $R = Q_3 Q_4$ & $2714/6353$ & $2764/6353$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2 Q_4$, $R = Q_3 Q_5$ & $2764/6353$ & $68122/146119$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2 Q_4 Q_5$, $R = Q_3$ & $2939/6353$ & $1/2$ \\
\hline
\end{tabular}
\medskip
\caption{\small{Type-II ranges used in the proof of Theorem~\ref{thm:345linear1}}}\label{tab:ranges}
\end{table}

Finally, we show that the maximum size of $Q_1 \cdots Q_k$ can be arbitrarily close to $x^{4/7}$ when $k$ is large enough, if only bilinear Type-II ranges (e.g. $S = 1$ in \eqref{eq:TypeIIrangeLichtman} and \eqref{eq:TypeIIrangePascadi}) are used. Assume that $\theta_1 + \cdots + \theta_k = \theta$, where $1/2 \leqslant \theta < 4/7$. Let $S = 1$ and write $Q = x^{\theta'}$, $R = x^{\theta''}$. Then, the Type-II ranges \eqref{eq:TypeIIrange14} and \eqref{eq:TypeIIrangeLichtman} becomes
\begin{equation}\label{eq:typeII14-47}
\left[\theta' + \varepsilon,\ \min\left(\frac{1}{2} + \frac{101\varepsilon}{100},\ 2 - \theta' - 8 \theta'',\ \frac{2 - \theta' - (8 - 6 \vartheta) \theta''}{1 + 2 \vartheta} \right) - \varepsilon \right]
\end{equation}
and
\begin{equation}\label{eq:typeIILichtman-47}
\left[\theta' + \varepsilon,\ \min\left(\frac{1}{2} - \frac{\theta''}{2},\ 2 - \theta' - 5 \theta'',\ 1 - \frac{\theta'}{2} - 2 \theta'' \right) - \varepsilon \right]. \qquad (\vartheta = 1/2)
\end{equation}
Let $\nu \in [1/3 - \delta, 1/2 + \delta]$ and put
$$
\nu_0 := \max\left(\frac{4 \theta - 1}{3},\ \frac{(4 - 3 \vartheta) \theta - 1}{3 - 4 \vartheta} \right).
$$
Since $\theta < 4/7$, we have $\nu_0 < 1 - \theta$. Let $\theta_1 = \cdots = \theta_k = h := \theta/k$, and let $k$ be large such that $h < \min(1/1000, (1 - \theta - \nu_0)/3)$. Let $m$ be the unique integer such that $m h < \nu \leqslant (m + 1)h$, and let $Q = Q_1 \cdots Q_m$ and $R = Q_{m + 1} \cdots Q_k$. Thus, we have $\nu - h \leqslant \theta' < \nu$ and $\theta'' \leqslant \theta - \nu + h$.

If $\nu < 1 - \theta - h$, then we have
$$
\frac{1 - \theta''}{2} \geqslant \frac{1 - \theta + \nu - h}{2} > \nu,
$$
$$
2 - \theta' - 5 \theta'' \geqslant 2 - 5 \theta + 4 (\nu - h) > \nu \qquad \text{and} \qquad 1 - \frac{\theta'}{2} - 2 \theta'' \geqslant 1 - 2 \theta + \frac{3(\nu - h)}{2} > \nu
$$
since $\nu \geqslant 1/3 - \delta$, $\theta < 4/7$ and $h < 1/1000$. Now $\nu$ is in \eqref{eq:typeIILichtman-47}.

If $\nu > \nu_0 + 2 h$, then we have
$$
2 - \theta' - 8 \theta'' \geqslant 2 - 8 \theta + 7 (\nu - h) > \nu
$$
and
$$
2 - \theta' - (8 - 6 \vartheta) \theta'' \geqslant 2 - (8 - 6 \vartheta) \theta + (7 - 6 \vartheta) (\nu - h) > (1 + 2 \vartheta) \nu.
$$
Now $\nu$ is in \eqref{eq:typeII14-47}. Since $\nu_0 + 2 h < 1 - \theta - h$, every $\nu \in [1/3 - \delta, 1/2 + \delta]$ is in \eqref{eq:typeII14-47} or \eqref{eq:typeIILichtman-47}, and the following Theorem is proved.

\begin{theorem}\label{thm:approach47}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $\lambda_i$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then for every $1/2 \leqslant \theta < 4/7$, there exists a positive integer $k$ such that
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant x^{\theta/k} \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}

\section{From bilinear to multilinear II: Harman's sieve 2}\label{sec:multilinear2}
In Section~\ref{sec:multilinear1}, we have obtained some improvements over the exponent $8/15$ for multilinear weights using a simple Harman's sieve together with several Type-II estimates. Since we need to cover $1/2 + \delta$ using known Type-II ranges in order to use Proposition~\ref{prop:simpleHarman}, new Type-II estimates near $x^{1/2}$ become crucial. Apart from Theorem~\ref{thm:typeII} proved in previous sections, there is another Type-II estimate near $x^{1/2}$ with trilinear weights proved by Lichtman \cite{Lichtman2} that we can apply. Here, instead of directly apply it, we combine the main device used in the proof of Lichtman's Type-II estimate near $x^{1/2}$ with Theorem~\ref{thm:typeII} to obtain a new trilinear Type-II estimate near $x^{1/2}$. Note that Maynard \cite{MaynardLargeModuliII} also used this device to prove a trilinear Bombieri--Friedlander--Iwaniec-style Type-II estimate, see [\cite{MaynardLargeModuliII}, Chapter 2] for an explanation.

Here, the moduli we consider is of the form $q r s$ with weights $\lambda_q c_{r,s}$, where $q \sim Q$ is the outer factor, $r \sim R$, $s \sim S$, and $c_{r,s}$ is an arbitrary divisor-bounded coefficient. We keep Li's treatment of the outer factor $q$: after the first Cauchy--Schwarz inequality, $q$ carries only a smooth weight, and we pass to the complementary divisor $f$. In the second Cauchy--Schwarz inequality we keep the factor $s$ outside, as Lichtman does, either in the second copy only ($\kappa = 1$) or in both copies ($\kappa = 2$). The off-diagonal terms are still sums of Kloosterman sums in the two smooth variables $n_1, n_2$, and $s$ now enters the level variables.

\begin{theorem}[Trilinear Type-II estimate near $x^{1/2}$]\label{thm:TritypeII}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$ and $\kappa \in \{1, 2\}$. Let $M, N, Q, R, S, E \geqslant 1$ satisfy $M N \asymp x$, $N \ll M$, $E \ll x$ and
\begin{align}
& Q E x^{\varepsilon} \leqslant N \leqslant x^{1/2 - \varepsilon/25} S^{-\kappa/2} E^{1/2}, \label{eq:tritypeIIcond1} \\
& E^{7/2} \left(1 + \frac{Q S^{\kappa} N}{x} \right)^{1/2} N^{1/2} Q^{1/2} R^{4} S^{4 - \kappa/2} \leqslant x^{1 - \varepsilon}, \label{eq:tritypeIIcond2} \\
& E^3 \left(1 + \frac{Q S^{\kappa} N}{x} \right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} S^{\omega_{\kappa}} \leqslant x^{1 - \varepsilon}, \label{eq:tritypeIIcond3}
\end{align}
where $\omega_1 = \frac{7}{2} - \frac{5}{2} \vartheta$ and $\omega_2 = 3 - \frac{3}{2} \vartheta$.
Let $\alpha_n, \beta_m, \lambda_q, c_{r,s}$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n| \leqslant \tau(n)^{B_0}$ and $|c_{r,s}| \leqslant \tau(r s)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ s \sim S \\ (q r s,a) = 1}} \lambda_q c_{r,s} \Delta(q r s) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
The proof of Theorem~\ref{thm:TritypeII} is very similar to the proof of Theorem~\ref{thm:typeII}. The key estimate here is also an upper bound for the second exponential sum after the dispersion, but now we have $r s = t \sim T$ in the sum, $H_2' = Q D T^2 (\log x)^5/M$ and $\lambda_{d,t} = \sum_{r s = t}\lambda_{d,r,s}$. Define
\begin{align}
\nonumber \mathscr{E}_2:=\sum_{e \sim E} \mu^2(e) \sum_{\substack{q \\ (q,a)=1}} \psi_0 \left(\frac{q}{Q} \right) & \sum_{\substack{d \sim D \\ (d,a)=1}} \sum_{\substack{t_1, t_2 \sim T \\ (t_1,t_2)=1 \\(t_1 t_2,a e)=1}} \frac{\lambda_{d,t_1} \ov{\lambda_{d,t_2}}}{q d t_1 t_2} \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} qde) \\ (n_1,n_2)=(n_1,t_1)=(n_2,t_2)=1 \\ |n_1-n_2| \geqslant N/(\log x)^{C}}} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum_{1 \leqslant |h| \leqslant H_2'} \widehat{\psi}_0 \left(\frac{h M}{q d t_1 t_2}\right) e\left(a h \frac{n_1-n_2}{q d} \cdot \frac{\ov{n_2 t_1}}{n_1 t_2}\right) e\left(\frac{a h}{q d t_1 t_2 n_1}\right).
\end{align}
By similar discussions as in Sections~\ref{sec:dispersion}--\ref{sec:proofTypeII}, we need the following generalization of Proposition~\ref{prop:E2} to prove Theorem~\ref{thm:TritypeII}.
\begin{proposition}\label{prop:TriE2}
Let $\vartheta$ be admissible. Let $\eta > 0$ and $C \geqslant 0$ be fixed and $\kappa \in \{1, 2\}$. Let $M,N,Q,R,S,T,D,E \geqslant 1$ satisfy $M N \asymp x$, $R S \leqslant T \leqslant 2 R S$ and
\begin{align}
& Q \leqslant M, \qquad D \leqslant y_0, \qquad Q D E \leqslant N, \label{eq:TriP0} \\
& N D S^{\kappa} \leqslant x^{-3\eta} M E, \label{eq:TriP1} \\
& E^{7/2} \left(1 + \frac{N}{M}\right)^{1/2} \left(1 + \frac{Q S^{\kappa}}{M} \right)^{1/2} N^{1/2} Q^{1/2} R^{4} S^{4 - \kappa/2} \leqslant x^{1-4\eta}, \label{eq:TriP2} \\
& E^{3} \left(1 + \frac{N}{M}\right)^{1/2} \left(1 + \frac{Q S^{\kappa}}{M} \right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} S^{\omega_{\kappa}} \leqslant x^{1-4\eta}. \label{eq:TriP3}
\end{align}
Let $(\alpha_n)$ and $(\lambda_{d,r,s})$ be $1$-bounded complex sequences such that $\lambda_{d,r,s}$ is supported on $P^{-}(rs) \geqslant z_0$. Then
$$
\mathscr{E}_2 \ll_{a, \eta} \frac{N^2}{Q D x^{\eta}}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:TriE2}]
We follow the proof of Proposition~\ref{prop:E2} in Section~\ref{sec:E2}.

\textbf{Passage to the complementary divisor.}
The trivial bound for $\mathscr{E}_2$ is
$$
\sum_{e \sim E} \sum_{d \sim D} \sum_{Q/2 \leqslant q \leqslant 5Q/2} \frac{1}{q d} \sum_{t_1, t_2 \sim T} \frac{1}{t_1 t_2} \sum_{\substack{n_1, n_2 \sim N \\ n_1 \equiv n_2 (\operatorname{mod} q d e)}} \sum_{1 \leqslant |h| \leqslant H_2'} 1 \ll \frac{N^2 H_2'}{Q D},
$$
since $Q D E \leqslant N$. In $\mathscr{E}_2$ we have 
$$
\left|\frac{a h}{q d t_1 t_2 n_1}\right| \ll \frac{H_2'}{Q D T^2 N} \ll \frac{(\log x)^5}{x}.
$$
Hence the factor $e(a h/(q d t_1 t_2 n_1))$ may be replaced by $1$ at the cost of an error
$$
O\left(\frac{N^2 H_2' x^{o(1)}}{Q D x}\right) = O\left(\frac{N^2}{Q D x^{1/3}}\right).
$$

Next, for $d, e, n_1, n_2$, as in $\mathscr{E}_2$ we have $n_1 \neq n_2$, and the variable $q$ runs over positive integers such that $q d e$ divides $n_1 - n_2$. We write
$$
n_1 - n_2 = q d e f, \qquad f \in \Z \backslash \{0\},
$$
and use $f$ as a variable in place of $q$; thus $q = (n_1 - n_2)/(d e f)$. Since $q \geqslant Q/2$, $d > D$, $e > E$ and $|n_1 - n_2| < N$, we have
$$
1 \leqslant |f| \leqslant F = \frac{2N}{Q D E},
$$
and $(n_1 - n_2)/(q d) = e f$. Therefore
\begin{equation}\label{eq:TriE2prime}
\mathscr{E}_2 = \mathscr{E}_2' + O\left(\frac{N^2}{Q D x^{1/3}}\right),
\end{equation}
where
\begin{align}
\nonumber \mathscr{E}_2' := \sum_{e \sim E} & \mu^2(e) \sum_{\substack{d \sim D \\ (d,a)=1}} \frac{1}{d} \sum_{1 \leqslant |f| \leqslant F} \sum^{\mathbf{N}}_{n_1, n_2} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum^{\mathbf{T}}_{t_1,t_2} \frac{\lambda_{d, t_1} \ov{\lambda_{d,t_2}}}{t_1 t_2} \sum_{1 \leqslant |h| \leqslant H_2'} \frac{1}{q} \psi_0 \left(\frac {q}{Q}\right) \widehat{\psi}_0 \left(\frac{h M}{q d t_1 t_2}\right) e\left(a h e f \frac{\ov{n_2t_1}}{n_1t_2}\right), \qquad q = \frac{n_1 - n_2}{d e f}.
\end{align}
Here $\sum^\mathbf{N}$ denotes a sum over $n_1, n_2 \sim N$ with \eqref{eq:sum_n}, and $\sum^\mathbf{T}$ denotes a sum over $t_1, t_2 \sim T$ with
\begin{equation}\label{eq:sum_t}
(t_1, t_2) = 1, \qquad (t_1 t_2, a e) = 1, \qquad (t_1, n_1) = (t_2, n_2) = 1.
\end{equation}
Note that \eqref{eq:sum_n} implies $(n_1 n_2, e) = 1$.

\textbf{Separation of variables and Cauchy--Schwarz inequality.}
We first open $\lambda_{d,t_i} = \sum_{r_i s_i = t_i} \lambda_{d,r_i,s_i}$ and decide which variables stay outside. Put
$$
(a_1, b_1) :=
\begin{cases}
(r_1, s_1), & \kappa = 2, \\
(r_1 s_1, 1), & \kappa = 1,
\end{cases}
\qquad (a_2, b_2) := (r_2, s_2),
$$
so that $t_i = a_i b_i$, and let $A_i, B_i$ be the corresponding sizes: $(A_1, B_1) = (R, S)$ if $\kappa = 2$, $(A_1, B_1) = (T, 1)$ if $\kappa = 1$, and $(A_2, B_2) = (R, S)$. Then $a_i \asymp A_i$, $b_i \asymp B_i$, $A_i B_i \asymp T$, and $P := B_1 B_2 = S^\kappa$. Write $\Lambda_1(a_1, b_1) := \lambda_{d,r_1,s_1}$ if $\kappa = 2$, $\Lambda_1(a_1, 1) := \lambda_{d,a_1}$ if $\kappa = 1$, and $\Lambda_2(a_2, b_2) := \lambda_{d,r_2,s_2}$. These coefficients are $x^{o(1)}$-bounded. By \eqref{eq:separation}, we have
\begin{equation}\label{eq:Triseparation}
\frac{1}{q} \psi_0\left(\frac{q}{Q}\right) \widehat{\psi}_0 \left(\frac{h M}{q d t_1 t_2}\right) = \int_{1/(5Q)}^{5/Q} \psi_0 \left(\frac{q}{Q}\right) \psi_0(q \tau) e\left(-\frac{\tau h M}{d t_1 t_2} \right) \dd \tau.
\end{equation}
For $\tau \in [1/(5Q), 5/Q]$, $d \sim D$ and fixed $b_1, b_2$, we define the $x^{o(1)}$-bounded coefficients
$$
\xi'(h, a_1, a_2) = \xi'_{\tau,d,b_1,b_2}(h, a_1, a_2) := \frac{T^2 \Lambda_1(a_1, b_1) \overline{\Lambda_2(a_2, b_2)}}{a_1 b_1 a_2 b_2} e\left(-\frac{\tau h M}{d a_1 b_1 a_2 b_2}\right).
$$
Let $\fB$ be the set of pairs $(a_1, a_2)$ in the above ranges with $(a_1, a_2) = 1$ and $P^{-}(a_1 a_2) \geqslant z_0$, and let $\fB = \fB_1 \sqcup \cdots \sqcup \fB_J$ be the partition given by Lemma~\ref{lem:coprime}. For $1 \leqslant j \leqslant J$ put
$$
I_j(f, n_1, n_2, b_1, b_2) := \sum_{\substack{(a_1, a_2) \in \fB_j \\ (a_1 b_1, a_2 b_2) = 1,\ (a_1 a_2, a e) = 1 \\ (a_1, n_1) = (a_2, n_2) = 1}} \sum_{1 \leqslant |h| \leqslant H_2'} \xi'(h, a_1, a_2) e\left(a h e f \frac{\ov{n_2 b_1 a_1}}{n_1 b_2 a_2}\right).
$$
Inserting \eqref{eq:Triseparation} into the definition of $\mathscr{E}_2'$ we obtain
$$
|\mathscr{E}_2'| \leqslant \frac{1}{T^2} \int_{1/(5Q)}^{5/Q} \sum_{e \sim E} \mu^2(e) \sum_{d \sim D} \frac{1}{d} \sum_{j \leqslant J} \sum_{f, n_1, n_2} \sum_{b_1, b_2} \|\psi_0\|_\infty^2 \left|I_j(f, n_1, n_2, b_1, b_2)\right| \dd \tau,
$$
where $(f, n_1, n_2)$ is subject to the conditions of $\mathscr{E}_2'$ and $(b_1, b_2)$ to $(b_1, b_2) = 1$, $(b_1 b_2, a e) = 1$ and $(b_1, n_1) = (b_2, n_2) = 1$. For fixed $d$ and $e$ there are $\ll N^2/(DE)$ triples $(f, n_1, n_2)$, hence $\ll N^2 P/(DE)$ tuples $(f, n_1, n_2, b_1, b_2)$. By Cauchy--Schwarz inequality, and enlarging the range of summation by positivity, we infer that
\begin{equation}\label{eq:TriafterCS}
\mathscr{E}_2' \ll \frac{J}{T^2} \cdot \frac{1}{Q} \cdot E \cdot D \cdot \frac{1}{D} \cdot \left(\frac{N^2 P}{D E}\right)^{1/2} \sup \cZ'^{1/2} = \frac{J N E^{1/2} P^{1/2}}{Q D^{1/2} T^2} \sup \cZ'^{1/2},
\end{equation}
where the supremum is over $\tau \in [1/(5Q), 5/Q]$, $d \sim D$, square-free $e \sim E$ and $j \leqslant J$, and
\begin{equation}\label{eq:TriZdef}
\cZ' := \sum_{\substack{b_1, b_2 \\ (b_1, b_2) = 1 \\ (b_1 b_2, a e) = 1}} \sum_{1 \leqslant |f| \leqslant F} \sum_{\substack{n_1, n_2 \\ (n_1, n_2) = 1 \\ n_1 \equiv n_2 (\operatorname{mod} e) \\ (n_1 n_2, e) = 1 \\ (n_1, b_1) = (n_2, b_2) = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) \left|I_j(f, n_1, n_2, b_1, b_2)\right|^2.
\end{equation}
We shall prove that
\begin{equation}\label{eq:TriZtarget}
\cZ' \ll \frac{T^4 N^2}{D E P x^{5\eta/2 -o(1)}}.
\end{equation}
By \eqref{eq:TriafterCS}, \eqref{eq:TriE2prime} and $J = x^{o(1)}$ this gives $\mathscr{E}_2 \ll N^2/(QD x^{5\eta/4 -o(1)})$, which proves Proposition~\ref{prop:TriE2}.

\textbf{The diagonal terms.}
We expand the square in \eqref{eq:TriZdef}. Let $(h, a_1, a_2)$ and $(h', a_1', a_2')$ be two triples occurring in $I_j(f, n_1, n_2, b_1, b_2)$. Since $(a_1, a_2)$ and $(a_1', a_2')$ belong to the same class $\fB_j$ we have $(a_1 a_1', a_2 a_2') = 1$. Together with $(n_1, n_2) = (b_1, b_2) = 1$, $(n_1, b_1 a_1 a_1') = (n_2, b_2 a_2 a_2') = 1$ and $(a_1 b_1, a_2 b_2) = (a_1' b_1, a_2' b_2) = 1$, this gives $(n_2 b_1 a_1 a_1', n_1 b_2 a_2 a_2') = 1$, and Lemma~\ref{lem:combine} yields
\begin{equation}\label{eq:TriZexpanded}
\cZ' = \sum_{b_1, b_2} \sum_{\substack{(h, a_1, a_2) \\ (h', a_1', a_2')}} \xi'(h, a_1, a_2) \ov{\xi'(h', a_1', a_2')} \sum_{1 \leqslant |f| \leqslant F} \sum_{\substack{n_1, n_2 \\ (n_1, n_2) = 1 \\ n_1 \equiv n_2 (\operatorname{mod} e), (n_1 n_2, e) = 1 \\ (n_1, b_1 a_1 a_1') = (n_2, b_2 a_2 a_2') = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e\left(a e f k' \frac{\ov{n_2 \rho'}}{n_1 \sigma'}\right),
\end{equation}
where
$$
\rho' := b_1 a_1 a_1', \qquad \sigma' := b_2 [a_2, a_2'], \qquad k' := \frac{h a_1' a_2' - h' a_1 a_2}{(a_2, a_2')},
$$
and the outer sum is over all $h, h'$ with $1 \leqslant |h|, |h'| \leqslant H_2'$, over all pairs $(a_1, a_2)$, $(a_1', a_2')$ in $\fB_j$ which satisfy $(a_1 a_2 a_1' a_2', a e) = 1$, and over all $b_1, b_2$ with $(b_1, b_2) = 1$ and $(b_1 b_2, a e) = 1$. We write $\cZ' = \cZ'_{=} + \cZ'_{\neq}$ according to whether $k' = 0$ or $k' \neq 0$. If $k' = 0$, then $h a_1' a_2' = h' a_1 a_2$. Given $(h, a_1', a_2')$, the integer $h' a_1 a_2$ is determined, and so $(h', a_1, a_2)$ is determined up to $x^{o(1)}$ possibilities by the divisor bound. Thus there are at most $x^{o(1)} H_2' A_1 A_2$ pairs of triples with $k' = 0$ for given $(b_1, b_2)$. For each of them the sum over $f, n_1, n_2$ in \eqref{eq:TriZexpanded} is trivially $\ll F N (N/E + 1) \ll F N^2/E$. Hence
$$
\cZ'_{=} \ll x^{o(1)} P H_2' A_1 A_2 \frac{F N^2}{E} = x^{o(1)} \frac{T^4 N^3}{M E^2},
$$
because $H_2' F = 2 T^2 N (\log x)^5/(M E)$. By \eqref{eq:TriP1} we have $N/(M E)\le x^{-3\eta}/(D P)$, so that
\begin{equation}\label{eq:TriZdiag}
\cZ'_{=} \ll \frac{T^4 N^2}{D E P x^{3\eta -o(1)}}.
\end{equation}

\textbf{The off-diagonal terms.}
We now estimate $\cZ'_{\neq}$ by means of Theorem~\ref{thm:DI}. We split the summation in \eqref{eq:TriZexpanded} according to the sign $\Theta' \in \{\pm{1}\}$ of $a f k'$ and according to the sizes of $\rho'$ and $\sigma'$. Since $\rho' \asymp A_1^2 B_1$ and $A_2 B_2 < \sigma' \leqslant 8 A_2^2 B_2$, it suffices to consider $O(\log x)$ pairs $(R^{**}, S^{**})$ with
$$
R^{**} \asymp A_1^2 B_1, \qquad A_2 B_2/2 \leqslant S^{**} \leqslant 8 A_2^2 B_2, \qquad R^{**} < \rho' \leqslant 2R^{**}, \qquad S^{**} < \sigma' \leqslant 2S^{**}.
$$
Fix $\Theta'$, $R^{**}$ and $S^{**}$. In the corresponding terms we have $(a_2, a_2') = a_2 a_2' b_2/\sigma' \gg A_2^2 B_2/S^{**}$, so that $|k'| \ll H_2' A_1 A_2/(a_2, a_2') \ll H_2' A_1 S^{**}/(A_2 B_2)$, and therefore
$$
1 \leqslant |a e f k'| \leqslant N^{**} := c_{a} \frac{E F H_2' A_1 S^{**}}{A_2 B_2} \asymp (\log x)^5 \frac{N}{M} R^{**} S^{**}
$$
for a suitable constant $c_a$. For integers $n \geqslant 1$, $\rho' \sim R^{**}$, $\sigma' \sim S^{**}$ we define
$$
b'_{n,\rho',\sigma'} := \sum\xi'(h,a_1,a_2) \ov{\xi'(h',a_1',a_2')},
$$
where the sum is over all $f$ with $1 \leqslant |f| \leqslant F$ and all pairs of triples as in \eqref{eq:TriZexpanded} such that
$$
b_1 a_1 a_1' = \rho', \qquad b_2 [a_2, a_2'] = \sigma', \qquad a e f k' = \Theta' n.
$$
On the support of $b'_{n,\rho',\sigma'}$ we have $(e, \sigma') = (\rho', \sigma') = 1$. Hence, for $(n_1, e) = 1$, the conditions on $(n_1, n_2)$ in \eqref{eq:TriZexpanded} are equivalent to the single condition $(e \rho' n_2, \sigma' n_1) = 1$. Splitting $n_1 \equiv n_2 \pmod{e}$ into the reduced residue classes $u$ modulo $e$, we see that the part of $\cZ'_{\neq}$ under consideration equals
\begin{equation}\label{eq:TriDIshape}
\sum_{\substack{u (\operatorname{mod} e) \\ (u, e) = 1}} \sum_{n \leqslant N^{**}} \sum_{\rho' \sim R^{**}} \sum_{\sigma' \sim S^{**}} b'_{n,\rho',\sigma'} \sum_{\substack{n_1 \equiv u, n_2\equiv u (\operatorname{mod} e) \\ (e \rho' n_2, \sigma' n_1) = 1}} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e\left(\Theta' n \frac{\ov{\rho' n_2}}{\sigma' n_1}\right).
\end{equation}
If $\Theta' = -1$ we pass to the complex conjugate, which replaces $b'$ by $\ov{b'}$. Let $\Psi = \Psi_1 + \Psi_2 + \Psi_3$ be a smooth partition with $\Psi_i$ supported in $[c_i, 1.9 c_i]$ for $c_1 = 0.45$, $c_2 = 0.8$, $c_3 = 1.4$, and let $w'(n,\rho',\sigma')$ be a smooth function, compactly supported in $\R_{>0}^3$, which is equal to $1$ on $[1, N^{**}] \times [R^{**}, 2R^{**}] \times [S^{**}, 2S^{**}]$ and satisfies $\partial^{\nu}w' \ll_\nu n^{-\nu_3} \rho'^{-\nu_4} \sigma'^{-\nu_5}$. Then, for each $u$ and each pair $(i, i')$, the inner part of \eqref{eq:TriDIshape} is a sum of the type considered in Theorem~\ref{thm:DI}, with
$$
(c,d,n,r,s) = (n_1,n_2,n,\rho',\sigma'), \qquad g = \Psi_i\left(\frac {c}{N}\right) \Psi_{i'}\left(\frac{d}{N}\right) w'(n,r,s),
$$
$$
(\sC,\sD,\sN,\sR,\sS) = (0.99 c_iN, 0.99 c_{i'}N, N^{**}, R^{**}, S^{**}), \qquad \sq = e, \qquad c_0 = d_0 = u.
$$
We now compute the quantity $\sK$ of \eqref{eq:K}. Using $R^{**} \ll A_1^2 B_1 \asymp T^2/B_1$, $S^{**} \ll A_2^2 B_2 \asymp T^2/B_2$ and $e \leqslant 2E$, we find
$$
\sN + \sR \sS \ll (\log x)^5 \left(1 + \frac{N}{M}\right) \frac{T^4}{B_1 B_2}, \qquad \sC + \sD \sR \ll \frac{N T^2}{B_1},
$$
and hence
\begin{align}
\nonumber \sq (\sC \sS (\sN + \sR \sS) (\sC + \sD \sR) + \sN \sR \sS) \ll&\ (\log x)^5 \left(1 + \frac{N}{M}\right) \frac{E N^2 T^8}{B_1^2 B_2^2}, \\
\nonumber \sD^2 \sN \sR \ll&\ (\log x)^5 \frac{N}{M} \frac{N^2 T^6}{B_1^2 B_2} \ll (\log x)^5 \frac{N}{M} \frac{N^2 T^7}{B_1^2 B_2^2}, \\
\nonumber \sC \sS (\sC \sD \sqrt{\sR})^{2 \vartheta} (\sN + \sR \sS)^{1 - \vartheta} (\sC + \sD \sR)^{1 - 2 \vartheta} \ll&\ (\log x)^5 \left(1 + \frac{N}{M}\right) \frac{N^{2 + 2 \vartheta} T^{8 - 6 \vartheta}}{B_1^{2 - 2 \vartheta} B_2^{2 - \vartheta}}.
\end{align}
The second term is dominated by the first, and so
\begin{equation}\label{eq:TriKbound}
\sK \ll (\log x)^{5/2} \left(1 + \frac{N}{M}\right)^{1/2} \left(E^{1/2} N T^4 P^{-1} + N^{1 + \vartheta} T^{4 - 3 \vartheta} B_1^{\vartheta - 1} B_2^{\vartheta/2 - 1}\right).
\end{equation}

Next we estimate $\|b'\|_2$. Given $(n, \rho', \sigma')$, there are at most $x^{o(1)}$ possibilities for $(f, k', b_1, b_2, a_1, a_1', a_2, a_2')$, because $f$ divides $n$, $b_1 a_1 a_1' = \rho'$, and $b_2, a_2, a_2'$ divide $\sigma'$. For given $(k', a_1, a_1', a_2, a_2')$ let $\nu_0(k'; a_1, a_1', a_2, a_2')$ be the number of pairs $(h, h')$ with $1 \leqslant |h|,|h'| \leqslant H_2'$ and
$$
h a_1' a_2' - h' a_1 a_2 = k' (a_2, a_2').
$$
The solutions $(h, h') \in \Z^2$ of this linear equation form a coset of the lattice generated by the vector $(a_1 a_2/g', a_1' a_2'/g')$, where
$$
g' := (a_1 a_2, a_1'a_2') = (a_1, a_1') (a_2, a_2')
$$
in view of $(a_1 a_1', a_2 a_2') = 1$. As $a_1 a_2 \asymp A_1 A_2$, we get
$$
\nu_0(k'; a_1, a_1', a_2, a_2') \ll 1 + \frac{H_2'(a_1, a_1')(a_2, a_2')}{A_1 A_2}.
$$
By Cauchy--Schwarz inequality as in Section~\ref{sec:E2} and using that $\sum_{k'}\nu_0(k'; a_1, a_1', a_2, a_2') \leqslant (2 H_2')^2$, we obtain
\begin{align}
\nonumber \|b'\|_2^2 \ll&\ x^{o(1)} F P H_2'^2 \sum_{a_1, a_1', a_2, a_2'} \left(1 + \frac{H_2'(a_1, a_1')(a_2, a_2')}{A_1 A_2}\right) \\
\nonumber \ll&\ x^{o(1)} F P H_2'^2 A_1^2 A_2^2 \left(1 + \frac{H_2'}{A_1 A_2}\right).
\end{align}
By \eqref{eq:TriP0} we have $H_2'/(A_1 A_2) = Q D P (\log x)^5/M \leqslant x^{o(1)} Q P/M$. Inserting the values of $F$ and $H_2'$ we conclude that
\begin{equation}\label{eq:Tribnorm}
\|b'\|_2 \ll x^{o(1)} \frac{(N Q D)^{1/2} T^4}{P^{1/2} M E^{1/2}} \left(1 + \frac{Q P}{M}\right)^{1/2}.
\end{equation}

We apply Theorem~\ref{thm:DI} with $\epsilon$ and $\epsilon_0$ sufficiently small such that $(\sq\sC\sD\sN\sR\sS)^{\epsilon +O(\epsilon_0)} \leqslant x^{\eta/2}$. Summing over the $\varphi(e) \leqslant 2E$ classes $u$, over $(i, i')$, over $\Theta'$ and over the $O(\log x)$ pairs $(R^{**},S^{**})$, we deduce from \eqref{eq:TriKbound} and \eqref{eq:Tribnorm} that
\begin{align}
\nonumber \cZ'_{\neq} \ll&\ x^{\eta/2 +o(1)} E^{5/2} \left(1 + \frac{N}{M}\right)^{1/2} \left(E^{1/2} N T^4 P^{-1} + N^{1 + \vartheta} T^{4 - 3 \vartheta} B_1^{\vartheta - 1} B_2^{\vartheta/2 - 1}\right) \frac{(N Q D)^{1/2} T^4}{P^{1/2} M E^{1/2}} \left(1 + \frac{Q P}{M}\right)^{1/2} \\
\nonumber =&\ x^{\eta/2+o(1)} D^{3/2} \frac{T^4 N^2}{D E P} \cdot \frac{\left(\left(1 + \frac{N}{M}\right) \left(1 + \frac{Q P}{M}\right)\right)^{1/2}}{M N} \left(E^{7/2} N^{1/2} Q^{1/2} T^4 P^{-1/2} + E^3 N^{1/2 + \vartheta} Q^{1/2} T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2}\right).
\end{align}
Since $T \asymp R S$, we have $T^4 P^{-1/2} \asymp R^4 S^{4 - \kappa/2}$ and $T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2} \asymp R^{4 - 3 \vartheta} S^{\omega_{\kappa}}$. By \eqref{eq:TriP2}, \eqref{eq:TriP3}, $D \leqslant y_0$ and $M N \asymp x$, we get
$$
\cZ'_{\neq} \ll \frac{T^4 N^2}{D E P x^{7\eta/2 -o(1)}},
$$
and together with \eqref{eq:TriZdiag} this proves \eqref{eq:TriZtarget}. The proof of Proposition~\ref{prop:TriE2} is now complete.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:TritypeII}]
Let $\cS'_0$ denote the sum to be estimated. Note that \eqref{eq:tritypeIIcond1}, \eqref{eq:tritypeIIcond2} and $M N \asymp x$ give
\begin{align}
\nonumber & \frac{N}{M} \ll x^{-2\varepsilon/25} S^{-\kappa} E, \qquad Q = \frac{Q E}{E} \leqslant \frac{N x^{-\varepsilon}}{E} \leqslant \frac{M E}{E} = M, \qquad R \leqslant x^{1/4}, \\
& Q R \leqslant N R x^{-\varepsilon} \leqslant x^{3/4} E^{1/2}, \qquad R S \leqslant x^{(1 - \varepsilon)/3} N^{-1/6} E^{-7/6}. \label{eq:TriNM}
\end{align}
If $R S \leqslant x^{\varepsilon/2}$, then all moduli $q r s$ are at most $8 Q R S \leqslant 4 N x^{-\varepsilon/2} / E \leqslant x^{1/2 -\varepsilon/3}$, and the claim follows from the generalized Bombieri--Vinogradov theorem (see [\cite{BFI}, Theorem 0]). We may therefore assume that $R S > x^{\varepsilon/2}$. We write each $r \sim R$ and $s \sim S$ uniquely as $r = d_1 r'$, $s = d_2 s'$ with $d_1 = \sm(r; z_0)$, $d_2 = \sm(s; z_0)$ and write $d = d_1 d_2$, so that $P^{+}(d) \leqslant z_0 < P^{-}(r' s')$. The moduli $q r s$ with $d \geqslant y_0$ satisfy $\sm(q r s; z_0) \geqslant y_0$, and since the coefficient $\sum_{q r s = n} \lambda_q c_{r,s}$ of a modulus $n$ is bounded by $\tau(n)^{2B_0 +1}$, [\cite{MaynardLargeModuliI}, Lemma 13.10] shows that these moduli contribute $O(x/(\log x)^A)$ to $\cS'_0$. We split the remaining range of $d$ into $O(\log x)$ dyadic intervals $d \sim D$, $D \leqslant y_0$ (the same results also hold for $d = 1$). We split $r' \sim R'$ ($R' \ll R$), $s' \sim S'$ ($S' \ll S$) at $2 R' S'$ so that $r' s' = t \sim T$ with $T \in \{R' S', 2 R' S'\}$ and $D T \ll R S$. For each such $(D, R', S')$, the corresponding part of $\cS'_0$ is a sum $\cS$ as in Proposition~\ref{prop:dispersion} with inner scale $T$, and with
$$
\gamma_{q,d} = \lambda_q, \qquad \lambda_{d,t} = \sum_{r' s' = t} \mathbbm{1}_{P^{+}(d) \leqslant z_0<P^{-}(r' s')} \sum_{\substack{d_1 d_2 = d \\ d_1 r' \sim R, d_2 s' \sim S}} c_{d_1 r', d_2 s'}.
$$
It suffices to show that each of these sums is $O(x/(\log x)^{A+1})$.

We apply Proposition~\ref{prop:dispersion}. Its hypotheses hold, since $N > Q D E (\log x)^{C}$ and $M \gg x^{1/2}$. As $|\alpha_n|, |\lambda_{d,t}| \leqslant \tau(\cdot)^{B_0} \leqslant x^{o(1)}$, it remains to verify that
\begin{equation}\label{eq:TriE1E2}
\mathscr{E}_1, \mathscr{E}_2 \ll \frac{N^2}{Q D x^{\eta -o(1)}},
\end{equation}
where $\mathscr{E}_1$ is just $\cE_1$ with summation on $t_1, t_2$ instead of $r_1, r_2$.

For $\mathscr{E}_1$ we note that by \eqref{eq:tritypeIIcond1}, \eqref{eq:tritypeIIcond2} and \eqref{eq:TriNM}
\begin{align}
\nonumber D T N^{3/2} \leqslant&\ R S N^{3/2} \leqslant x^{(1 - \varepsilon)/3} N^{4/3} E^{-7/6} \leqslant x^{1 - \varepsilon/3} E^{-1/2} \leqslant x^{1 - \varepsilon/3}, \\
\nonumber Q D T \leqslant&\ Q R S \leqslant x^{1/2 + 1/3} E^{1/2 - 7/6} \leqslant x^{5/6},
\end{align}
so that \eqref{eq:E1cond} holds with $R = T$. For $\mathscr{E}_2$, by Proposition~\ref{prop:TriE2} we check \eqref{eq:TriP0}--\eqref{eq:TriP3}. Condition \eqref{eq:TriP0} follows from \eqref{eq:TriNM} and $Q D E \leqslant Q y_0 E \leqslant N$. By \eqref{eq:TriNM},
$$
\frac{N D S'^{\kappa}}{M E} \ll x^{o(1) - 2\varepsilon/25} \leqslant x^{-3\eta},
$$
which is \eqref{eq:TriP1}. Finally, by \eqref{eq:tritypeIIcond2}, \eqref{eq:tritypeIIcond3}, \eqref{eq:TriNM} and $N \ll M$,
\begin{align}
\nonumber E^{7/2} \left(1 + \frac{N}{M}\right)^{1/2} \left(1 + \frac{Q S'^{\kappa}}{M} \right)^{1/2} N^{1/2} Q^{1/2} R'^{4} S'^{4 - \kappa/2} \ll&\ x^{1-\varepsilon} \leqslant x^{1-4\eta}, \\
\nonumber E^{3} \left(1 + \frac{N}{M}\right)^{1/2} \left(1 + \frac{Q S'^{\kappa}}{M} \right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R'^{4 - 3 \vartheta} S'^{\omega_{\kappa}} \ll&\ x^{1-\varepsilon} \leqslant x^{1-4\eta}.
\end{align}
This proves \eqref{eq:TriE1E2} and hence Theorem~\ref{thm:TritypeII}.
\end{proof}

By \eqref{eq:tritypeIIcond1}, we know that
$$
\frac{Q S^{\kappa} N}{x} \leqslant \frac{x^{1 - 2\varepsilon/25} E^{-1/2}}{x} \leqslant x^{- 2\varepsilon/25}.
$$
Hence, Theorem~\ref{thm:TritypeII} generates the following two Type-II ranges (with $\kappa = 1$ and $\kappa = 2$), both contain \eqref{eq:TypeIIrange14} with $N \leqslant x^{1/2 - \varepsilon}$ as a special case $S = 1$ and $E = 1$.
\begin{align}
& \left[Q E x^{\varepsilon},\ x^{-\varepsilon} \min\left(x^{1/2 + 24 \varepsilon/25} S^{-1/2} E^{1/2},\ x^2 Q^{-1} R^{-8} S^{-7} E^{-7},\ x^{\frac{2}{1 + 2 \vartheta}} Q^{-\frac{1}{1 + 2 \vartheta}} R^{-\frac{8 - 6 \vartheta}{1 + 2 \vartheta}} S^{-\frac{7 - 5 \vartheta}{1 + 2 \vartheta}} E^{-\frac{6}{1 + 2 \vartheta}} \right) \right], \label{eq:TypeIIrange111-1} \\
& \left[Q E x^{\varepsilon},\ x^{-\varepsilon} \min\left(x^{1/2 + 24 \varepsilon/25} S^{-1} E^{1/2},\ x^2 Q^{-1} R^{-8} S^{-6} E^{-7},\ x^{\frac{2}{1 + 2 \vartheta}} Q^{-\frac{1}{1 + 2 \vartheta}} R^{-\frac{8 - 6 \vartheta}{1 + 2 \vartheta}} S^{-\frac{6 - 3 \vartheta}{1 + 2 \vartheta}} E^{-\frac{6}{1 + 2 \vartheta}} \right) \right]. \label{eq:TypeIIrange111-2}
\end{align}
Again, we can get multilinear results for primes if we can group $Q_1, \ldots, Q_k$ into $Q, R, S$ in different ways such that the union of available Type-II ranges from \eqref{eq:TypeIIrange14}--\eqref{eq:TypeIIrangePascadi} and \eqref{eq:TypeIIrange111-1}--\eqref{eq:TypeIIrange111-2} covers $[1/3 - \delta, 1/2 + \delta]$ for some $\delta > 0$. We shall prove a subregion of all solutions for the trilinear case, which improves Theorem~\ref{thm:trilinear1}, and only indicate special solution values for the quadrilinear and quintilinear cases.

\begin{theorem}\label{thm:trilinear2}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $Q_1, Q_2, Q_3 \geqslant 1$ satisfy
\begin{align}
& Q_2 Q_3 \leqslant x^{1/3 - \varepsilon}, \label{eq:tri2cond1} \\
& Q_1^3 Q_3^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^{96} Q_2^{16} Q_3^{39} \leqslant x^{32 - \varepsilon}, \label{eq:tri2cond2} \\
& Q_1^2 Q_2^8 Q_3 \leqslant x^{2 - \varepsilon}, \qquad Q_1^{78} Q_2^{235} Q_3^{32} \leqslant x^{64 - \varepsilon}, \label{eq:tri2cond3} \\
& Q_1^2 Q_2^2 Q_3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^{16} Q_2^{29} Q_3 \leqslant x^{9 - \varepsilon}, \qquad Q_1^{462} Q_2^{811} Q_3^{32} \leqslant x^{256 - \varepsilon}, \label{eq:tri2cond4} \\
& Q_1 Q_2 Q_3^8 \leqslant x^{3/2 - \varepsilon}, \qquad Q_1^{16} Q_2^{16} Q_3^{107} \leqslant x^{41/2 - \varepsilon}. \label{eq:tri2cond5}
\end{align}
Let $\lambda_1, \lambda_2, \lambda_3$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ q_3 \leqslant Q_3 \\ (q_1 q_2 q_3, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \lambda_3(q_3) \left( \pi(x; q_1 q_2 q_3, a) - \frac{\pi(x)}{\varphi(q_1 q_2 q_3)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{remark*}
Conditions \eqref{eq:tri2cond1}, \eqref{eq:tri2cond2} and \eqref{eq:tri2cond5} are the same as conditions \eqref{eq:tri1cond1}, \eqref{eq:tri1cond2} and \eqref{eq:tri1cond4}. Under the conditions \eqref{eq:tri2cond1}--\eqref{eq:tri2cond5}, we have
$$
(Q_1 Q_2 Q_3)^{8845} = (Q_1^3 Q_3^2)^{1183} (Q_1^{16} Q_2^{16} Q_3^{107})^{58} (Q_1^{16} Q_2^{29} Q_3)^{273}  \leqslant x^{4829 - 1514 \varepsilon},
$$
hence $Q_1 Q_2 Q_3 \leqslant x^{4829/8845 - \varepsilon}$, and the maximum value is attained at
$$
Q_1 = x^{2186/8845 - \varepsilon}, \qquad Q_2 = x^{2999/17690 - \varepsilon}, \qquad Q_3 = x^{2287/17690 - \varepsilon}.
$$
\end{remark*}
\begin{proof}
The proof of Theorem~\ref{thm:trilinear2} is very similar to the proof of Theorem~\ref{thm:trilinear1}. Let $\varepsilon' = \varepsilon/1000$. The first range we used here is exactly the same as in the proof of Theorem~\ref{thm:trilinear1}, hence \eqref{eq:tri2cond1} is needed to cover $1/3 - \delta$. Now
$$
\left[x^{1/3 - \delta},\ x^{-\varepsilon'} \min\left(x^{1/2} Q_1^{-1/2},\ x^2 (Q_2 Q_3)^{-1} Q_1^{-5},\ x^{32/23} (Q_2 Q_3)^{-16/23} Q_1^{-73/23} \right) \right]
$$
is covered.

The second range is \eqref{eq:TypeIIrange111-1} with $E = \max(1, N^2 Q_2 x^{2 \varepsilon' - 1})$, $Q = Q_1 Q_3$, $R = 1$ and $S = Q_2$. Now the range becomes
$$
Q_1 Q_3 E x^{\varepsilon'} \leqslant N \leqslant x^{-\varepsilon'} \min\left(x^{1/2} Q_2^{-1/2} E^{1/2},\ x^2 (Q_1 Q_3)^{-1} Q_2^{-7} E^{-7},\ x^{32/23} (Q_1 Q_3)^{-16/23} Q_2^{-189/46} E^{-96/23} \right),
$$
which is equivalent to
$$
Q_1 Q_3 x^{\varepsilon'} \leqslant N \leqslant x^{-\varepsilon'} \min\left(x^2 (Q_1 Q_3)^{-1} Q_2^{-7},\ x^{32/23} (Q_1 Q_3)^{-16/23} Q_2^{-189/46} \right)
$$
when $N^2 Q_2 x^{2 \varepsilon' - 1} \leqslant 1$, and
$$
N \leqslant x^{-\varepsilon'} \min\left(x (Q_1 Q_2 Q_3)^{-1},\ x^{3/5} (Q_1 Q_3)^{-1/15} Q_2^{-14/15},\ x^{128/215} (Q_1 Q_3)^{-16/215} Q_2^{-381/430} \right)
$$
when $N^2 Q_2 x^{2 \varepsilon' - 1} > 1$. We need
$$
Q_1 Q_3 x^{2 \varepsilon'} \leqslant \min\left(x^{1/2} Q_1^{-1/2},\ x^2 (Q_2 Q_3)^{-1} Q_1^{-5},\ x^{32/23} (Q_2 Q_3)^{-16/23} Q_1^{-73/23} \right).
$$
This is satisfied by \eqref{eq:tri2cond2}, since we have
$$
Q_1^6 Q_2 Q_3^2 \ll Q_1^6 Q_2 Q_3^{39/16} = (Q_1^{96} Q_2^{16} Q_3^{39})^{1/16} \leqslant x^{2 - \varepsilon/16}.
$$

The third range is \eqref{eq:TypeIIrange14} with $Q = Q_1 Q_2$ and $R = Q_3$. We need
$$
Q_1 Q_2 x^{2 \varepsilon'} \leqslant \min\left(x^2 (Q_1 Q_3)^{-1} Q_2^{-7},\ x^{32/23} (Q_1 Q_3)^{-16/23} Q_2^{-189/46} \right)
$$
and
$$
Q_1 Q_2 x^{2 \varepsilon'} \leqslant \min\left(x (Q_1 Q_2 Q_3)^{-1},\ x^{3/5} (Q_1 Q_3)^{-1/15} Q_2^{-14/15},\ x^{128/215} (Q_1 Q_3)^{-16/215} Q_2^{-381/430} \right).
$$
The first condition is satisfied by \eqref{eq:tri2cond3}, and the second condition is satisfied by \eqref{eq:tri2cond4}. We also need
$$
x^{1/2 + \varepsilon'} \leqslant \min\left(x^2 (Q_1 Q_2)^{-1} Q_3^{-8},\ x^{32/23} (Q_1 Q_2)^{-16/23} Q_3^{-107/23} \right)
$$
in order to cover $1/2 + \delta$, and this is satisfied by \eqref{eq:tri2cond5}.
\end{proof}

\begin{theorem}\label{thm:345linear2}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $k \geqslant 4$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy any of the following two conditions:
\begin{align}
\nonumber k = 4, \qquad & Q_1 \leqslant x^{93594/375013 - \varepsilon}, \quad Q_2 \leqslant x^{1758691/10500364 - \varepsilon}, \\
& Q_3 \leqslant x^{94231/750026 - \varepsilon}, \quad Q_4 \leqslant x^{251891/10500364 - \varepsilon}; \label{eq:4linearcond2} \\
\nonumber k = 5, \qquad & Q_1 \leqslant x^{574799/1745573 - \varepsilon}, \quad Q_2 \leqslant x^{155725/1745573 - \varepsilon}, \quad Q_3 \leqslant x^{132075/1745573 - \varepsilon}, \\
& Q_4 \leqslant x^{102725/1745573 - \varepsilon}, \quad Q_5 \leqslant x^{44025/1745573 - \varepsilon}. \label{eq:5linearcond2}
\end{align}
Let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{proof}
We only need to consider the case where each $Q_i$ attains its maximum value. We group $Q_1, \ldots, Q_k$ in different ways and apply Type-II ranges \eqref{eq:TypeIIrange14}, \eqref{eq:TypeIIrangeLichtman} and \eqref{eq:TypeIIrange111-1} to cover $[1/3 - \delta, 1/2 + \delta]$. One can see Table~\ref{tab:ranges2} for the numerical boundaries of the ranges used.
\end{proof}
\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\hline
$k$ & Type-II ranges used & Lower bounds & Upper bounds \\
\hline
$4$ & \eqref{eq:TypeIIrangeLichtman}, $Q = Q_2 Q_3 Q_4$, $R = Q_1$, $S = 1$ & $118922/375013$ & $281419/750026$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3$, $R = Q_2 Q_4$, $S = 1$ & $281419/750026$ & $606413/1500052$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_3 Q_4$, $R = 1$, $S = Q_2$, $E = x^{16973/10500364}$ & $2104365/5250182$ & $4379323/10500364$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_2$, $R = Q_3 Q_4$, $S = 1$ & $4379323/10500364$ & $8929239/21000728$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_2$, $R = Q_4$, $S = Q_3$, $E = x^{5807/750026}$ & $4460621/10500364$ & $330801/750026$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_2 Q_4$, $R = Q_3$ & $330801/750026$ & $1/2$ \\
\hline
$5$ & \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1$, $R = Q_2 Q_3 Q_4 Q_5$, $S = 1$ & $574799/1745573$ & $14939402/40148179$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_5$, $R = Q_2 Q_3 Q_4$, $S = 1$ & $618824/1745573$ & $677524/1745573$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_4$, $R = Q_2 Q_3 Q_5$, $S = 1$ & $677524/1745573$ & $706874/1745573$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_3$, $R = Q_2 Q_4 Q_5$, $S = 1$ & $706874/1745573$ & $721549/1745573$ \\
& \eqref{eq:TypeIIrangeLichtman}, $Q = Q_1 Q_4 Q_5$, $R = Q_2 Q_3$, $S = 1$ & $721549/1745573$ & $1457773/3491146$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_4 Q_5$, $R = 1$, $S = Q_2 Q_3$, $E = x^{3275/1745573}$ & $724824/1745573$ & $730524/1745573$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_2$, $R = Q_5$, $S = Q_3 Q_4$, $E = x^{\varepsilon}$ & $730524/1745573$ & $750899/1745573$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_3 Q_5$, $R = Q_4$, $S = Q_2$, $E = x^{\varepsilon}$ & $750899/1745573$ & $36272729/80296358$ \\
& \eqref{eq:TypeIIrange111-1}, $Q = Q_1 Q_2 Q_5$, $R = Q_3$, $S = Q_4$, $E = x^{\varepsilon}$ & $774549/1745573$ & $821424/1745573$ \\
& \eqref{eq:TypeIIrange14}, $Q = Q_1 Q_3 Q_4$, $R = Q_2 Q_5$ & $809599/1745573$ & $1/2$ \\
\hline
\end{tabular}
\medskip
\caption{\small{Type-II ranges used in the proof of Theorem~\ref{thm:345linear2}}}\label{tab:ranges2}
\end{table}

Finally, we show that the maximum size of $Q_1 \cdots Q_k$ can be arbitrarily close to $x^{7/12}$ when $k$ is large enough, if both bilinear and trilinear Type-II ranges can be used. Assume that $\theta_1 + \cdots + \theta_k = \theta$, where $1/2 \leqslant \theta < 7/12$. Write $Q = x^{\theta'}$ and $R = x^{\theta''}$. Then, the Type-II ranges \eqref{eq:TypeIIrange14} and \eqref{eq:TypeIIrangeLichtman} becomes
\begin{equation}\label{eq:typeII14-712}
\left[\theta' + \varepsilon,\ \min\left(\frac{1}{2} + \frac{101\varepsilon}{100},\ 2 - \theta' - 8 \theta'',\ \frac{2 - \theta' - (8 - 6 \vartheta) \theta''}{1 + 2 \vartheta} \right) - \varepsilon \right]
\end{equation}
and
\begin{equation}\label{eq:typeIILichtman-712}
\left[\theta' + \varepsilon,\ \min\left(\frac{1}{2} - \frac{\theta''}{2},\ 2 - \theta' - 5 \theta'',\ 1 - \frac{\theta'}{2} - 2 \theta'' \right) - \varepsilon \right]. \qquad (\vartheta = 1/2,\ S = 1)
\end{equation}
Let $\nu \in [1/3 - \delta, 1/2 + \delta]$ and put
$$
\nu_0 := \max\left(\frac{4 \theta - 1}{3},\ \frac{(4 - 3 \vartheta) \theta - 1}{3 - 4 \vartheta} \right) < \frac{1}{2} - \frac{1}{30}.
$$
Let $\theta_1 = \cdots = \theta_k = h := \theta/k$, and let $k$ be large such that $h$ is small in terms of $7 - 12 \theta$. Let $m$ be the unique integer such that $(m + 1) h < \nu \leqslant (m + 2) h$, and let $Q = Q_1 \cdots Q_m$. Thus, we have $\nu - 2 h \leqslant \theta' < \nu - h$ and $\theta'' \leqslant \theta - \nu + 2 h$.

If $\nu \leqslant 1 - \theta - 3 h$, then we have
$$
\frac{1 - \theta''}{2} \geqslant \frac{1 - \theta + \nu - 2 h}{2} > \nu,
$$
$$
2 - \theta' - 5 \theta'' = 2 - 5 \theta + 4 \theta' \geqslant 2 - 5 \theta + 4 \nu - 8 h > \nu
$$
and
$$
1 - \frac{\theta'}{2} - 2 \theta'' = 1 - 2 \theta + \frac{3 \theta'}{2} \geqslant 1 - 2 \theta + \frac{3 \nu}{2} - 3 h > \nu
$$
since $\nu \geqslant 1/3 - \delta$, $\theta < 7/12$ and $h$ is small in terms of $7 - 12 \theta$. Now $\nu$ is in \eqref{eq:typeIILichtman-712}.

If $\nu \geqslant \nu_0 + 5 h$, then we have
$$
2 - \theta' - 8 \theta'' \geqslant 2 - 8 \theta + 7 (\nu - 2 h) > \nu
$$
and
$$
2 - \theta' - (8 - 6 \vartheta) \theta'' \geqslant 2 - (8 - 6 \vartheta) \theta + (7 - 6 \vartheta) (\nu - 2 h) > (1 + 2 \vartheta) \nu.
$$
Now $\nu$ is in \eqref{eq:typeII14-712}.

If $1 - \theta - 3 h < \nu < \nu_0 + 5 h$, let $S = Q_{m+1} \cdots Q_{m+l} = x^{\theta'''}$ such that $l$ is maximal with $\theta''' < 1 - 2 \nu$. Let $E = 1$, then \eqref{eq:TypeIIrange111-1} becomes
\begin{equation}\label{eq:typeII111-712}
\left[\theta' + \varepsilon,\ \min\left(\frac{1}{2} - \frac{\theta'''}{2},\ 2 - \theta' - 8 \theta'' - 7 \theta''',\ 1 - \frac{\theta'}{2} -  \frac{5 \theta''}{2} - \frac{9 \theta'''}{4} \right) - \varepsilon \right]. \qquad (\vartheta = 1/2)
\end{equation}
If $\theta'' = 0$ ($R = 1$), we have $\theta''' = \theta - \theta'$, and we only need
$$
2 - \theta' - 7 \theta''' > \nu \qquad \text{and} \qquad 1 - \frac{\theta'}{2} -  \frac{9 \theta'''}{4} > \nu.
$$
These two inequalities require
$$
\nu > 1 - \theta - \frac{7 - 12 \theta}{5} + O(h) \qquad \text{and} \qquad \nu > 1 - \theta - \frac{7 - 12 \theta}{3} + O(h).
$$
If $\theta'' \neq 0$, we have $\theta'' = \theta - \theta' - \theta'''$ and $\theta''' \geqslant 1 - 2 \nu - h$. We only need
$$
2 - \theta' - 8 \theta'' - 7 \theta''' > \nu \qquad \text{and} \qquad 1 - \frac{\theta'}{2} -  \frac{5 \theta''}{2} - \frac{9 \theta'''}{4} > \nu.
$$
These two inequalities require
$$
\nu > 1 - \theta - \frac{7 - 12 \theta}{4} + O(h) \qquad \text{and} \qquad \nu > 1 - \theta - \frac{7 - 12 \theta}{2} + O(h).
$$
Since $\nu > 1 - \theta - 3 h$ and $h$ is small in terms of $7 - 12 \theta$, $\nu$ is in \eqref{eq:typeII111-712}.

Now, every $\nu \in [1/3 - \delta, 1/2 + \delta]$ is in \eqref{eq:typeII14-712}, \eqref{eq:typeIILichtman-712} or \eqref{eq:typeII111-712}, and the following Theorem is proved.

\begin{theorem}\label{thm:approach712}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $\lambda_i$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then for every $1/2 \leqslant \theta < 7/12$, there exists a positive integer $k$ such that
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant x^{\theta/k} \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}

\section{From bilinear to multilinear III: Heath-Brown identity}\label{sec:multilinear3}
In Sections~\ref{sec:multilinear1}--\ref{sec:multilinear2}, we studied the multilinear case using a simple Harman's sieve. The sieve requires us to have a Type-II range $[1/3 - \delta, 1/2 + \delta]$, which forces the distribution level to be less than $4/7$ or $7/12$. In another direction, Maynard \cite{MaynardLargeModuliII} and Pascadi \cite{Pascadi2} obtained the distribution levels $3/5$ and $5/8$ for triply well-factorable weights, both of which go beyond $7/12$. Instead of using Harman's sieve and a Type-II range $[1/3 - \delta, 1/2 + \delta]$, they used Heath-Brown identity as a combinatorial decomposition, and the Type-II range required becomes $[\varepsilon, 1/3 + \delta]$. Inspired by this idea, we want to prove better distribution levels for multilinear weights using Heath-Brown identity. The following proposition shows that a Type-II range $[\varepsilon, 1/3 + \delta]$ for any $\delta > 0$ would be enough.

\begin{proposition}[Applying Heath-Brown identity]\label{prop:applyHB}
Let $A > 0$, $k \geqslant 2$, $q_1 \cdots q_k \leqslant x^{2/3 - 10 \varepsilon}$ and $0 < \delta \leqslant 1/100$. Let $M, N, Q_i \geqslant 1$ satisfy $M N \asymp x$. Let $\alpha_n, \beta_m, \lambda_i(q)$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_i(n)| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Suppose that for $x^{\varepsilon} \leqslant N \leqslant x^{1/3 + \delta}$ we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \Delta(q_1 \cdots q_k) \ll_{A} \frac{x}{(\log x)^A}
$$
with $\Delta(q)$ as in \eqref{eq:Delta}. Then,
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \sum_{p \sim x} S_p \ll_{A} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}
By partial summation, we only need to show that for all $t \in [x, 2x]$,
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \sum_{\substack{x \leqslant n \leqslant t \\ P^{-}(n) \geqslant z_0}} \Lambda(n) S_n \ll_{A} \frac{x}{(\log x)^A},
$$
where $\Lambda(n)$ is the von Mangoldt function. Using Heath-Brown identity 
$$
\Lambda(n) = \sum_{j = 1}^{J} (-1)^{j-1} \binom{J}{j} \sum_{\substack{n = n_1 \cdots n_j m_1 \cdots m_j \\ m_1, \ldots, m_j \leqslant 2 x^{1/J}}} \mu(m_1) \cdots \mu(m_j) \log(n_1)
$$
with $J = 3$, we expand $\Lambda(n)$ into various subsums, and put each variable into one of $O\left((\log x)^6\right)$ dyadic intervals. Thus, it suffices to show that for all choices of $N_1, N_2, N_3, M_1, M_2, M_3$ with $N_1 N_2 N_3 M_1 M_2 M_3 \asymp x$ and $M_i \leqslant x^{1/3}$ we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \sum_{\substack{n = n_1 n_2 n_3 m_1 m_2 m_3 \\ n_i \sim N_i \forall i,\ m_i \sim M_i \forall i \\ P^{-}(n_i), P^{-}(m_i) \geqslant z_0 \forall i}} \mu(m_1) \mu(m_2) \mu(m_3) \log(n_1) S_n \ll_{A} \frac{x}{(\log x)^{A+6}}.
$$

By grouping all but one variable together, our assumption gives this if any of the variables $N_1, N_2, N_3, M_1, M_2, M_3$ lies in $[x^{\varepsilon}, x^{1/3 + \delta}]$, hence we can assume that all variables are either smaller than $x^{\varepsilon}$ or larger than $x^{1/3 + \delta}$. Clearly there can only be one or two $N_i$ which are larger than $x^{1/3 + \delta}$.

If only one $N_i$ is larger than $x^{1/3 + \delta}$, it must be larger than $x^{1 - 5 \varepsilon}$ since we assume that all the other variables are smaller than $x^{\varepsilon}$. Now the Fundamental Lemma of the sieve [\cite{MaynardLargeModuliII}, Lemma 4.4] gives the desired result.

If two $N_i$ are larger than $x^{1/3 + \delta}$ and all the other variables are smaller than $x^{\varepsilon}$, we can use [\cite{MaynardLargeModuliII}, Proposition 4.2] since $M \leqslant x^{4 \varepsilon}$ and $Q \leqslant x^{2/3 - 10 \varepsilon} \leqslant (x/M)^{2/3 - 3 \varepsilon}$. Now the proof of Proposition~\ref{prop:applyHB} is completed.
\end{proof}
With Proposition~\ref{prop:applyHB}, we reduce the original problem to proving a Type-II range $[\varepsilon, 1/3 + \delta]$. We can get multilinear results for primes if we can group $Q_1, \ldots, Q_k$ into $Q, R$ or $Q, R, S$ in different ways such that the union of available Type-II ranges from \eqref{eq:TypeIIrange14}--\eqref{eq:TypeIIrangePascadi} and \eqref{eq:TypeIIrange111-1}--\eqref{eq:TypeIIrange111-2} covers $[\varepsilon, 1/3 + \delta]$ for some $\delta > 0$. Take $\vartheta = 7/32$, $Q = x^{\theta'}$, $R = x^{\theta''}$ and $S = x^{\theta'''}$, then \eqref{eq:TypeIIrangePascadi} becomes
\begin{equation}\label{eq:TypeIIrangePascadiLogx}
\left[\theta' + \varepsilon,\ \min\left(\frac{1 - \theta'' - 2 \theta'''}{2},\ \frac{50 - 93 \theta'' - 50 \theta'''}{71},\ \frac{50 - 11 \theta' - 125 \theta'' - 50 \theta'''}{39} \right) - \varepsilon \right].
\end{equation}
Note that by [\cite{Pascadi2}, Proposition 4.4], we know that \eqref{eq:TypeIIrangePascadiLogx} yields the following simpler Type-II range:
\begin{equation}\label{eq:TypeIIrangePascadiLogxSimple}
\left[\theta' + \varepsilon,\ \min\left(\frac{1 - \theta'' - 2 \theta'''}{2},\ \frac{2 - 5 \theta'' - 2 \theta'''}{2} \right) - \varepsilon \right].
\end{equation}

We first prove a simple covering result using \eqref{eq:TypeIIrangePascadiLogxSimple}.
\begin{lemma}\label{lem:coveringSimple}
Let $k \geqslant 3$, and let $\theta_1, \ldots, \theta_k > 0$ satisfy
$$
\theta_1 = \frac{1}{4} - \varepsilon_0, \quad \text{and} \quad \theta_i = \frac{3}{2^{i+2}} - \varepsilon_0 \quad \text{for all} \quad 2 \leqslant i \leqslant k.
$$
Then there exists a way to group $(\theta_1, \ldots, \theta_k)$ into different tuples $(\theta', \theta'', \theta''')$ such that the union of Type-II ranges generated by \eqref{eq:TypeIIrangePascadiLogxSimple} covers $[\varepsilon, 1/3 + \delta]$ for some $\delta > 0$. Moreover, we have
$$
\sum_{i = 1}^{k} \theta_i = \frac{5}{8} - \frac{3}{2^{k+2}} - k \varepsilon_0.
$$
\end{lemma}
\begin{proof}
We take $\theta'' = \theta_1 = 1/4 - \varepsilon_0$ and group $(\theta_2, \ldots, \theta_k)$ into $(\theta', \theta''')$. Hence, we have
$$
\frac{2 - 5 \theta'' - 2 \theta'''}{2} - \frac{1 - \theta'' - 2 \theta'''}{2} = \frac{1}{2} - 2 \theta'' = 2 \varepsilon_0 > 0,
$$
and \eqref{eq:TypeIIrangePascadiLogxSimple} becomes
$$
\left[\theta' + \varepsilon,\ \frac{3}{8} - \theta''' + \frac{1}{2} \varepsilon_0 - \varepsilon \right].
$$
Since $\theta' + \theta''' = \sum_{2 \leqslant i \leqslant k} \theta_i = \frac{3}{8} - \frac{3}{2^{k+2}} - (k-1) \varepsilon_0$, this becomes
$$
\left[\theta' + \varepsilon,\ \theta' + \frac{3}{2^{k+2}} + \left(k - \frac{1}{2}\right) \varepsilon_0 - \varepsilon \right].
$$

Order the subsets of $\{2, \ldots, k\}$ assigned to $\theta'$ by counting in binary, with index $2$ the most significant bit and index $k$ the least significant bit. A bit is $1$ when its index belongs to $\theta'$. At each step, some index $i$ enters $\theta'$, all the indices $i + 1, \ldots, k$ leave it, and the indices below $i$ remain unchanged. Consequently, the increase in $\theta'$ is
$$
\theta_i - \sum_{j = i + 1}^{k} \theta_j = \frac{3}{2^{k+2}} + (k - i - 1) \varepsilon_0, \qquad (2 \leqslant i \leqslant k),
$$
where the sum is zero when $i = k$. This increase is at least
$\frac{3}{2^{k+2}} - \varepsilon_0 > 0$, so both endpoints increase at each step. Subtracting the next left endpoint from the current right endpoint gives
$$
\left(i + \frac{1}{2} \right) \varepsilon_0 - 2 \varepsilon \geqslant \frac{5}{2} \varepsilon_0 - 2 \varepsilon > 0.
$$
Thus every pair of consecutive intervals overlaps. For the first subset, $\theta' = 0$, so the left endpoint is $\varepsilon$. For the last subset, $\theta''' = 0$, so the right endpoint is
$$
\frac{1 - \theta''}{2} - \varepsilon = \frac{3}{8} + \frac{\varepsilon_0}{2} - \varepsilon > \frac{1}{3} + \delta.
$$
Now the proof of Lemma~\ref{lem:coveringSimple} is completed.
\end{proof}
By Proposition~\ref{prop:applyHB}, Lemma~\ref{lem:coveringSimple} immediately gives the following multilinear result.
\begin{theorem}\label{thm:klinearHBSimple}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $k \geqslant 3$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy
\begin{equation}\label{eq:klinearHBSimplecond}
Q_1 \leqslant x^{1/4 - \varepsilon}, \qquad Q_i \leqslant x^{3/2^{i+2} - \varepsilon} \quad \text{for all} \quad 2 \leqslant i \leqslant k.
\end{equation}
Let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, when each $Q_i$ attains its maximum value, we have $Q_1 \cdots Q_k \to x^{5/8}$ as $k \to \infty$.
\end{theorem}

Using \eqref{eq:TypeIIrangePascadiLogx} instead of \eqref{eq:TypeIIrangePascadiLogxSimple}, we can improve Lemma~\ref{lem:coveringSimple} to the following covering result.
\begin{lemma}\label{lem:covering}
Let $k \geqslant 3$, and let $\theta_1, \ldots, \theta_k > 0$ satisfy
$$
\theta_1 = \frac{25 \cdot 2^k + 11}{100 \cdot 2^k + 11} - \varepsilon_0, \quad \text{and} \quad \theta_i = \frac{75 \cdot 2^{k-i}}{100 \cdot 2^k + 11} - \varepsilon_0 \quad \text{for all} \quad 2 \leqslant i \leqslant k.
$$
Then there exists a way to group $(\theta_1, \ldots, \theta_k)$ into different tuples $(\theta', \theta'', \theta''')$ such that the union of Type-II ranges generated by \eqref{eq:TypeIIrangePascadiLogx} covers $[\varepsilon, 1/3 + \delta]$ for some $\delta > 0$. Moreover, we have
$$
\sum_{i = 1}^{k} \theta_i = \frac{125 \cdot 2^k - 128}{200 \cdot 2^k + 22} - k \varepsilon_0.
$$
\end{lemma}
\begin{proof}
We take $\theta'' = \theta_1$ and group $(\theta_2, \ldots, \theta_k)$ into $(\theta', \theta''')$. Now,
$$
\theta' + \theta''' = \sum_{i = 2}^{k} \theta_i = \frac{75 (2^{k-1} - 1)}{100 \cdot 2^k + 11} - (k-1) \varepsilon_0.
$$
Hence, we have
$$
\frac{50 - 11 \theta' - 125 \theta'' - 50 \theta'''}{39} - \frac{1 - \theta'' - 2 \theta'''}{2} = \frac{61 - 22(\theta' + \theta''') - 211 \theta''}{78} = \frac{22k + 189}{78}\varepsilon_0 > 0
$$
and, if $\theta''' \neq 0$ ($\theta''' \geqslant \theta_k = \frac{75}{100 \cdot 2^k + 11} - \varepsilon_0$),
$$
\frac{50 - 93 \theta'' - 50 \theta'''}{71} - \frac{1 - \theta'' - 2 \theta'''}{2} = \frac{29 - 115 \theta'' + 42 \theta'''}{142} \geqslant \frac{25 \cdot 2^k + 2204}{142(100 \cdot 2^k + 11)} + \frac{73}{142} \varepsilon_0 > 0.
$$
Thus, when $\theta''' \neq 0$, \eqref{eq:TypeIIrangePascadiLogx} becomes
$$
\left[\theta' + \varepsilon,\ \theta' + \frac{75}{100 \cdot 2^k + 11} + \left(k - \frac{1}{2}\right) \varepsilon_0 - \varepsilon \right].
$$

Order the subsets of $\{2, \ldots, k\}$ assigned to $\theta'$ by counting in binary, with index $2$ the most significant bit and index $k$ the least significant bit. A bit is $1$ when its index belongs to $\theta'$. At each step, some index $i$ enters $\theta'$, all the indices $i + 1, \ldots, k$ leave it, and the indices below $i$ remain unchanged. Consequently, the increase in $\theta'$ is
$$
\theta_i - \sum_{j = i + 1}^{k} \theta_j = \frac{75}{100 \cdot 2^k + 11} + (k - i - 1) \varepsilon_0, \qquad (2 \leqslant i \leqslant k),
$$
where the sum is zero when $i = k$. This increase is at least
$\frac{75}{100 \cdot 2^k + 11} - \varepsilon_0 > 0$, so both endpoints increase at each step. Before every transition, we have $\theta''' \neq 0$. Subtracting the next left endpoint from the current right endpoint gives
$$
\left(i + \frac{1}{2} \right) \varepsilon_0 - 2 \varepsilon \geqslant \frac{5}{2} \varepsilon_0 - 2 \varepsilon > 0.
$$
Thus every pair of consecutive intervals overlaps. For the first subset, $\theta' = 0$, so the left endpoint is $\varepsilon$. For the last subset, $\theta''' = 0$, so the right endpoint is
$$
\min\left(\frac{1 - \theta''}{2},\ \frac{50 - 93 \theta''}{71} \right) - \varepsilon \geqslant \frac{20927}{57581} - \varepsilon > \frac{1}{3} + \delta,
$$
since $k \geqslant 3$ and $\theta'' = \theta_1 \leqslant \frac{1}{4} + \frac{33}{4(100 \cdot 2^k + 11)} \leqslant \frac{1}{4} + \frac{33}{3244}$. Now the proof of Lemma~\ref{lem:covering} is completed.
\end{proof}
By Proposition~\ref{prop:applyHB}, Lemma~\ref{lem:covering} immediately gives the following multilinear result.
\begin{theorem}\label{thm:klinearHB}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $k \geqslant 3$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy
\begin{equation}\label{eq:klinearHBcond}
Q_1 \leqslant x^{\frac{25 \cdot 2^k + 11}{100 \cdot 2^k + 11} - \varepsilon}, \qquad Q_i \leqslant x^{\frac{75 \cdot 2^{k-i}}{100 \cdot 2^k + 11} - \varepsilon} \quad \text{for all} \quad 2 \leqslant i \leqslant k.
\end{equation}
Let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, when each $Q_i$ attains its maximum value, we have $Q_1 \cdots Q_k \to x^{5/8}$ as $k \to \infty$.
\end{theorem}

\section{Heath-Brown identity 2: Back to bilinear and Proof of Theorem \ref{thm:main} (III)(IV)}\label{sec:bilinearHB}
In this section we deduce Theorem~\ref{thm:main} (III)(IV) from refined estimates proved in Section~\ref{sec:refine} and other available arithmetic information. We still need Heath-Brown identity, but now we shall use it in a more delicate way as Bombieri, Friedlander and Iwaniec did in [\cite{BFI}, Section 15]. By partial summation, we only need to prove that
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \sum_{\substack{n \sim x \\ n \equiv a (\operatorname{mod} q_1 q_2) \\ P^{-}(n) \geqslant z_0 }} \Lambda(n) - \frac{1}{\varphi(q_1 q_2)} \sum_{\substack{n \sim x \\ (n, q_1 q_2) = 1 \\ P^{-}(n) \geqslant z_0 }} \Lambda(n) \right) \ll \frac{x}{(\log x)^A}.
$$
Using Heath-Brown identity 
$$
\Lambda(n) = \sum_{j = 1}^{J} (-1)^j \binom{J}{j} \sum_{\substack{n = n_1 \cdots n_j m_1 \cdots m_j \\ m_1, \ldots, m_j \leqslant 2 x^{1/J}}} \mu(m_1) \cdots \mu(m_j) \log(n_1)
$$
with $J = 7$,  we expand $\Lambda(n)$ into various subsums, and put each variable into one of $O\left((\log x)^{14(A+1)}\right)$ intervals. Thus, we reduce the problem to showing that
\begin{equation}\label{eq:HB7decomposed}
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \sum_{\substack{n = n_1 \cdots n_j m_1 \cdots m_j \\ n_i \in \cN_i \forall i,\ m_i \in \cM_i \forall i \\ P^{-}(n_i), P^{-}(m_i) \geqslant z_0 \forall i}} \mu(m_1) \cdots \mu(m_j) S_n \ll \frac{x}{(\log x)^A},
\end{equation}
where $M_1 \cdots M_j N_1 \cdots N_j = x$, $M_i \leqslant x^{1/7}$, $\cM_i = [(1 - (\log x)^{-A}) M_i, M_i)$ and $\cN_i = [(1 - (\log x)^{-A}) N_i, N_i)$. Write $M_i = x^{\mu_i}$ and $N_i = x^{\nu_i}$, so that $0 \leqslant \mu_i \leqslant 1/7$ and $\sum \mu_i + \sum \nu_i = 1$. A \textit{partial sum} is the sum of a sub-multiset of $\{\mu_1, \ldots, \mu_j, \nu_1, \ldots, \nu_j\}$, which is the exponent of the convolution of the corresponding factors. In this notation, our Type-II, Type-II$_3$ and Type-I/II estimates needed to prove \eqref{eq:HB7decomposed} can be written as the following lemma.
\begin{lemma}[Available arithmetic information]\label{lem:ALLInformation}
Let $\vartheta$ be admissible. Let $\theta \geqslant \frac{1}{2}$ and $\varepsilon < 1/100$.  Define
$$
\rho_1 := 2 \theta - 1, \qquad \rho_2 := \frac{89 - 128 \theta}{150},
$$
$$
\rho_3 = \rho_3(\vartheta) := \min\left(\frac{1}{2} + \frac{\theta_2}{2} - \theta_1,\ \frac{2(1 - \theta_1)}{5},\ \frac{2 - (2 + 2 \vartheta) \theta_1}{5 - 2 \vartheta} \right),
$$
$$
\rho'_3 = \rho'_3(\vartheta) := \min\left(\frac{1}{2} + \frac{\theta_1}{2} - \theta_2,\ \frac{2(1 - \theta_2)}{5},\ \frac{2 - (2 + 2 \vartheta) \theta_2}{5 - 2 \vartheta} \right),
$$
$$
\rho_4 = \rho_4(\vartheta) := \min\left(\frac{1 - \theta_2}{2},\ 2 - \theta_1 - 5 \theta_2,\ \frac{2 - \theta_1 - (5 - 2 \vartheta) \theta_2}{1 + 2 \vartheta} \right),
$$
$$
\rho'_4 = \rho'_4(\vartheta) := \min\left(\frac{1 - \theta_1}{2},\ 2 - 5 \theta_1 - \theta_2,\ \frac{2 - (5 - 2 \vartheta) \theta_1 - \theta_2}{1 + 2 \vartheta} \right),
$$
$$
\rho_5 := \max\left(\theta_1,\ \theta_1 + 4 \theta_2 - 1,\ 3 \theta_1 + 4 \theta_2 - 2,\ \frac{\theta_1}{2} + \theta_2 \right),
$$
Then \eqref{eq:HB7decomposed} holds in each of the following cases:

$\operatorname{(a)}$. Some partial sum lies in $[\rho_1 + \varepsilon, \rho_2 - \varepsilon]$;

$\operatorname{(b1)}$. Some partial sum lies in $[\theta_2 + \varepsilon, \rho_3 - \varepsilon]$;

$\operatorname{(b2)}$. Some partial sum lies in $[\theta_1 + \varepsilon, \rho'_3 - \varepsilon]$;

$\operatorname{(c1)}$. Some partial sum lies in $[\theta_1 + \varepsilon, \rho_4 - \varepsilon]$;

$\operatorname{(c2)}$. Some partial sum lies in $[\theta_2 + \varepsilon, \rho'_4 - \varepsilon]$;

$\operatorname{(d)}$. $\nu_i \geqslant \rho_5 + \varepsilon$ for some $i$;

$\operatorname{(e)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta + \varepsilon < \kappa + \ell, \qquad 2 \kappa + 3 \ell < 1 + \theta - \varepsilon, \qquad 5 \kappa + 2 \ell < 2 - \varepsilon, \qquad (5 - 2 \vartheta) \kappa + (2 + 2 \vartheta) \ell < 2 - \varepsilon;
$$

$\operatorname{(f)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta + \varepsilon < \kappa + \ell, \qquad \kappa + 2 \ell + 2 \theta < 2 - \varepsilon, \qquad 5 \kappa + 2 \ell < 2 - \varepsilon;
$$

$\operatorname{(g)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta < \frac{7}{10} - \varepsilon, \qquad \theta + \varepsilon < \kappa + \ell, \qquad \theta + \kappa < 1 - \varepsilon, \qquad \kappa + \ell + \frac{\theta}{7} < \frac{153}{224} - \varepsilon, \qquad \kappa + 4 \ell + \theta < \frac{57}{32} - \varepsilon;
$$

$\operatorname{(h)}$. For some $i$, the multiset with $\nu_i$ removed splits into two parts with sums $\kappa \geqslant \varepsilon$ and $\ell = 1 - \nu_i - \kappa \geqslant \varepsilon$, such that
$$
\ell + \theta < 1 - \varepsilon, \qquad 4 \kappa + \ell + \theta < 2 - \varepsilon, \qquad (4 - 4 \vartheta) \kappa + \ell + (1 + 2 \vartheta) \theta < 2 - \varepsilon.
$$
\end{lemma}
\begin{proof}
$\operatorname{(a)}$ follows from Proposition~\ref{prop:refinedMaynardFouvry}. $\operatorname{(b1)}$ and $\operatorname{(b2)}$ follow from Proposition~\ref{prop:refinedBFI2}. $\operatorname{(c1)}$ and $\operatorname{(c2)}$ follow from Lemma~\ref{lem:typeIImulti} with $S = 1$. $\operatorname{(d)}$ follows from [\cite{BFI}, Theorem 5$^{*}$] (Proposition~\ref{prop:refinedBFITypeIbilinear} with $\vartheta = 1/2$). $\operatorname{(e)}$ follows from Proposition~\ref{prop:refinedBFITypeII3}. $\operatorname{(f)}$ follows from [\cite{676}, Lemma 5]. $\operatorname{(g)}$ follows from [\cite{MaynardLargeModuliI}, Proposition 8.3]. $\operatorname{(h)}$ follows from Proposition~\ref{prop:refinedBFITypeI-II}.
\end{proof}

With the help of Lemma~\ref{lem:ALLInformation}, we can prove Theorem~\ref{thm:main} (III)(IV).
\subsection{Proof of part (III)}
Let $\cQ_3 = \cQ_3(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionmainIII}
Q_1 \leqslant x^{1/3 - \varepsilon_0}, \qquad Q_2 \leqslant x^{1/5 - \varepsilon_0}, \qquad x^{1/2 -\varepsilon} \leqslant Q_1 Q_2 \leqslant x^{473/896 - \varepsilon_0}.
\end{equation}
By a simple verification, one can see that for $(Q_1, Q_2) \in \cQ_3$ we have
$$
\theta_1 + 3 \theta_2 < 1 - 100 \varepsilon, \qquad 2 \theta_1 + \theta_2 < 1 - 100 \varepsilon, \qquad 2 \theta_1 + 9 \theta_2 < 3 - 100 \varepsilon, \qquad 6 \theta_1 + 5 \theta_2 < 3 - 100 \varepsilon, \qquad 3 \theta_1 + 5 \theta_2 < 2 - 100 \varepsilon.
$$
If $\theta \geqslant 1/2$, then $\rho_3(1/2) \geqslant 1/4 + \min(3 \varepsilon_0/4, 1/60) > 1/4 + 100 \varepsilon$. If $\rho_2 > 1/7 + 100 \varepsilon$, then for $(Q_1, Q_2) \in \cQ_3$ we have
$$
2 \rho_1 = 4 \theta - 2 < \rho_2 - 100 \varepsilon, \qquad 2 \rho_2 > \theta_2 + 100 \varepsilon, \qquad \frac{5}{3}(1 - \rho_2) < 1 + \theta - 100 \varepsilon, \qquad \frac{7}{3}(1 - \rho_2) < 2 - 100 \varepsilon,
$$
$$
\frac{1}{2}(1 - \rho_2) + \frac{3}{2}\theta_1 + 2 \theta_2 < 2 - 100 \varepsilon, \qquad \theta < 4 \rho_2 - 100 \varepsilon, \qquad 7\left(\theta - \frac{1}{4}\right) < 2 - 100 \varepsilon, \qquad 5\left(\theta - \frac{1}{4}\right) < 1 + \theta - 100 \varepsilon.
$$
Note that we have $\rho_2 > 1/7 + 100 \varepsilon$ if $\theta < \frac{473}{896} - 200 \varepsilon$, which is satisfied when $(Q_1, Q_2) \in \cQ_3$.

Now suppose that $(Q_1, Q_2) \in \cQ_3$. We have $\min(1/3 - \theta_1, 1/5 - \theta_2, \rho_2 - 1/7) > 0$. Since $2 \theta_1 + 9 \theta_2 < 3$ and $\theta_1 + 3 \theta_2 < 1$, we have
$$
\frac{1 - \theta_2}{2} < \min\left(2 - \theta_1 - 5 \theta_2,\ \frac{2 - \theta_1 - 4 \theta_2}{2} \right),
$$
hence $\rho_4(1/2) = \frac{1 - \theta_2}{2}$. Since $\theta_1 + 3 \theta_2 < 1$ and $2 \theta_1 + \theta_2 < 1$, we have
$$
\max\left(\theta_1,\ \frac{\theta_1}{2} + \theta_2 \right) < \frac{1 - \theta_2}{2} = \rho_4(1/2).
$$
Since the two other entries of $\rho_5$ are smaller than $\theta_1$, we have $\rho_5 + 2 \varepsilon < \rho_4(1/2)$. By $\operatorname{(c1)}$ and $\operatorname{(d)}$, we can assume that every $\nu_i$ is $< \theta_1 + \varepsilon$.

Call an element in $\{\mu_1, \ldots, \mu_j, \nu_1, \ldots, \nu_j\}$ \textit{small} if it is $< \rho_2 - \varepsilon$ and \textit{large} otherwise. By $\operatorname{(a)}$, we can assume that every small element is $< \rho_1 + \varepsilon$. Since $\rho_2 > 1/7 + 100 \varepsilon$, we have $2(\rho_1 + \varepsilon) < \rho_2 - \varepsilon$. Adding the small elements one at a time, the first partial sum exceeding $\rho_1 + \varepsilon$ will lie in $[\rho_1 + \varepsilon, \rho_2 - \varepsilon]$, hence $\operatorname{(a)}$ applied. Now we can assume that the sum of all small elements, denoted by $\tau$, is $< \rho_1 + \varepsilon$. Since $\mu_i \leqslant 1/7 < \rho_2 - \varepsilon$, every $\mu_i$ is small. We can assume that all large elements are $\nu_i \in [\rho_2 - \varepsilon, \theta_1 + \varepsilon)$. By $\operatorname{(b1)}$, we can assume that all large elements are in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ or $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. If $\nu', \nu'' \in [\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ are two of them, then
$$
\theta_2 + \varepsilon < 2(\rho_2 - \varepsilon) \leqslant \nu' + \nu'' < 2(\theta_2 + \varepsilon) < \frac{1 - \theta_2}{2} - \varepsilon,
$$
since $\theta_2 < 1/5 - 100 \varepsilon$ and $2 \rho_2 > \theta_2 + 100 \varepsilon$. By $\operatorname{(b1)}$ and $\operatorname{(c1)}$, we can assume that $\nu' + \nu'' \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. If a partial sum $\lambda$ consisting of large elements lies in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, then
$$
\rho_3(1/2) - \varepsilon < \tau + \lambda < \rho_1 + \theta_1 + 2 \varepsilon = 2 \theta - 1 + \theta_1 + 2 \varepsilon < \frac{1 - \theta_2}{2} - \varepsilon,
$$
since $6 \theta_1 + 5 \theta_2 < 3 - 100 \varepsilon$. Now $\tau + \lambda \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. Pairing the elements of $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ (one may remain), and then adding $\tau$ to one part in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, we partition the multiset into parts whose sums lie in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, except for at most one in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$. A part in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$ exists, since otherwise $1 \leqslant \tau + \theta_2 + \varepsilon < 1$. Let $k$ be the number of parts. If all sums lie in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, then $k(\rho_3(1/2) - \varepsilon) < 1 < k(\theta_1 + \varepsilon)$, which is impossible since $\rho_3(1/2) - \varepsilon > 1/4$ and $\theta_1 < 1/3 - 100 \varepsilon$, giving $3 < k < 4$. Hence exactly one sum lies in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$, and
$$
(k - 1)(\rho_3(1/2) - \varepsilon) + (\rho_2 - \varepsilon) < 1 < (k - 1)(\theta_1 + \varepsilon) + (\theta_2 + \varepsilon).
$$
The second inequality and $2 \theta_1 + \theta_2 + 5 \varepsilon < 1$ give $k - 1 \geqslant 3$, while the first inequality and $\rho_3(1/2) - \varepsilon > 1/4$ give $k - 1 < 4$. Hence $k = 4$. Write the sums as $\lambda_1, \lambda_2, \lambda_3, \lambda_4$, we have
$$
\lambda_1 \geqslant \lambda_2 \geqslant \lambda_3, \qquad \lambda_1, \lambda_2, \lambda_3 \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon), \qquad \lambda_4 \in [\rho_2 - \varepsilon, \theta_2 + \varepsilon), \qquad \lambda_1 + \lambda_2 + \lambda_3 = 1 - \lambda_4 \leqslant 1 - \rho_2 + \varepsilon.
$$

Now we shall apply Type-II$_3$ estimates. If $\lambda_2 + \lambda_3 > \theta + \varepsilon$, we use $\operatorname{(e)}$ with $\vartheta = 1/2$ and $(\kappa, \ell) = (\lambda_3, \lambda_2)$. We have
$$
2 \lambda_3 + 3 \lambda_2 \leqslant \frac{5}{3}(1 - \lambda_4) \leqslant \frac{5}{3}(1 - \rho_2 + \varepsilon) < 1 + \theta - \varepsilon
$$
and
$$
5 \lambda_3 + 2 \lambda_2 \leqslant 4 \lambda_3 + 3 \lambda_2 \leqslant \frac{7}{3}(1 - \rho_2 + \varepsilon) < 2 - \varepsilon.
$$

If $\lambda_2 + \lambda_3 \leqslant \theta + \varepsilon < \lambda_1 + \lambda_3$, we use $\operatorname{(f)}$ with $(\kappa, \ell) = (\lambda_3, \lambda_1)$. We have
$$
\lambda_3 + 2 \lambda_1 = \frac{1}{2}(\lambda_1 + 2 \lambda_3) + \frac{3}{2} \lambda_1 \leqslant \frac{1}{2}(1 - \rho_2 + \varepsilon) + \frac{3}{2} (\theta_1 + \varepsilon) < 2 - 2 \theta - \varepsilon
$$
and
\begin{align}
\nonumber 5 \lambda_3 + 2 \lambda_1 =&\ 2 (\lambda_1 + \lambda_2 + \lambda_3) + (3 \lambda_3 - 2 \lambda_2) \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \lambda_3 \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \frac{1}{2}(\lambda_2 + \lambda_3) \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \frac{1}{2}(\theta + \varepsilon) \\
\nonumber <&\ 2(1 - \rho_2 + \varepsilon) + (2 \rho_2 - 40 \varepsilon) \\
\nonumber <&\ 2 - \varepsilon.
\end{align}

If $\lambda_1 + \lambda_3 \leqslant \theta + \varepsilon$, we use $\operatorname{(e)}$ with $\vartheta = 1/2$ and $(\kappa, \ell) = (\lambda_2, \lambda_1)$. We have
$$
\lambda_2 = 1 - \lambda_4 - (\lambda_1 + \lambda_3) \geqslant 1 - \theta_2 - \theta - 2 \varepsilon,
$$
hence
$$
\lambda_1 + \lambda_2 \geqslant 2 \lambda_2 \geqslant 2 - (2 \theta_2 + 2 \theta) - 4 \varepsilon = 2 + \theta - (3 \theta_1 + 5 \theta_2) - 4 \varepsilon > \theta + \varepsilon.
$$
Moreover $\lambda_2 \leqslant \lambda_1 \leqslant \theta + \varepsilon - \lambda_3 < \theta - \frac{1}{4} + 2 \varepsilon$, so
$$
2 \lambda_2 + 3 \lambda_1 \leqslant 5 \lambda_1 < 5\left(\theta - \frac{1}{4}\right) + 10 \varepsilon < 1 + \theta - \varepsilon, \qquad 5 \lambda_2 + 2 \lambda_1 \leqslant 4 \lambda_2 + 3 \lambda_1 \leqslant 7 \lambda_1 < 7\left(\theta - \frac{1}{4}\right) + 14 \varepsilon < 2 - \varepsilon.
$$
Now the proof of Theorem~\ref{thm:main} (III) is completed.

\subsection{Proof of part (IV)}
Let $\cQ_4 = \cQ_4(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionmainIV}
Q_2 \leqslant x^{1/4 - \varepsilon_0}, \qquad Q_1^6 Q_2 \leqslant x^{2 - \varepsilon_0}, \qquad Q_1 Q_2 \geqslant x^{1/2 -\varepsilon}.
\end{equation}
By a simple verification, one can see that for $(Q_1, Q_2) \in \cQ_4$ we have
$$
\frac{1}{5} + 100 \varepsilon < \theta_2 \leqslant \theta_1 < \frac{3}{10} - 100 \varepsilon, \qquad \theta < \frac{13}{24} - 100 \varepsilon.
$$
We have $\frac{1 - \theta_2}{2} < 2 - \theta_1 - 5 \theta_2$ if and only if $2 \theta_1 + 9 \theta_2 < 3$, and $\frac{1 - \theta_2}{2} < \frac{32 - 16 \theta_1 - 73 \theta_2}{23}$ if and only if $32 \theta_1 + 123 \theta_2 < 41$. Since $\theta_2 < \frac{1}{4}$ and $6 \theta_1 + \theta_2 < 2$, we have
$$
2 \theta_1 + 9 \theta_2 < \frac{1}{3}(6 \theta_1 + \theta_2) + \frac{26}{3} \theta_2 < \frac{17}{6} < 3, \qquad 32 \theta_1 + 123 \theta_2 < \frac{16}{3}(6 \theta_1 + \theta_2) + \frac{353}{3} \theta_2 < \frac{481}{12} < 41,
$$
so $\rho_4(7/32) = \frac{1 - \theta_2}{2}$. Next, we have $\theta_1 < \frac{3}{10} < 2 \theta_2$, $\frac{\theta_1}{2} + 3 \theta_2 < \frac{3}{20} + \frac{3}{4} < 1$ and $\frac{5}{2} \theta_1 + 3 \theta_2 < \frac{3}{4} + \frac{3}{4} < 2$; these say that $\theta_1$, $\theta_1 + 4 \theta_2 - 1$ and $3 \theta_1 + 4 \theta_2 - 2$ are smaller than $\frac{\theta_1}{2} + \theta_2$, so $\rho_5 = \frac{\theta_1}{2} + \theta_2$. Also, we have
$$
\rho'_4(7/32) - \theta_1 = \min\left(\frac{1 - 3 \theta_1}{2},\ 2 - 6 \theta_1 - \theta_2,\ \frac{16}{23}(2 - 6 \theta_1 - \theta_2 ) \right)
$$
and $\frac{1 - 3 \theta_1}{2} > \frac{1}{20}$, so that $\rho'_4(7/32) - \theta_1 > 100 \varepsilon$. As $\frac{1}{2} \leqslant \theta < \frac{13}{24}$, we have $\rho_1 < \frac{1}{12}$ and $\rho_2 \geqslant \frac{59}{450}$. Hence $2 \rho_2 - \theta_2 > \frac{11}{900}$ and $\rho_2 - \rho_1 = \frac{239 - 428 \theta}{150} > \frac{43}{900}$. Moreover, we have $2 \rho_1 < \frac{1}{6} < \frac{1}{5} < \theta_2$ and $3 \theta_2 + \rho_1 < \frac{5}{6}$.

We have
\begin{align}
\nonumber 3 \rho_4(7/32) - 2 \theta = \frac{1}{2}(3 - 4 \theta_1 - 7 \theta_2), \qquad & 4 \theta_1 + 7 \theta_2 = \frac{2}{3}(6 \theta_1 + \theta_2) + \frac{19}{3} \theta_2 < \frac{35}{12}; \\
\nonumber 1 + \rho_4(7/32) - 2 \theta - \theta_2 = \frac{3}{2} - 2 \theta_1 - \frac{7}{2} \theta_2, \qquad & 2 \theta_1 + \frac{7}{2} \theta_2 = \frac{1}{3}(6 \theta_1 + \theta_2) + \frac{19}{6} \theta_2 < \frac{35}{24}; \\
\nonumber \frac{1}{3}(1 + \rho_4(7/32) - \theta) - \theta_2 = \frac{1}{2} - \frac{1}{3} \theta_1 - \frac{3}{2} \theta_2, \qquad & \frac{1}{3} \theta_1 + \frac{3}{2} \theta_2 = \frac{1}{18}(6 \theta_1 + \theta_2) + \frac{13}{9} \theta_2 < \frac{17}{36};
\end{align}
this gives
$$
3 \rho_4(7/32) - 2 \theta > \frac{1}{24}, \qquad 1 + \rho_4(7/32) - 2 \theta - \theta_2 > \frac{1}{24},
$$
$$
\frac{1}{3}(1 + \rho_4(7/32) - \theta) - \theta_2 > \frac{1}{36}, \qquad \frac{5}{2} \rho_4(7/32) + \rho_2 - 1 > \frac{15}{16} + \frac{59}{450} - 1 = \frac{247}{3600}.
$$
We also have $\rho_4(7/32) = \frac{1 - \theta_2}{2} > \frac{3}{8}$, $\rho_4(7/32) - \theta_2 = \frac{1 - 3 \theta_2}{2} > \frac{1}{8}$ and $\rho_4(7/32) - \rho_1 - \theta_2 = 1 + \rho_4(7/32) - 2 \theta - \theta_2 > \frac{1}{24}$. Moreover, we have $\theta - \rho_4(7/32) = \frac{1}{2}(2 \theta_1 + 3 \theta_2 - 1) > 100 \varepsilon$, $\theta - \rho_4(7/32) - \rho_2 = \theta_1 + \frac{\theta_2 - 1}{2} < - \frac{3}{40}$ and $1 - \rho_4(7/32) - \rho_5 = \frac{1 - \theta}{2} > \frac{11}{48}$.

Since $\rho_4(7/32) = \frac{1 - \theta_2}{2}$ and $\rho'_4(7/32) - \theta_1 > 100 \varepsilon$, $\operatorname{(c1)}$ and $\operatorname{(c2)}$ together cover $[\theta_2 + \varepsilon, \frac{1 - \theta_2}{2} - \varepsilon]$. Since $\rho_5 = \frac{\theta_1}{2} + \theta_2$, by $\operatorname{(d)}$ we can assume that every $\nu_i$ is either $< \theta_2 + \varepsilon$ or $\in (\frac{1 - \theta_2}{2} - \varepsilon, \frac{\theta_1}{2} + \theta_2 + \varepsilon)$.

Call an element in $\{\mu_1, \ldots, \mu_j, \nu_1, \ldots, \nu_j\}$ \textit{small} if it is $< \rho_2 - \varepsilon$. By $\operatorname{(a)}$, we can assume that every small element is $< \rho_1 + \varepsilon$. We add the small elements one at a time. When the running sum first reaches $\rho_1 + \varepsilon$, it is $< 2 \rho_1 + 2 \varepsilon$, and, being a partial sum not in $[\rho_1 + \varepsilon, \rho_2 - \varepsilon]$, it exceeds $\rho_2 - \varepsilon$; we call the elements added so far a \textit{cluster}, and start again with the remaining small elements. This partitions the small elements into clusters, whose sums lie in $(\rho_2 - \varepsilon, 2 \rho_1 + 2 \varepsilon)$, and a \textit{remainder}, whose sum $\tau$ is $< \rho_1 + \varepsilon$. The \textit{units} are the elements $\geqslant \rho_2 - \varepsilon$ and the clusters. The units and the remainder partition the multiset, their sums are partial sums, and every unit has sum $\geqslant \rho_2 - \varepsilon$. We also know that every unit that is not in $(\frac{1 - \theta_2}{2} - \varepsilon, \frac{\theta_1}{2} + \theta_2 + \varepsilon)$ has sum $< \theta_2 + \varepsilon$: we assumed this for every $\nu_i$, for every $\mu_i$ we have $\mu_i \leqslant 1/7 < 1/5 < \theta_2$, and clusters have sums $< 2 \rho_1 + 2 \varepsilon < \theta_2$.

If there is a $\nu_i$ such that $\nu_i \in (\frac{1 - \theta_2}{2} - \varepsilon, \frac{\theta_1}{2} + \theta_2 + \varepsilon)$, then we use $\operatorname{(h)}$ with $\vartheta = 1/2$. Let $K$ be a sub-multiset of the multiset with $\nu_i$ removed and sum $\kappa$, and put $\ell = 1 - \nu_i - \kappa$. Suppose that
\begin{equation}\label{eq:IVkappacond}
\theta - \rho_4(7/32) + 2 \varepsilon < \kappa \leqslant \min\left(\theta_2 + \frac{1}{50},\ \rho_4(7/32) - \varepsilon \right).
\end{equation}
Now, we have $\kappa > 2 \varepsilon$, $\ell > 1 - \rho_4(7/32) - \rho_5 = \frac{1 - \theta}{2}$,
$$
\kappa \leqslant \theta_2 + \frac{1}{50} < \frac{1}{3}(1 + \rho_4(7/32) - \theta) - 100 \varepsilon, \qquad \kappa \leqslant \theta_2 + \frac{1}{50} < 1 + \rho_4(7/32) - 2 \theta - 100 \varepsilon.
$$
Hence, using $\nu_i > \rho_4(7/32) - \varepsilon$, we get
\begin{align}
\nonumber \ell + \theta =&\ 1 - \nu_i - \kappa + \theta < 1 - (\rho_4(7/32) - \varepsilon) - (\theta - \rho_4(7/32) + 2 \varepsilon) + \theta = 1 - \varepsilon, \\
\nonumber 4 \kappa + \ell + \theta =&\ 1 - \nu_i + 3 \kappa + \theta < 1 - (\rho_4(7/32) - \varepsilon) + (1 + \rho_4(7/32) - \theta - 300 \varepsilon) + \theta < 2 - \varepsilon, \\
\nonumber 2 \kappa + \ell + 2 \theta =&\ 1 - \nu_i + \kappa + 2 \theta < 1 - (\rho_4(7/32) - \varepsilon) + (1 + \rho_4(7/32) - 2 \theta - 100 \varepsilon) + 2 \theta < 2 - \varepsilon.
\end{align}
Note that $\operatorname{(c1)}$ and $\operatorname{(c2)}$ cover $[\theta_2 + \varepsilon, \frac{1 - \theta_2}{2} - \varepsilon]$, we can assume that $\kappa < \theta_2 + \varepsilon$. By \eqref{eq:IVkappacond}, it suffices to find $K$ satisfies
\begin{equation}\label{eq:IVkappacondnew}
\theta - \rho_4(7/32) + 2 \varepsilon < \kappa \leqslant \rho_4(7/32) - \varepsilon.
\end{equation}
The units other than $\nu_i$ and the remainder are disjoint sub-multisets of the multiset with $\nu_i$ removed. If one of them has its sum in \eqref{eq:IVkappacondnew}, we take it as $K$. Otherwise each of them has sum $\leqslant \theta - \rho_4(7/32) + 2 \varepsilon$ or $> \rho_4(7/32) - \varepsilon$, and those of the second kind are in $(\frac{1 - \theta_2}{2} - \varepsilon, \frac{\theta_1}{2} + \theta_2 + \varepsilon)$. There is at most one such $\nu_j$ other than $\nu_i$, because three such $\nu_i$ would have sum $> 3(\rho_4(7/32) - \varepsilon) > 1$. Let $\cU$ be the family consisting of the units other than $\nu_i$ and $\nu_j$, and of the remainder. Each member of $\cU$ has sum $\leqslant \theta - \rho_4(7/32) + 2 \varepsilon$, and the total of $\cU$ is $> 1 - 2(\rho_5 + \varepsilon)$. Since $2 \rho_5 = \theta + \theta_2$, we have
$$
1 - 2(\rho_5 + \varepsilon) - (\theta - \rho_4(7/32) + 2 \varepsilon) = 1 + \rho_4(7/32) - 2 \theta - \theta_2 - 4 \varepsilon > \frac{1}{24} - 4 \varepsilon.
$$
We add the members of $\cU$ one at a time. Some running sum exceeds $\theta - \rho_4(7/32) + 2 \varepsilon$; the first one that does is at most $2 \theta - 2 \rho_4(7/32) + 4 \varepsilon$, and $2 \theta - 2 \rho_4(7/32) + 4 \varepsilon \leqslant \rho_4(7/32) - \varepsilon$ because $3 \rho_4(7/32) - 2 \theta > \frac{1}{24}$. Hence this $K$ satisfies \eqref{eq:IVkappacondnew}.

If there is no $\nu_i$ such that $\nu_i \in (\frac{1 - \theta_2}{2} - \varepsilon, \frac{\theta_1}{2} + \theta_2 + \varepsilon)$, we know that every unit has its sum in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$. Call these sums $\lambda_1 \geqslant \cdots \lambda_k$, so that $\lambda_1 + \cdots + \lambda_k = 1 - \tau$, where $0 \leqslant \tau < \rho_1 + \varepsilon$. For $i \neq j$, $\lambda_i + \lambda_j$ is a partial sum and $\lambda_i + \lambda_j \geqslant 2 \rho_2 - 2 \varepsilon > \theta_2 + 100 \varepsilon$. Since $\operatorname{(c1)}$ and $\operatorname{(c2)}$ cover $[\theta_2 + \varepsilon, \frac{1 - \theta_2}{2} - \varepsilon]$, we can assume that $\lambda_i + \lambda_j > \rho_4(7/32) - \varepsilon$ for $i \neq j$, hence there is at most one $\lambda_i$ such that $\lambda_i \leqslant \frac{1}{2}(\rho_4(7/32) - \varepsilon)$.

If $k \leqslant 3$, then $1 - \tau < 3 (\theta_2 + \varepsilon)$, and $1 < 3 \theta_2 + \rho_1 + 4 \varepsilon < 59/60 + 4 \varepsilon$, which is impossible.

If $k \geqslant 6$, five of $\lambda_1, \ldots, \lambda_6$ are $> \frac{1}{2}(\rho_4(7/32) - \varepsilon)$ and the other one is $\geqslant \rho_2 - \varepsilon$. Now,
$$
1 \geqslant \lambda_1 + \cdots + \lambda_6 > \frac{5}{2} \rho_4(7/32) + \rho_2 - \frac{7}{2} \varepsilon > \frac{3847}{3600} - \frac{7}{2} \varepsilon,
$$
which is impossible.

If $k = 4$, consider the partial sum $\lambda_4 + \tau = 1 - (\lambda_1 + \lambda_2 + \lambda_3)$. On the one hand $\lambda_4 + \tau > 1 - 3(\theta_2 + \varepsilon) \geqslant \theta_2 + \varepsilon$. On the other hand $\lambda_1 + \lambda_2 + \lambda_3 = 1 - \tau - \lambda_4 > 1 - \rho_1 - \theta_2 - 2 \varepsilon \geqslant 1 - \rho_4(7/32) + \varepsilon$. Thus $\lambda_4 + \tau$ lies in $[\theta_2 + \varepsilon, \frac{1 - \theta_2}{2} - \varepsilon]$, which is impossible.

Now, the only possible case is $k = 5$, and we shall use $\operatorname{(g)}$ with $(\kappa, \ell) = (\lambda_3 + \lambda_4, \lambda_5)$. Clearly $\lambda_1 + \lambda_2, \lambda_3 + \lambda_4, \lambda_5 > \varepsilon$ and $\theta < 7/10 - \varepsilon$. Since $\lambda_3 \geqslant \lambda_4 \geqslant \frac{1}{2}(\lambda_4 + \lambda_5)$ and $\lambda_4 + \lambda_5 > \rho_4(7/32) - \varepsilon$, we have
$$
\kappa + \ell = \lambda_3 + \lambda_4 + \lambda_5 \geqslant \frac{3}{2}(\rho_4(7/32) - \varepsilon) = \theta + \frac{1}{2}(3 \rho_4(7/32) - 2 \theta) - \frac{3}{2} \varepsilon > \theta + \frac{1}{48} - \frac{3}{2} \varepsilon.
$$
Since $\lambda_3 + \lambda_4 \leqslant \lambda_1 + \lambda_2$, we have $\kappa \leqslant \frac{1}{2}(1 - \tau - \lambda_5) \leqslant \frac{1}{2}(1 - \rho_2 + \varepsilon)$. Since $2 \theta - 1 = \rho_1 < \rho_2 - \frac{43}{900}$, we have $\theta + \kappa < 1 - \varepsilon$. We also have
$$
\kappa + \ell + \frac{\theta}{7} = \lambda_3 + \lambda_4 + \lambda_5 + \frac{\theta}{7} \leqslant \frac{3}{5} + \frac{13}{168} = \frac{569}{840} < \frac{153}{224} - \varepsilon
$$
and
$$
\kappa + 4 \ell + \theta = \lambda_3 + \lambda_4 + 4 \lambda_5 + \theta \leqslant \frac{3}{5} + \frac{3}{5} + \frac{13}{24} = \frac{209}{120} < \frac{57}{32} - \varepsilon.
$$
Now the proof of Theorem~\ref{thm:main} (IV) is completed.

\section{From bilinear to multilinear IV: Heath-Brown identity 3}\label{sec:multilinear4}
Similar to the work done in Sections~\ref{sec:multilinear1}--\ref{sec:multilinear3}, we can apply the delicate Heath-Brown identity method in Section~\ref{sec:bilinearHB} to multilinear case and obtain improved distribution levels. However, the complete explicit region of the solution of corresponding linear inequalities is extremely complicated. Here we only state a special value result for the trilinear, quadrilinear and quintilinear weights, and the verification of the coverings was done by a C++ program.

\begin{theorem}\label{thm:345linearBest}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $k \geqslant 3$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy any of the following three conditions:
\begin{align}
k = 3, \qquad & Q_1 \leqslant x^{203/762 - \varepsilon}, \quad Q_2 \leqslant x^{89/381 - \varepsilon}, \quad Q_3 \leqslant x^{19/254 - \varepsilon}; \label{eq:3linearcondBest} \\
k = 4, \qquad & Q_1 \leqslant x^{3709/14627 - \varepsilon}, \quad Q_2 \leqslant x^{8693/58508 - \varepsilon}, \quad Q_3 \leqslant x^{6793/58508 - \varepsilon}, \quad Q_4 \leqslant x^{2225/29254 - \varepsilon}; \label{eq:4linearcondBest} \\
k = 5, \qquad & Q_1 \leqslant x^{361/1433 - \varepsilon}, \quad Q_2 \leqslant x^{274/1433 - \varepsilon}, \quad Q_3 \leqslant x^{137/1433 - \varepsilon}, \quad Q_4 \leqslant x^{63/1433 - \varepsilon}, \quad Q_5 \leqslant x^{37/1433 - \varepsilon}. \label{eq:5linearcondBest}
\end{align}
Let $\lambda_1, \ldots, \lambda_k$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \left( \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}

Finally, we remark that the limit of this method for $k$-linear weights as $k \to \infty$ is still $x^{5/8}$.

\section*{AI declaration}
Claude Fable 5.2 and Opus 5.5 (Anthropic) and ChatGPT 6.2 Astra and 6 Astra (OpenAI) were used in the proof of parts of Theorem~\ref{thm:typeII}, numerical calculations and in the preparation of the manuscript, including language editing and formatting.

\bibliographystyle{plain}
\bibliography{bib}
\end{document}